\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}

\newcommand{\fP}{\mathfrak{P}}

\newcommand{\haff}{h_{\mathrm{aff}}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Spec}{Spec}

\newcommand{\blO}[1]{\mathrm{O}_{#1}}
\newcommand{\blS}[1]{\mathrm{S}_{#1}}
\newcommand{\blU}[1]{\mathrm{U}_{#1}}

\begin{document}

\title[Points with extra endomorphisms on curves in $\mathcal{A}_g$]{Points with extra endomorphisms on curves in $\texorpdfstring{\boldsymbol{\mathcal{A}_g}}{A\_g}$}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 6, 2026}
\subjclass[2020]{Primary 11G18; Secondary 14G35, 11G10, 11G50, 11J91}
\keywords{Zilber--Pink conjecture, unlikely intersections, Siegel moduli space, endomorphism algebras, G-functions}
\hypersetup{pdftitle={Points with extra endomorphisms on curves in A\_g},pdfauthor={Manvir Jaswal},pdfkeywords={Zilber–Pink conjecture, unlikely intersections, Siegel moduli space, endomorphism algebras, G-functions}}

\begin{abstract}
Let $C\subset\mathcal{A}_g$, $g\ge3$, be an irreducible curve over $\Qbar$ contained in no proper special subvariety. As cases of the Zilber--Pink conjecture, we prove that $C$ has finitely many points isogenous to $E^g$ for an elliptic curve $E$, and finitely many simple points whose endomorphism algebra is a totally indefinite quaternion algebra over a totally real field. More generally, $C$ has finitely many points of each type outside an explicit list, the types for which two generic symplectic conjugates fail to generate $\End(H_1)$. Here the type of $s\in C$ is the symplectic conjugacy class of the algebra generated by the Rosati-symmetric endomorphisms of $A_s$ on $H_1(A_s,\C)$. We impose no condition at the boundary. If $C$ contains a point isogenous to $E^g$, it has only finitely many points with a Rosati-symmetric endomorphism outside $\Q$. We use $G$-functions centered at a point of $C$, whatever its reduction, and the paired equations and interpolation theorem of OpenAI's preprints. A sequel extends the theorem on types to the whole endomorphism algebra and to curves in Shimura varieties of Hodge type.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

Let $\cA_g$ be the moduli space of principally polarized abelian varieties of dimension $g$, and for $s\in\cA_g(\C)$ let $A_s$ be the abelian variety that $s$ represents. Special subvarieties of $\cA_g$ are as in Pink \cite[\S1]{Pin05}. Write $\End^0(A)=\End(A)\otimes\Q$, with endomorphisms over $\C$; an isogeny need not respect the polarizations. For $g\ge3$ the Zilber--Pink conjecture \cite[Conj.~1.3]{Pin05} predicts that a curve $C\subset\cA_g$ contained in no proper special subvariety has only finitely many points $s$ with $\End(A_s)\ne\Z$. Indeed such a point lies on a proper special subvariety of PEL type, and these have codimension at least $g-1$ by Daw and Orr \cite[Prop.~1.7(ii)]{DO23}. For $g\ge3$ the unconditional results of Daw and Orr \cite{DO-LGO}, of Bhatta \cite{Bhatta} and of Papas \cite{PapTorelli} by the $G$-function method center the expansions where the family degenerates, so the closure of $C$ in the Baily--Borel compactification must meet the boundary. In $\cA_2$, OpenAI's preprints center the expansions at an interior point and prove the Zilber--Pink conjecture for Hodge-generic curves over $\Qbar$ \cite[Thm.~1.3]{OpenAIA2}.

\begin{theorem}\label{thm:first}
Let $g\ge3$ and let $C\subset\cA_g$ be an irreducible algebraic curve over $\Qbar$ contained in no proper special subvariety of $\cA_g$. Then $C$ contains only finitely many points $s$ for which
\begin{enumerate}[label=\textup{(\alph*)},ref=\thetheorem(\alph*)]
\item\label[theorem]{cor:power} $A_s$ is isogenous to $E^g$ for an elliptic curve $E$, with or without complex multiplication \textup{(}CM\textup{)}, or
\item\label[theorem]{thm:first-simple} $A_s$ is simple and $\End^0(A_s)$ is a totally indefinite quaternion division algebra over a totally real field \textup{(}type II in the Albert classification\textup{)} or a non-commutative division algebra of type IV.
\end{enumerate}
\end{theorem}

We impose no condition at the boundary. When $E$ has CM the points in \cref{cor:power} are special, and their finiteness is a case of the Andr\'e--Oort conjecture, proved by Tsimerman \cite{Tsi18}. For $g=3$, Daw and Papas proved \cref{cor:power} for smooth $C$ through a point $s_0$ with $A_{s_0}$ isogenous to $E_1\times E_2\times E_3$, with $E_1$ CM and $E_2,E_3$ geometrically non-isogenous non-CM curves over $\Q$, assuming the Lang--Trotter conjecture for $(E_2,E_3)$ \cite[Thm.~1.1]{DawPapas}. The conjecture bounds the number of supersingular places of proximity, at which a point is close to $s_0$, and so gives their height bound \cite[Thm.~1.3]{DawPapas}; \cref{cor:power} needs neither the smoothness of $C$, nor the point $s_0$, nor the conjecture. On curves whose closure meets the zero-dimensional stratum of the boundary, Daw and Orr proved finiteness of the points for which $\End^0(A_s)$ is a totally real field other than $\Q$ or has type II \cite[Cor.~1.3]{DO-LGO}, and Bhatta of all points with $A_s$ simple and $\End(A_s)\ne\Z$ \cite[Cor.~1.6]{Bhatta}; \cref{thm:first-simple} removes that condition for types II and non-commutative IV.

For $g=2$ the non-CM case of \cref{cor:power} is the elliptic-square theorem of OpenAI's preprint on curves in $\cA_2$ \cite[Thm.~1.1]{OpenAIA2}, proved earlier by Daw and Orr on curves meeting the zero-dimensional stratum \cite[Cor.~1.2]{DO-LGO}.

\subsection{Types of points}\label{sec:two-theorems}

Both parts of \cref{thm:first} are cases of one statement. For $s\in\cA_g(\C)$ let $\mathfrak A_s\subset\End^0(A_s)$ be the $\Q$-algebra generated by $1$ and the endomorphisms fixed by the Rosati involution $x\mapsto x^\dagger$ of the polarization. The \emph{type} of $s$ is the conjugacy class under $\Sp(V)$, where $V=\C^{2g}$ with its standard symplectic form, of the image of $\mathfrak A_s\otimes\C$ under a symplectic isomorphism $H_1(A_s,\C)\to V$ for the form of the polarization (\cref{lem:types}); types in general are defined in \cref{sec:types}.

\begin{theorem}\label{thm:main}
Let $g\ge3$ and let $C\subset\cA_g$ be an irreducible algebraic curve over $\Qbar$ contained in no proper special subvariety of $\cA_g$. For every type $M$ such that $M$ and $\gamma M\gamma^{-1}$ generate $\End(V)$ for some $\gamma\in\Sp(V)$, $C$ contains only finitely many points of type $M$.
\end{theorem}

The next theorem says which types these are. Let \textup{(F)} be the set of types $M$ with one of the following properties.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=*]
\item Some factor of $M$ isomorphic to $\C$ has an isotypic component of dimension greater than $g$.
\item $M\cong\C\times\C$.
\item $M\cong\C\times\C\times\C$, and $g$ is $3$ or $4$.
\end{enumerate}
For a type $M\subset\End(V)$ let $D$ be its commutant in $\End(V)$, and write $X^\dagger$ for the adjoint of $X\in\End(V)$ for the symplectic form.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:classification}
Let $g\ge2$ and let $M\subset\End(V)$ be a type in genus $g$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M$ is not in \textup{(F)}.
\item For some $\gamma\in\Sp(V)$, the algebras $M$ and $\gamma M\gamma^{-1}$ generate $\End(V)$.
\item For some $\gamma\in\Sp(V)$, $D\cap\gamma D\gamma^{-1}=\C$.
\end{enumerate}
If they hold, then \textup{(ii)} and \textup{(iii)} hold for all $\gamma$ in a nonempty Zariski-open subset of $\Sp(V)$. If moreover $g\ge3$, then some trace-free $X\in M$ with $X^\dagger=X$ has $X^2$ not scalar, unless $g$ is even and $M$ is isomorphic to $M_2(\C)$, to $M_2(\C)\times M_2(\C)$ with the adjoint exchanging the two factors, or to $M_4(\C)$ with the adjoint a symplectic involution.
\end{theorem}

We call the three types excepted in the last sentence of \cref{thm:classification} the \emph{excepted types}. They are the types of $B^2$ for a simple $B$ for which $\End^0(B)$ is $\Q$, an imaginary quadratic field or a definite quaternion algebra over $\Q$, and the first two are also those of the simple points whose endomorphism algebra is an indefinite quaternion division algebra over $\Q$, respectively a quaternion division algebra over an imaginary quadratic field (\cref{prop:exceptional}).

So the types in \cref{thm:main} are those outside \textup{(F)}. The points in \cref{thm:first} have such types (\cref{sec:corollaries}), and as there are finitely many types in each genus, $C$ has only finitely many points whose type is outside \textup{(F)}. The sequel \cite{PartII} extends \cref{thm:main} to the whole endomorphism algebra and to curves in Shimura varieties of Hodge type; in $\cA_3$ it adds, for instance, the points isogenous to $E_1\times E_2\times E_3$ with $E_1$ and $E_2$ CM by different fields and $E_3$ without CM, whose type is in \textup{(F)}.

On curves through a point isogenous to $E^g$ we also obtain finiteness for the types in \textup{(F)} other than the scalar type $\C$.

\begin{theorem}\label{thm:power-center}
Let $C$ be as in \cref{thm:first}. If $C$ contains a point $t_0$ for which $A_{t_0}$ is isogenous to $E^g$ for an elliptic curve $E$, with or without CM, then $C$ contains only finitely many points $s$ for which $\End^0(A_s)$ contains a Rosati-symmetric element that is not in $\Q$.
\end{theorem}

It rests on \cref{thm:mixed}, in which a point of one type bounds the heights of the points of another; at a point isogenous to $E^g$ its conditions hold for every type but the scalar one. In genus $3$, \cref{a3:thm:wide} gives the same from a point isogenous to $E^2\times F$, with $E$ and $F$ non-isogenous elliptic curves and $E$ CM, and, except possibly for the points isogenous to $E\times B$ with $B$ a simple abelian surface with $\End^0(B)=\Q$, from a point as in \cref{a3:thm:main}. Urbanik proved finiteness of the points with a CM factor on curves with a suitable degeneration \cite[Thms.~1.1 and~1.3]{UrbDuke}; \cref{thm:power-center} gives it on curves through a point isogenous to $E^g$.

\Cref{thm:main} does not cover the types in \textup{(F)}. Below, $E$ and the $E_i$ are elliptic curves, with or without CM, $B$ and the $B_i$ are simple, and the factors of a product are pairwise non-isogenous. In genus $3$ the types in \textup{(F)} are those for which $\mathfrak A_s$ is commutative: the scalar type $M=\C$ and the types of $E\times B$ with $\End^0(B)=\Q$ and of $E_1\times E_2\times E_3$, the last also that of $E\times B$ with $\End^0(B)$ a real quadratic field and of a simple threefold with endomorphism algebra a totally real cubic field. In genus $4$ they are the commutative types with $\dim\mathfrak A_s\le3$: the scalar type and those of $E\times B$, $B_1\times B_2$ and $E_1\times E_2\times B$ with $\End^0=\Q$ for $B$ and the $B_i$; that of $E_1\times E_2\times E_3\times E_4$ is not in \textup{(F)}. In genus $5$ the types of $E^2\times B$ with $\End^0(B)=\Q$ are the first in \textup{(F)} for which $\mathfrak A_s$ is not commutative. The scalar type contains every point with $\End(A_s)=\Z$, all but countably many points of $C$, so for it finiteness fails; it also contains the simple points whose endomorphism algebra is an imaginary quadratic field or a definite quaternion algebra over $\Q$ (\cref{sec:corollaries}). For these points and for the other types in \textup{(F)} the conjecture still predicts finiteness, and \textup{(F)} is not a condition on codimension: points of a type in \textup{(F2)}, such as $B_1\times B_2$ with $\dim B_i=g/2$ and $\End(B_i)=\Z$, lie on special subvarieties of codimension $g^2/4$.

We follow the strategy of Pila and Zannier \cite{PZ08}. The main input is a bound for the height of a point $t$ of type $M$, polynomial in its degree (\cref{thm:heights}), proved by the $G$-function method \cite{Bom81,And89} with the expansions at any point $t_0$ of $C$ of the same type, the \emph{center}, at any branch of the normalization of $C$ through it, whatever its reduction and the Albert types of the simple factors of $A_{t_0}$. We use all the trace-free Rosati-symmetric endomorphisms of $A_{t_0}$ and of $A_t$ at once, in systems of equations of fixed form at the places where $t$ is close to $t_0$, and the interpolation theorem of OpenAI's preprint on curves in $\cA_2$ \cite[Thm.~2.1]{OpenAIA2} turns these into the height bound once none of them holds identically along the curve. The type enters in showing this: it needs two generic symplectic conjugates of $M$ to generate $\End(V)$, and, to exclude a sign, a trace-free symmetric element of $M$ whose square is not scalar, which only the excepted types lack.

The main difference from the $\cA_2$ preprint is that the equations are formed from the type, and \cref{thm:classification} decides when they can vanish identically. We also differ from it in three steps: the sign is excluded by an element of the algebra, or for the excepted types by a further system, rather than by an auxiliary level structure; the places where the center has toric reduction are kept rather than avoided; and the multipliers of the isogenies through the center are bounded by a condition at the center rather than by a finite-area argument. For $g=2$ every type outside \textup{(F)} that occurs is an excepted type, and our further system needs $g\ge4$ for the first two of them (\cref{lem:antirigid}); there OpenAI's preprints exclude the sign $\lambda=-1$ of \cref{lem:intertwine} \cite[Lemma~7.3]{OpenAIA2}, \cite[Prop.~5.4]{OpenAIQuat}.

\subsection{Corollaries}\label{sec:consequences}

The points in the corollaries below have types outside \textup{(F)} (\cref{sec:corollaries}).

\begin{corollary}\label{a3:thm:main}
Let $C\subset\cA_3$ be as in \cref{thm:first}. Then $C$ contains only finitely many points $s$ for which $A_s$ is isogenous to $E^2\times F$, where $E$ and $F$ are non-isogenous elliptic curves, each with or without CM, or to $F\times B$, where $F$ is an elliptic curve, with or without CM, and $B$ is a simple abelian surface for which $\End^0(B)$ is an indefinite quaternion division algebra over $\Q$.
\end{corollary}

For a simple $A_s$ let $F_0$ be the fixed field of the Rosati involution on the center of $\End^0(A_s)$.

\begin{corollary}\label{cor:simple}
Let $C$ be as in \cref{thm:first}, with $g\ge4$. Then $C$ contains only finitely many points $s$ for which $A_s$ is simple and $\End^0(A_s)$ is a totally real field, a totally definite quaternion algebra over a totally real field, or a CM field \textup{(}types I, III and IV\textup{)}, with $[F_0:\Q]\ge3$.
\end{corollary}

It removes the condition at the boundary from the results of Daw and Orr and of Bhatta recalled after \cref{thm:first} for the kinds it lists, among them all totally real fields of degree at least $3$.

\begin{corollary}\label{cor:products}
Let $C$ be as in \cref{thm:first}, and let $k_1,\dots,k_r$ and $b_1,\dots,b_r$ be positive integers with $k_1b_1+\dots+k_rb_r=g$. Unless
\begin{enumerate}[label=\textup{(\roman*)}]
\item $k_i=1$ and $b_i>g/2$ for some $i$, or
\item $r=2$ and $k_1=k_2=1$, or
\item $r=3$, $k_1=k_2=k_3=1$, and $g$ is $3$ or $4$,
\end{enumerate}
$C$ contains only finitely many points $s$ for which $A_s$ is isogenous to $B_1^{k_1}\times\dots\times B_r^{k_r}$, with pairwise non-isogenous simple abelian varieties $B_i$ of dimension $b_i$ and $\End^0(B_i)=\Q$.
\end{corollary}

Papas proved finiteness of the non-simple Jacobians on smooth Hodge-generic curves in the Torelli locus, for odd $g$ and curves whose closure meets the zero-dimensional stratum \cite[Thm.~1.1]{PapTorelli}; \cref{cor:products} removes that condition for the shapes it lists. On such curves Papas's theorem contains \cref{cor:power} for odd $g$. For $g=3$ the complement of the Torelli locus in $\cA_3$ is the locus of products, a proper special subvariety, so a curve as in \cref{thm:first} lies in the Torelli locus outside finitely many points, and when its closure meets the zero-dimensional stratum, Papas's theorem also contains \cref{a3:thm:main} and the non-simple points of \cref{a3:thm:wide}.

\subsection{The height bound and its proof}\label{sec:steps}

\Cref{thm:main} rests on the following bound.

\begin{theorem}\label{thm:heights}
Let $g\ge3$, let $K$ be a number field, let $C\subset\cA_g$ be a geometrically irreducible curve defined over $K$ and not contained in a proper special subvariety, and let $h=\max(2,h_D)$ for an absolute logarithmic Weil height $h_D$ attached to a divisor of positive degree on the smooth projective completion of the normalization $\tilde C$ of $C$. Let $t_0\in C(K)$ have a type $M$ outside \textup{(F)}. There are $c,\kappa>0$, depending on $g$, $C$, $K$, $t_0$ and $h$, such that every point $\tilde t\in\tilde C(\Qbar)$ above a point $t$ of type $M$ satisfies
\[
h(\tilde t)\le c\,[K(t):K]^{\kappa}.
\]
\end{theorem}

We do not make $c$, $\kappa$ or \cref{thm:main} effective. At a center where the family degenerates to a torus, Andr\'e, for odd $g$ \cite[Ch.~X]{And89}, and Daw and Orr \cite[Thm.~8.1]{DO21} bounded the heights of the points whose endomorphism algebra does not embed in $M_g(\Q)$, and Daw and Orr later those of all points with unlikely endomorphisms \cite[Thm.~6.5]{DO-LGO}.

We describe the proof of \cref{thm:heights}. Fix $K$, $C$ and a center $t_0$ of type $M\notin\textup{(F)}$ as in \cref{thm:heights}, let $M^0$ be the space of trace-free $X\in M$ with $X^\dagger=X$, and $m=\dim M^0$. Let $B_1,\dots,B_m\in\End(A_{t_0})$ be a basis of the trace-free Rosati-symmetric elements of $\End^0(A_{t_0})$, and for a point $t\ne t_0$ of type $M$ let $P_1,\dots,P_m\in\End(A_t)$ be one for $A_t$. Let $a\ne0$ be the value at $t$ of a parameter on $\tilde C$ vanishing at $t_0$, $Y(a)$ the horizontal transport of endomorphisms of the first de Rham homology from $t$ to $t_0$, whose entries are $G$-functions in $a$, so that $Y(a)P_j$ is the transport of $P_j$, and $d=\max(2,[K(t):K])$.

\emph{The auxiliary prime} (\cref{sec:setup}). By Andr\'e's theorem \cite{And92} the connected monodromy group of the family over $C$ is a normal subgroup of $\Sp_{2g}$, and it is not trivial, as the period map is not constant; so it is $\Sp_{2g}$. At a fine level, with integral frames fixed at the center and its conjugates, the primitive multipliers of the families of polarized isogenies through the center, from the family over $C$ to a conjugate, are bounded by a number $\mu_C$ (\cref{lem:multiplier}). We then fix a prime $\ell$ with $\ell^2>8g\mu_C$ and work at level $\ell$.

\emph{Local equations} (\cref{sec:local}). Let $\fP$ be a place at which $t$ is close to $t_0$. At the archimedean places, and over a finite set of primes where the center has potentially good reduction, the traces $\Tr(B_iY(a)P_j)$ are integers $r_{ij}$, as in the trace relation of Daw, Orr and Papas \cite[Lemma~3.5]{DOP25}. Where the reduction of $A_{t_0}$ has positive toric rank, the $B_i$ and the $Y(a)P_j$ preserve a common proper subspace cut out by the toric part, as in \cite[Lemma~5.2]{DO-LGO}. We call a place of good reduction \emph{commuting} if a nonscalar endomorphism of the reduction commutes with the reductions of $\mathfrak A_{t_0}$ and $\mathfrak A_t$; its crystalline realization then commutes with the $B_i$ and the $Y(a)P_j$. This extends the commutation relation of Daw, Orr and Papas at ordinary places \cite[Prop.~3.6, (12)]{DOP25} and that of Daw and Papas \cite[Prop.~4.7]{DawPapas}. At the other places of good reduction, a Frobenius lift $\sigma$ in the decomposition group of $\fP$ carries the series $\Tr(B_iY(a)P_j)$ to the series for the conjugate data and fixes their value, a rational number, so that
\begin{equation}\label{eq:paired}
\Tr(B_iY(a)P_j)=\Tr(B_i'Y'(aR)P_j')\quad(1\le i,j\le m),\qquad R=\frac{\sigma(a)}{a},
\end{equation}
where $B_i'$, $Y'$ and $P_j'$ are the images of $B_i$, $Y$ and $P_j$ under $\sigma$, $Y'$ being the transport on $C^\sigma$. We call \eqref{eq:paired} the \emph{paired equations} at $\fP$; they are due to OpenAI's preprints on curves in $\cA_2$ and on quaternionic points in the Siegel threefold \cite[Prop.~6.4]{OpenAIA2}, \cite[Prop.~4.6]{OpenAIQuat}. They depend on $\fP$ only through the restriction of $\sigma$ to the field $L$ generated over $K(t)$ by the endomorphisms of $A_t$, and $[L:\Q]=O(d)$, so the places fall into $O(d)$ groups, each with one system of equations.

\emph{Nonvanishing} (\cref{sec:nonid}). The interpolation theorem also needs each system not to vanish identically on a branch at $a=0$ of an algebraic subvariety through the point $(a,\mathbf P)$, where $\mathbf P$ lists the coordinates of the $P_j$. Such an identity continues to the transported operators (\cref{lem:continuation}), which range over the monodromy group. So it is impossible for the integer traces, as $\Sp_{2g}$ acts irreducibly on trace-free self-adjoint operators, and at the toric and the commuting places it would contradict \cref{thm:classification}. For the paired equations the joint monodromy is the product, excluded in the same way, or the graph of an isomorphism, realized by a family $f$ of polarized isogenies that carries the $B_i'$ and $P_j'$ to $\lambda B_i$ and $\lambda P_j$, with $\lambda=\pm1$. An $X$ as in \cref{thm:classification} excludes $\lambda=-1$. If $\lambda=1$, the level $\ell$ makes the reductions of $f$ at $t_0$ and at $t$ equal, to $\bar f$ say. As in the first step of \cite[Lemma~7.3]{OpenAIA2}, $\chi=\bar f^{-1}\mathrm{Fr}$, with $\mathrm{Fr}$ the relative Frobenius, is then a nonscalar endomorphism commuting with both reduced algebras, and $\fP$ would be commuting (\cref{thm:paired}). For the three excepted types $\lambda=-1$ is not excluded; then $\chi$ anticommutes with every $\bar B_i$ and $\bar P_j$, which is impossible where no nonzero endomorphism of the reduction does, and where one does, an anticommutator system takes over, which vanishes on no branch by \cref{lem:antirigid,lem:clifford}.

\emph{Heights} (\cref{sec:heights}). The paired equations relate values at $a$ and at $\sigma(a)$, so their product over the groups is not a relation among the values of a fixed family of $G$-functions at one point, and the Hasse principle of Andr\'e and Bombieri \cite[Ch.~VII, \S5]{And89} does not apply to it. The interpolation theorem (\cref{thm:interpolation}) bounds $h$ polynomially in $d$ from one group that carries a share $1/O(d)$ of the height of $a$, so the number of supersingular places of proximity never enters. It also needs a bound $c(h+\log d)$ for the height of the coordinates, and a bound $c(1+\log(dh))$ for the weighted sum of their logarithmic sizes over that group (\cref{lem:coefficients}).

\emph{The count} (\cref{sec:finiteness}). By \cref{thm:heights} and the bound of Masser and W\"ustholz \cite{MW94}, $\mathfrak A_t$ is spanned by endomorphisms of squared Rosati norm at most $c\,d^\kappa$. We follow the scheme of the parameter height bounds of Daw and Orr \cite{DO23} and of Bhatta \cite{Bhatta}, with the algebra itself as the parameter. The Galois conjugates of $t$ give, on a fixed definable set, pairs $(\mathfrak b_\tau,\tau)$ with $\tau$ in a Siegel fundamental set and $\mathfrak b_\tau$ rational of multiplicative height at most $c\,d^\kappa$, with at least $d/c$ distinct second coordinates. The counting theorem of Habegger and Pila \cite{HP16}, followed by Orr's dimension argument \cite{Orr21}, and the monodromy then bound $d$ (\cref{prop:count}), and Northcott's theorem gives \cref{thm:main}. Urbanik counts isolated atypical points by the norm of a tensor whose stabilizer is the generic Hodge group of a period subdomain defining them atypically \cite[Thm.~1.10]{Urb25}; we count our points directly, by the norms of generators of $\mathfrak A_t$. For points with at least two non-isogenous simple isogeny factors, finiteness also follows from \cref{thm:heights} by \cite[Prop.~7.27]{UrbDuke}, as in his proof of \cite[Thm.~1.1]{UrbDuke}.

\Cref{sec:types} describes types by their blocks and reduces \cref{thm:classification} to a comparison of dimensions, which \cref{sec:induction} carries out. \Crefrange{sec:setup}{sec:heights} prove \cref{thm:heights}. \Cref{sec:finiteness} deduces \cref{thm:main}, and from it \cref{thm:first} and the corollaries, and describes the points of the excepted types. \Cref{sec:mixed} proves \cref{thm:mixed} and deduces \cref{thm:power-center}, and \cref{sec:a3} proves \cref{a3:thm:wide,cor:a3-heights}.

\subsection{Earlier results}\label{sec:earlier}

For a fixed $E$, finiteness of the points of $C$ isogenous to $E^g$ follows from Orr's theorem on curves with infinitely many points in one isogeny class \cite[Thm.~1.2]{Orr15}, a case of Richard and Yafaev's theorem on subvarieties in which a generalized Hecke orbit is dense \cite[Thm.~1.3]{RY23}. Such a curve is weakly special, and $C$ is not, as it lies in no proper special subvariety and $\GSp_{2g}^{\mathrm{ad}}$ is simple. For the points isogenous to $E^g$ of bounded degree it follows from Cadoret and Tamagawa's uniform open image theorem \cite[Thm.~1.1]{CT13}, as the $\ell$-adic image at such a point has dimension at most four. For the points of \cref{a3:thm:main} it follows in a fixed isogeny class from Orr's theorem, and with the factors without CM fixed up to isogeny from Richard and Yafaev's theorem on hybrid orbits \cite[Thm.~1.4]{RY26}. Daw and Orr proved, for each Hecke--facteur family whose members have codimension at least~$2$, that their large Galois orbits conjecture for the family implies finiteness of the points of $C$ whose smallest special subvariety belongs to it \cite[Thm.~1.6 and Conj.~1.7]{DO21}; the points of \cref{a3:thm:main} lie in infinitely many such families, those isogenous to $F\times B$ in different ones for different quaternion algebras $\End^0(B)$, and those isogenous to $E^2\times F$ with $E$ CM and $F$ without CM in the one of \cite[\S2.E]{DO21}. In $\cA_3$, Bhatta proved finiteness on every Hodge-generic curve of the points $s$ for which $\End(A_s)$ is the ring of integers of an imaginary quadratic field \cite[Thm.~1.7]{Bhatta}, which have the scalar type.

For $g=2$, around a $K$-rational center of type $E^2$ or $E\times\mathrm{CM}$ with everywhere potentially good reduction, Papas bounded the height of $E^2$- and $E\times\mathrm{CM}$-points polynomially in their degree and the number of supersingular places of proximity, with finiteness when that number is bounded \cite[Thm.~1.3 and Cor.~1.4]{PapVadic}, and without the condition on the reduction under two conjectures on Hyodo--Kato cohomology \cite[Thm.~1.5]{PapVadic}; his bound around a center with quaternionic multiplication has the same form \cite[Thm.~1.2]{PapQM}. In $Y(1)^3$, Daw, Orr and Papas bounded the heights of the points of a curve whose coordinates are $j$-invariants of isogenous elliptic curves without CM, around a base point of the same kind, under a condition on the number of their supersingular places of proximity \cite[Thm.~1.8]{DOP25}; in \cite{JasY13} the condition is removed and the Zilber--Pink conjecture for curves in $Y(1)^3$ is proved, and Papas has given an independent proof \cite{PapY13}.

Papas posed the problem in $\cA_g$ of constructing relations among values of $G$-functions that reflect a splitting of an interior center and of the point, with their nontriviality as a separate difficulty \cite[\S5.4]{PapVadic}; in its plain form, with two non-isogenous simple factors with endomorphism ring $\Z$, the type is in \textup{(F2)}, and \cref{thm:power-center} gives finiteness for such points on curves through a point isogenous to $E^g$. Daw and Papas expect that, for an interior center, the codimension of its smallest special subvariety controls both the number of local relations needed away from its supersingular places and the number of those places \cite[\S5.4]{DawPapas}.

Among the results centered where the family degenerates, Daw and Orr proved a lower bound for the Galois orbits of all points with unlikely endomorphisms on curves meeting the zero-dimensional stratum \cite[Thm.~1.1]{DO-LGO}, and Papas bounded the heights of his strongly exceptional points on curves meeting a stratum $\cA_{g-h}$ with $h\ge2$ \cite[Thm.~1.2]{PapIMRN}. Our center is an interior point, as were those of Andr\'e and of Beukers, who studied values of $G$-functions at CM points of $Y(1)$ \cite{And95,Beu93}, and as are those of Papas in \cite{PapQM,PapVadic}, of Daw and Papas, of Daw, Orr and Papas, and of the $\cA_2$ preprint, which allows bad reduction of the center \cite[\S1.2]{OpenAIA2}.

\section{Types and the classification}\label{sec:types}

This section describes types by their blocks, shows that there are finitely many in each genus, and gives the tools for \cref{thm:classification}. The types in \textup{(F)} fail \textup{(iii)} by direct constructions (\cref{lem:free}). For the converse, a dimension criterion gives generation (\cref{lem:criterion}), and generation passes from a type to the types that contain it (\cref{lem:monotone}); \cref{sec:induction} verifies the criterion for the types outside \textup{(F)} made of blocks $\blO{k,b}$.

Throughout, $V$ is a complex vector space of dimension $2g$ with a nondegenerate alternating form $\psi$, and $\dagger$ is the adjoint for $\psi$. A \emph{type} in genus $g$ is the conjugacy class under $\Sp(V)$ of a unital semisimple subalgebra of $\End(V)$ that is stable under $\dagger$ and generated by $1$ and its elements fixed by $\dagger$; we denote a type by any of its members $M$. There are finitely many types in each genus, and the isotypic component of a factor of $M$ isomorphic to $\C$ is nondegenerate (\cref{lem:sym-blocks,lem:types}).

\subsection{Blocks}\label{sec:blocks}

Let $S$ and $X$ be complex vector spaces with nondegenerate bilinear forms $\beta$ and $\beta'$, one symmetric and the other alternating. Then $\beta\otimes\beta'$ is a nondegenerate alternating form on $S\otimes X$, and its adjoint carries $a\otimes1$ to $a^*\otimes1$, where $a^*$ is the adjoint of $a\in\End(S)$ for $\beta$. We use three kinds of blocks, each a space with a nondegenerate alternating form and a unital subalgebra of its endomorphisms stable under the adjoint.
\begin{itemize}
\item $\blO{k,b}$, for $k,b\ge1$: the space $S\otimes X$ with $\beta$ symmetric, $\dim S=k$ and $\dim X=2b$, and the algebra $\End(S)\otimes1\cong M_k(\C)$.
\item $\blS{k,m}$, for even $k\ge2$ and $m\ge1$: the space $S\otimes X$ with $\beta$ alternating, $\dim S=k$ and $\dim X=m$, and the algebra $\End(S)\otimes1\cong M_k(\C)$.
\item $\blU{k,b}$, for $k,b\ge1$: the space $W\oplus W^\vee$ with $W=\C^k\otimes\C^b$ and the form $((w,\phi),(w',\phi'))\mapsto\phi'(w)-\phi(w')$, and the algebra of the operators $a\oplus c^\vee$ with $a,c\in\End(\C^k)\otimes1$, where $c^\vee$ is the transpose of $c$. It is isomorphic to $M_k(\C)\times M_k(\C)$, and the adjoint, $(a\oplus c^\vee)^\dagger=c\oplus a^\vee$, exchanges the two factors.
\end{itemize}
The blocks $\blO{k,b}$ and $\blU{k,b}$ have dimension $2kb$, and $\blS{k,m}$ has dimension $km$. Over $\C$ a nondegenerate symmetric or alternating form is unique up to isomorphism, so a block is determined up to isomorphism by its kind and its two parameters.

\begin{proposition}\label{prop:blocks}
Let $M\subset\End(V)$ be a unital semisimple subalgebra stable under $\dagger$. Then $V$ is the orthogonal sum of $M$-stable subspaces $V_1,\dots,V_r$ such that $M$ is the sum of its restrictions to the $V_i$, and each $V_i$, with $\psi$ and the restriction of $M$, is isomorphic to a block. The unordered list of these blocks depends only on the $\Sp(V)$-conjugacy class of $M$, and two such subalgebras with the same list are conjugate under $\Sp(V)$.
\end{proposition}

\begin{proof}
The adjoint is an anti-automorphism of $\End(V)$ of order $2$ that preserves $M$, so it permutes the minimal central idempotents of $M$. For an orbit $O$ of this permutation let $f_O$ be the sum of its members and $V_O=f_OV$. The $f_O$ are central, fixed by $\dagger$, pairwise orthogonal, and add up to $1$. So $\psi(f_Ov,f_{O'}w)=\psi(v,f_Of_{O'}w)=0$ for $O\ne O'$, $V$ is the orthogonal sum of the $V_O$, which are nondegenerate, and $M=\bigoplus_OMf_O$, with $Mf_O$ acting faithfully on $V_O$. It remains to identify each $V_O$ with a block.

Let $O=\{e\}$. Then $Me\cong M_k(\C)$, and $V_O\cong S\otimes X$ as a module, with $S$ the simple module, $X$ a space of multiplicities, and $Me$ acting as $\End(S)\otimes1$. The bilinear forms $\Phi$ on $S$ with $\Phi(ys,t)=\Phi(s,y^\dagger t)$ for all $y\in\End(S)$ are the module maps $s\mapsto\Phi(s,\cdot)$ from $S$ to $S^\vee$, on which $y$ acts by $\phi\mapsto\phi\circ y^\dagger$. This module has dimension $k$, so it is isomorphic to $S$, and by Schur's lemma these forms make up a line, spanned by a nondegenerate form $\beta$. The transpose of $\beta$ lies on the line, so $\beta$ is symmetric or alternating. For $x,x'\in X$ the form $(s,t)\mapsto\psi(s\otimes x,t\otimes x')$ lies on the line, so it equals $\beta'(x,x')\beta$ for a bilinear form $\beta'$ on $X$. It is nondegenerate, since $S\otimes x$ lies in the radical of $\psi|_{V_O}$ if $\beta'(x,\cdot)=0$, and as $\psi$ is alternating, $\beta'$ is alternating if $\beta$ is symmetric and symmetric if $\beta$ is alternating. So $V_O$ is the block $\blO{k,b}$ with $2b=\dim X$, or $\blS{k,m}$ with $m=\dim X$.

Let $O=\{e,e^\dagger\}$ with $e^\dagger\ne e$. Then $V_1=eV$ and $V_2=e^\dagger V$ are isotropic, as $\psi(ev,ew)=\psi(v,e^\dagger ew)=0$, so $\psi$ puts them in duality, and $\theta(w)=\psi(\cdot,w)|_{V_1}$ identifies $V_2$ with $V_1^\vee$ and $\psi$ with the form of $\blU{k,b}$. For $y\in Me$ we have $\theta(y^\dagger w)=\theta(w)\circ y$, so $y^\dagger$ acts on $V_1^\vee$ as the transpose of $y$. As $Me\cong M_k(\C)$, an isomorphism of modules $V_1\cong\C^k\otimes\C^b$ identifies $V_O$ with $\blU{k,b}$.

The kind and the parameters of the block on $V_O$ are determined by the orbit $O$, by $Mf_O$ and by $\dim V_O$; in the first case $\beta$ is symmetric or alternating as the elements of $Me$ fixed by $\dagger$ have dimension $k(k+1)/2$ or $k(k-1)/2$. None of this changes under conjugation by $\Sp(V)$. Conversely, if $M$ and $M'$ have the same list, symplectic isomorphisms from the $V_O$ to the components of $M'$ with the same blocks, carrying $Mf_O$ onto the corresponding algebras, add up to some $\gamma\in\Sp(V)$ with $\gamma M\gamma^{-1}=M'$.
\end{proof}

\begin{lemma}\label{lem:sym-blocks}
Let $M$ be as in \cref{prop:blocks}, and suppose that $M$ is generated by $1$ and its elements fixed by $\dagger$. Then $M$ has no block $\blS{2,m}$ and no block $\blU{1,b}$. A factor of $M$ isomorphic to $\C$ is then a block $\blO{1,b}$, and its isotypic component is nondegenerate, of dimension $2b$.
\end{lemma}

\begin{proof}
The idempotents $f_O$ are fixed by $\dagger$ and central, so the elements of $M$ fixed by $\dagger$ are the sums of those of the $Mf_O$, and the algebra they generate with $1$ is the sum of the algebras generated in each $Mf_O$. On $\blS{2,m}$ the adjoint on $\End(S)$, for a nondegenerate alternating form on the plane $S$, is $y\mapsto\Tr(y)-y$, so the elements it fixes are scalars. On $\blU{1,b}$ the algebra is $\C\times\C$ with the factors exchanged, and the fixed elements are again scalars. In both cases the generated algebra meets $Mf_O$ only in $\C f_O$. A factor $\C$ of $M$ is then a block $\blO{1,b}$, since $\blS{k,m}$ has $k$ even, and its isotypic component is $V_O$.
\end{proof}

\begin{lemma}\label{lem:types}
Let $s\in\cA_g(\C)$. The algebra $\mathfrak A_s\otimes\C\subset\End(H_1(A_s,\C))$ is unital, semisimple, stable under the adjoint for the form of the polarization, and generated by $1$ and its elements fixed by the adjoint. So a type is a sum of blocks other than $\blS{2,m}$ and $\blU{1,b}$, determined up to symplectic conjugacy by its list, and there are finitely many types in each genus.
\end{lemma}

\begin{proof}
The Rosati involution is the adjoint for the polarization form, and $\mathfrak A_s$ is spanned by the words $x_1\cdots x_n$ in Rosati-symmetric elements, whose adjoints are the words $x_n\cdots x_1$; so $\mathfrak A_s$ is stable under the adjoint and generated by $1$ and its symmetric elements, and so is $\mathfrak A_s\otimes\C$. The Rosati involution is also the adjoint for the Hodge metric, so $\Tr(xx^\dagger)>0$ for nonzero $x\in\mathfrak A_s\otimes\R$, the trace being taken on $H_1(A_s,\R)$. For $x=a+ib$ with $a,b\in\mathfrak A_s\otimes\R$ put $x^\ast=a^\dagger-ib^\dagger$. As $\Tr(ab^\dagger)=\Tr(ba^\dagger)$, we get $\Tr(xx^\ast)=\Tr(aa^\dagger)+\Tr(bb^\dagger)$, which is positive for $x\ne0$. The radical of $\mathfrak A_s\otimes\C$ is a nilpotent ideal stable under $x\mapsto x^\ast$, so for $x$ in it $xx^\ast$ is nilpotent, $\Tr(xx^\ast)=0$ and $x=0$. The rest follows from \cref{prop:blocks,lem:sym-blocks}. Each block has dimension at least $2$, so a type has at most $g$ blocks, each with parameters at most $2g$, and there are finitely many lists.
\end{proof}

In the language of blocks, \textup{(F1)} says that $M$ has a block $\blO{1,b}$ with $b>g/2$, \textup{(F2)} that $M$ consists of two blocks $\blO{1,b_1}$ and $\blO{1,b_2}$, and \textup{(F3)} that it consists of three blocks $\blO{1,b_i}$ and $g$ is $3$ or $4$. Every sum of blocks $\blO{k,b}$ is a type, as the idempotents of the blocks are fixed by $\dagger$ and, in an orthonormal basis of $S$, the elements of $\End(S)$ fixed by the adjoint are the symmetric matrices, which generate $M_k(\C)$. We write $D$ for the commutant of $M$, and say that \textup{(ii)} or \textup{(iii)} holds at $\gamma\in\Sp(V)$ if the condition of \cref{thm:classification} holds for this $\gamma$.

\subsection{Open conditions and the types in \texorpdfstring{\textup{(F)}}{(F)}}\label{sec:free}

The set of $\gamma$ at which \textup{(iii)} holds is Zariski open, since $\dim(D\cap\gamma D\gamma^{-1})$ is the dimension of the kernel of $(x,y)\mapsto x-\gamma y\gamma^{-1}$ on $D\times D$, an upper semicontinuous function of $\gamma$. The set at which \textup{(ii)} holds is open as well: by \cref{lem:words} the algebra generated by $M$ and $\gamma M\gamma^{-1}$ is spanned by the words of length less than $4g^2$ in bases of the two, so generation is the nonvanishing of one of finitely many minors whose entries are polynomials in the entries of $\gamma$ and $\gamma^{-1}$. If \textup{(ii)} holds at $\gamma$, so does \textup{(iii)}, since $D\cap\gamma D\gamma^{-1}$ commutes with $M$ and $\gamma M\gamma^{-1}$, hence with $\End(V)$. As $\Sp(V)$ is irreducible, a nonempty open set of $\gamma$ is dense.

If a connected algebraic subgroup $U\subset\Sp(V)$ commutes with $M$, then $U\cap\gamma U\gamma^{-1}$ commutes with $M$ and $\gamma M\gamma^{-1}$, and if it has positive dimension, its Lie algebra contains a nonzero element of $\mathfrak{sp}(V)\cap D\cap\gamma D\gamma^{-1}$. This element is not a scalar, as a scalar $c$ in $\mathfrak{sp}(V)$ satisfies $c=c^\dagger=-c$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:free}
If $M$ is in \textup{(F)}, then $D\cap\gamma D\gamma^{-1}\ne\C$ for every $\gamma\in\Sp(V)$. So \textup{(ii)} and \textup{(iii)} hold at no $\gamma$.
\end{lemma}

\begin{proof}
The set of $\gamma$ at which \textup{(iii)} fails is closed, so it suffices to find a nonscalar element of $D\cap\gamma D\gamma^{-1}$ for all $\gamma$ in a nonempty open set.

\textup{(F1)}. Let $\blO{1,b}$ be a block of $M$ with $b>g/2$, on the subspace $V_1$. Then $M$ acts on $V_1$ by scalars and preserves $V_1^\perp$. If $b=g$, then $M=\C$ and $D=\End(V)$. Otherwise write $V_1=R_0\oplus Q_0$, orthogonally, with $\dim Q_0=\dim V_1^\perp=2(g-b)$, and let $\gamma_0\in\Sp(V)$ be the identity on $R_0$ and exchange $Q_0$ and $V_1^\perp$ by an isometry and its inverse. Then $V_1\cap\gamma_0V_1=R_0$, which is nondegenerate of dimension $4b-2g$. As $\dim(V_1\cap\gamma V_1)\ge4b-2g$ for every $\gamma$, the subspace $R_\gamma=V_1\cap\gamma V_1$ is nondegenerate of dimension $4b-2g$ for $\gamma$ in a nonempty open set. For such $\gamma$ let $\pi$ be the projection onto $R_\gamma$ along $R_\gamma^\perp$. It kills $V_1^\perp\subset R_\gamma^\perp$ and maps $V_1$ into $V_1$, on which $M$ acts by scalars, so it commutes with $M$; in the same way it commutes with $\gamma M\gamma^{-1}$. It is not a scalar, as $0<4b-2g<2g$.

\textup{(F2)}. Here $V=V_1\oplus V_2$, orthogonally, with $\dim V_i=2b_i$, and $M$ acts on each $V_i$ by scalars. The group $U=\Sp(V_1)\times\Sp(V_2)$ commutes with $M$, and every component of $U\cap\gamma U\gamma^{-1}$ has dimension at least $2\dim U-\dim\Sp(V)=2(b_1-b_2)^2+b_1+b_2>0$.

\textup{(F3)}. Here $V=X_1\oplus X_2\oplus X_3$, orthogonally, with $\dim X_1=\dim X_2=2$ and $\dim X_3=2c$, $c\in\{1,2\}$, and $M$ acts on each $X_i$ by scalars. Let $U=\Sp(X_1)\times\Sp(X_2)\times\Sp(X_3)$, which commutes with $M$, and $X_{12}=X_1\oplus X_2$. For $\gamma\in\Sp(V)$ put $Y_i=\gamma X_i$ and $Y_{12}=Y_3^\perp=Y_1\oplus Y_2$, and consider the following conditions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $Y_3$ meets $X_{12}$ and $X_3$ only in $0$, so that it is the graph of an injective map $\varphi\colon X_3\to X_{12}$, with image $L$; and if $c=1$, then $L$ meets $X_1$ and $X_2$ only in $0$.
\item The projections of $Y_1$ to $X_1$ along $X_2\oplus X_3$ and to $X_2$ along $X_1\oplus X_3$ are isomorphisms.
\end{enumerate}
By the first, $Y_3+X_{12}=V$, so $Y_{12}\cap X_3=(Y_3+X_{12})^\perp=0$ and $Y_{12}$ is the graph of a map $\varphi'\colon X_{12}\to X_3$; by the second, the projection $Z_1$ of $Y_1$ to $X_{12}$ along $X_3$ is the graph of an isomorphism $\chi\colon X_1\to X_2$. Each condition is open and holds for some $\gamma$, so both hold on a nonempty open set. Let $(g_1,g_2)\in\Sp(X_1)\times\Sp(X_2)$, put $u_{12}=g_1\oplus g_2$, and suppose that $u_{12}$ preserves $L$, the form $\beta_L(\varphi x,\varphi x')=\psi(x,x')$ on $L$, and $Z_1$. Then $u_3=\varphi^{-1}u_{12}|_L\varphi$ lies in $\Sp(X_3)$, and $u=u_{12}\oplus u_3\in U$ preserves $Y_3$, the graph of $\varphi$. So it preserves $Y_{12}=Y_3^\perp$, which gives $u_3\varphi'=\varphi'u_{12}$, then $Y_1=\{z+\varphi'z:z\in Z_1\}$, and then $Y_2=Y_1^\perp\cap Y_{12}$. So $u\in U\cap\gamma U\gamma^{-1}$, and it remains to see that these $(g_1,g_2)$ form a group of positive dimension.

If $c=1$, $L$ is the graph of an isomorphism $\lambda\colon X_1\to X_2$, and $u_{12}$ preserves $L$ if and only if $g_2=\lambda g_1\lambda^{-1}$; it then acts on the plane $L$ with determinant $1$, so it preserves $\beta_L$. It preserves $Z_1$ if and only if $g_2\chi=\chi g_1$, that is, if $g_1$ commutes with $\lambda^{-1}\chi$, and the centralizer in $\Sp(X_1)=\mathrm{SL}(X_1)$ of an endomorphism of a plane has positive dimension. If $c=2$, then $L=X_{12}$, and $\beta_L$ restricts on $X_1$ and $X_2$ to alternating forms, which $g_1$ and $g_2$ preserve. So the conditions are that $(g_1,g_2)$ fixes the component $\beta_{12}\in X_1^\vee\otimes X_2^\vee$ of $\beta_L$ and the vector $\chi\in\Hom(X_1,X_2)$. Through $\mathrm{SL}(X_1)\times\mathrm{SL}(X_2)\to\mathrm{SO}(X_1\otimes X_2)$, both are vectors of the four-dimensional orthogonal representation, whose quadratic form on $\Hom(X_1,X_2)$ is a determinant; so $\chi$, an isomorphism, is not isotropic. In $\mathrm{SO}_4$ the stabilizer of $\chi$ has dimension $3$, and its orbit through $\beta_{12}$ lies in the set of vectors with the quadratic value of $\beta_{12}$ and its pairing with $\chi$, which has dimension at most $2$ as $\chi$ is not isotropic; so the stabilizer of the two vectors has positive dimension.
\end{proof}

\subsection{A dimension criterion}\label{sec:criterion}

In this subsection $M$ is a type all of whose blocks are of the form $\blO{k,b}$. We write its blocks as $S_j\otimes X_j$, with forms $\beta_j\otimes\beta'_j$, of parameters $(k_j,b_j)$, $j=1,\dots,r$, so that $\sum_jk_jb_j=g$ and $M=\bigoplus_j\End(S_j)\otimes1$. The subspaces of $V$ invariant under $M$ are the $W=\bigoplus_jS_j\otimes Y_j$ with $Y_j\subset X_j$. Then $W^\perp=\bigoplus_jS_j\otimes Y_j^\perp$, with $Y_j^\perp$ the orthogonal of $Y_j$ for $\beta'_j$, so the radical of $W$ is $\bigoplus_jS_j\otimes(Y_j\cap Y_j^\perp)$. Let $d_j=\dim Y_j$ and $\nu_j=\dim(Y_j\cap Y_j^\perp)$. The vectors $a=(d_j,\nu_j)_j$ that arise are those of integers with $0\le\nu_j\le\min(d_j,2b_j-d_j)$ and $\nu_j\equiv d_j\pmod2$. They are the shapes of invariant subspaces, and we exclude those of $0$ and $V$, with all $d_j=0$ or all $d_j=2b_j$. Put
\[
d(a)=\sum_jk_jd_j,\qquad\nu(a)=\sum_jk_j\nu_j,\qquad s(a)=\sum_j\Bigl(d_j(2b_j-d_j)-\frac{\nu_j(\nu_j-1)}2\Bigr),
\]
and $o(d,\nu)=d(2g-d)-\nu(\nu-1)/2$.

By Witt's theorem the subspaces of $V$ of dimension $d$ whose radical has dimension $\nu$ form one orbit of $\Sp(V)$, and it has dimension $o(d,\nu)$: the radical $R$ ranges over the isotropic subspaces of dimension $\nu$, which form a variety of dimension $\nu(2g-\nu)-\nu(\nu-1)/2$, and given $R$, the subspace is the preimage of a nondegenerate subspace of dimension $d-\nu$ of $R^\perp/R$. The same count in each $X_j$ shows that the invariant subspaces of shape $a$ form a variety of dimension $s(a)$, contained in the orbit of dimension $o(d(a),\nu(a))$. We call a shape nondegenerate if all $\nu_j$ are $0$, and totally isotropic if $\nu_j=d_j$ for all $j$; the invariant subspaces of that shape are then nondegenerate, respectively totally isotropic. Consider the condition
\begin{equation}\label{eq:criterion}\tag{$\ast$}
2s(a)<o(d(a),\nu(a))\quad\text{for every such shape }a\text{ other than those of }0\text{ and }V.
\end{equation}

The condition \eqref{eq:criterion} compares dimensions. For $M$ and $\gamma M\gamma^{-1}$ to have a common invariant subspace, the variety of $M$-invariant subspaces of some shape $a$ and the translate by $\gamma$ of that of a shape $a'$, of dimensions $s(a)$ and $s(a')$, must meet inside an orbit of dimension $o(d(a),\nu(a))$. For general $\gamma$ one expects this only when $s(a)+s(a')\ge o(d(a),\nu(a))$, and \eqref{eq:criterion} excludes it for every pair of nondegenerate or totally isotropic shapes. These suffice, as a degenerate common invariant subspace has a totally isotropic common invariant radical. The types in \textup{(F)} are those for which a common invariant subspace is forced in another way. In \textup{(F2)} and \textup{(F3)} a group of positive dimension commutes with $M$ and meets each of its conjugates in a group of positive dimension, and in \textup{(F1)} the large scalar block of $M$ meets its image under a general $\gamma$ in a nondegenerate subspace (\cref{lem:free}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:criterion}
If $M$ satisfies \eqref{eq:criterion}, then \textup{(ii)} holds for $M$.
\end{lemma}

\begin{proof}
Both $M$ and $\gamma M\gamma^{-1}$ are stable under $\dagger$, as $\gamma^\dagger=\gamma^{-1}$. So if a subspace $W$ other than $0$ and $V$ is invariant under both, so are $W^\perp$ and $W\cap W^\perp$, and $W$ is nondegenerate or $W\cap W^\perp$ is nonzero and totally isotropic. We may therefore take $W$ nondegenerate or totally isotropic. Then $W$ is $M$-invariant of a shape $a$ of the same kind, and $\gamma^{-1}W$ is $M$-invariant of a shape $a'$ of that kind with $d(a')=d(a)$ and $\nu(a')=\nu(a)$. Let $\mathcal S_a$ and $\mathcal S_{a'}$ be the varieties of $M$-invariant subspaces of these shapes, in the orbit $\mathcal O$ of dimension $o=o(d(a),\nu(a))$, and let $I$ be the set of pairs $(\gamma,W)$ with $W\in\mathcal S_a$ and $\gamma^{-1}W\in\mathcal S_{a'}$. Over $W$ its fiber is the preimage of $\mathcal S_{a'}$ under the orbit map $\gamma\mapsto\gamma^{-1}W$ from $\Sp(V)$ onto $\mathcal O$, whose fibers are cosets of a stabilizer of dimension $\dim\Sp(V)-o$. So
\[
\dim I\le s(a)+s(a')+\dim\Sp(V)-o<\dim\Sp(V)
\]
by \eqref{eq:criterion}. There are finitely many shapes, so the $\gamma$ for which $M$ and $\gamma M\gamma^{-1}$ have a common invariant subspace other than $0$ and $V$ lie in a proper closed subset of $\Sp(V)$. Outside it they generate $\End(V)$, by Burnside's theorem.
\end{proof}

\subsection{Larger types}\label{sec:larger}

\begin{lemma}\label{lem:monotone}
Let $M'\subset M$ be unital subalgebras of $\End(V)$. If \textup{(ii)} holds for $M'$ at $\gamma$, it holds for $M$ at $\gamma$. A type $M$ contains the type $M_O$ in which each $\blU{k,b}$ is replaced by $\blO{k,b}$ and each $\blS{k,m}$ by $\blO{k/2,m}$, the other blocks being kept.
\end{lemma}

\begin{proof}
The algebra generated by $M$ and $\gamma M\gamma^{-1}$ contains the one generated by $M'$ and $\gamma M'\gamma^{-1}$. In $\blU{k,b}$, identify $(\C^k)^\vee$ with $\C^k$ and $(\C^b)^\vee$ with $\C^b$ by the standard symmetric forms. Then the block is $\C^k\otimes(\C^b\oplus\C^b)$, its form is the product of the standard symmetric form on $\C^k$ and the standard alternating form on $\C^b\oplus\C^b$, and $a\otimes1$ acts as $a\oplus(a^{\mathsf T})^\vee$, an element of the algebra. So $\End(\C^k)\otimes1$ is the algebra of the block $\blO{k,b}$ on the same space. In $\blS{k,m}$, write $(S,\beta)$ as $\C^{k/2}\otimes\C^2$ with the product of a nondegenerate symmetric and an alternating form. Then $S\otimes X=\C^{k/2}\otimes(\C^2\otimes X)$, with the second factor symplectic of dimension $2m$, and $\End(\C^{k/2})\otimes1\subset\End(S)\otimes1$ is the algebra of the block $\blO{k/2,m}$.
\end{proof}

That every type outside \textup{(F)} satisfies \textup{(ii)}, the remaining implication of \cref{thm:classification}, is proved in \cref{sec:induction}, together with its last statement.

\section{Set-up}\label{sec:setup}

This section fixes what the proof of \cref{thm:heights} uses at every place: the span of the symplectic group acting on the trace-free self-adjoint operators (\cref{prop:span}), the monodromy of the curve (\cref{prop:monodromy}), a bound for the multipliers of the families of isogenies through the center (\cref{lem:multiplier}), and with it the auxiliary prime $\ell$ and the cover of level $\ell$ (\cref{sec:lift}). From now on $g\ge3$, $M$ is a type outside \textup{(F)}, $m=\dim M^0$, and $K$, $C$, $t_0$ and $h$ are as in \cref{thm:heights}. We enlarge $K$ several times, which is harmless by the reductions in \cref{sec:proof-height}.

\subsection{Self-adjoint operators}\label{sec:selfadjoint}

Let $V$ be a vector space of dimension $2g$ over a field of characteristic $0$ with a nondegenerate alternating form $\psi$, and let $\dagger$ be the adjoint for $\psi$. Write $\cP(V)$ for the self-adjoint endomorphisms of $V$, $\cP^0(V)$ for the trace-free ones, and $\langle D,D'\rangle=\Tr(DD')$. A symplectic basis $e_1,\dots,e_g,f_1,\dots,f_g$ has $\psi(e_i,f_j)=\delta_{ij}$ and $\psi(e_i,e_j)=\psi(f_i,f_j)=0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:wedge}
For $u,v\in V$ let $X_{u\wedge v}(w)=\psi(w,v)u-\psi(w,u)v$. Then $u\wedge v\mapsto X_{u\wedge v}$ is an $\Sp(V)$-equivariant isomorphism $\Lambda^2V\to\cP(V)$, and $\Tr X_{u\wedge v}=2\psi(u,v)$. In a symplectic basis, $X_{e_i\wedge f_i}$ is the projection onto $\langle e_i,f_i\rangle$ along the other planes, so $\sum_iX_{e_i\wedge f_i}=1$. The space $\cP^0(V)$ has dimension $g(2g-1)-1$, and $\langle\,,\rangle$ is nondegenerate on it.
\end{lemma}

\begin{proof}
An endomorphism $X$ is self-adjoint exactly when $\omega_X(w,w')=\psi(Xw,w')$ is alternating, and $\omega_{X_{u\wedge v}}=\psi(u,\cdot)\wedge\psi(v,\cdot)$. So the map is the isomorphism $\Lambda^2V\cong\Lambda^2V^\vee$ given by $\psi$, followed by $\omega\mapsto X$. The trace and the projections are direct computations. The trace form on $\End(V)$ is nondegenerate and $\dagger$ is an isometry for it, so its two eigenspaces are orthogonal and the form is nondegenerate on $\cP(V)$. As $\langle1,1\rangle=2g\ne0$, it is nondegenerate on $\cP^0(V)=1^\perp\cap\cP(V)$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:span}
Over $\C$, $\cP^0(V)$ is an irreducible representation of $\Sp(V)$, and the linear span of the image of $\Sp(V)$ in $\End(\cP^0(V))$ is all of $\End(\cP^0(V))$.
\end{proposition}

\begin{proof}
By \cref{lem:wedge}, $\cP^0(V)$ is the kernel of the contraction $\Lambda^2V\to\C$, $u\wedge v\mapsto\psi(u,v)$, which is the second fundamental representation of $\Sp(V)$ and is irreducible. By Burnside's theorem the linear span of the image of $\Sp(V)$ in $\End(\cP^0(V))$ is then all of $\End(\cP^0(V))$.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:coefficients}
Let $\Gamma\subset\Sp(V)$ be a Zariski-dense subgroup, acting on $\cP^0(V)$ by conjugation, $V'$ a second such space and $\Psi\colon\cP^0(V)\to\cP^0(V')$ a linear isomorphism.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b\in\cP^0(V')$ and $y\in\cP^0(V)$ are nonzero, then $\gamma\mapsto\langle b,\Psi\gamma y\rangle$ is not constant on $\Gamma$.
\item If $\langle b,\Psi\gamma y\rangle=\langle c,\Psi\gamma z\rangle$ for all $\gamma\in\Gamma$, then $b\otimes y=c\otimes z$ in $\cP^0(V')\otimes\cP^0(V)$.
\end{enumerate}
\end{corollary}

\begin{proof}
We follow the proof of \cite[Lemma~7.2]{OpenAIA2}. Both identities are polynomial in $\gamma$, so they hold on $\Sp(V)$; the identity in (ii), being linear in $\gamma$, then holds on the span $\End(\cP^0(V))$ (\cref{prop:span}). In (i) the identity on $\Sp(V)$ gives $\langle b,\Psi(\gamma-1)y\rangle=0$ for all $\gamma$; the vectors $(\gamma-1)y$ span an invariant subspace, nonzero because $\cP^0(V)$ is irreducible and nontrivial, so they span $\cP^0(V)$, and then $b=0$ by \cref{lem:wedge}. In (ii) the identity on the span gives $\langle \Psi^*b,\Phi y\rangle=\langle \Psi^*c,\Phi z\rangle$ for every endomorphism $\Phi$, with $\Psi^*$ the adjoint; hence $\Psi^*b\otimes y=\Psi^*c\otimes z$, and $\Psi^*$ is injective.
\end{proof}

The next lemma bounds the length of the words that span an algebra of matrices; it turns the generation in \cref{thm:classification}(ii) into the vanishing of minors.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:words}
Let $k$ be a field and $X_1,\dots,X_q\in M_n(k)$. The words of length at most $n^2-1$ in the $X_i$, the empty word $1$ included, span the $k$-algebra generated by $1$ and the $X_i$.
\end{lemma}

\begin{proof}
Let $F_j$ be the span of the words of length at most $j$. Then $F_{j+1}=F_j+\sum_iF_jX_i$, so $F_{j+1}=F_j$ implies $F_{j+2}=F_{j+1}$, and the $F_j$ increase strictly until they become stable. The stable space contains $1$ and is closed under right multiplication by the $X_i$, so it is the generated algebra. As $\dim F_0=1$ and $\dim F_j\le n^2$, the $F_j$ are stable from $j=n^2-1$ on.
\end{proof}

\subsection{The curve and its monodromy}\label{sec:curve}

For $n\ge3$ let $\cA_{g,n}$ be the moduli scheme of principally polarized abelian schemes of relative dimension $g$ with a full symplectic level-$n$ structure. It is smooth and quasi-projective over $\Z[1/n]$ \cite[Cor.~1.4.1.12, Rem.~1.4.1.9 and Rem.~1.4.1.13]{Lan13}. Fix primes $\ell_1\ne\ell_2$, both at least $3$, and put $N=\ell_1\ell_2$. After enlarging $K$, let $S_0$ be the normalization of a geometrically irreducible component of the preimage of $C$ in $\cA_{g,N}\otimes K$, with its abelian scheme, and let $t_0\in S_0(K)$ lie over the center. The forgetful map $\cA_{g,N}\to\cA_g$ is finite, so $S_0\to\tilde C$ is finite. Since $S_0$ maps to $\cA_{g,\ell_1}$ and to $\cA_{g,\ell_2}$, it has an integral model at every residue characteristic. We enlarge $K$ so that the endomorphisms of $A_{t_0}$ are defined over it.

On a smooth curve $S$ with a principally polarized abelian scheme $A\to S$ let $H=H_1^{\mathrm{dR}}(A/S)$, with its Gauss--Manin connection and polarization form, and let $\cP^0\subset\End(H)$ be the horizontal subbundle of trace-free self-adjoint endomorphisms. If $(S,A)$ has a model over the number field $K$, then for $\tau\in\Hom(K,\Qbar)$ we write $S^\tau$ for the conjugate of that model. We fix an embedding $\Qbar\subset\C$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:monodromy}
Let $S$ be a smooth connected curve over $\C$ and $A\to S$ a principally polarized abelian scheme whose classifying map $S\to\cA_g$ is quasi-finite, with image in no proper special subvariety.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The connected algebraic monodromy group of $H$ is $\Sp_{2g}$.
\item The same holds on a finite cover of $S$, on a nonempty open subset, on every conjugate $S^\tau$, and for the pullback to a smooth connected variety with a nonconstant map to $S$.
\item Let $W^\circ$ be a smooth connected variety with nonconstant maps $\varpi$ to $S$ and $\varpi'$ to $S'$, where $S'$ is another such curve. Then either the connected monodromy group of $\varpi^*\cP^0\oplus \varpi'^*\cP^0$ is the product of the images of $\Sp_{2g}$, or there are a positive integer $\mu$, a simply connected open subset $U$ of $W^\circ(\C)$ in the complex topology and polarized isogenies $f_w\colon A_{\varpi(w)}\to A_{\varpi'(w)}$ of multiplier $\mu$, $w\in U$, that are horizontal in $w$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the proof of \cite[Prop.~3.3]{OpenAIA2}, and in (c) we use Goursat's lemma and the automorphisms of $\Sp_{2g}$ as Daw and Orr do \cite[Prop.~6.8 and Lemmas~6.9--6.10]{DO-LGO}. (a) The generic Mumford--Tate group of $H$ is $\GSp_{2g}$, as the image of $S$ lies in no proper special subvariety. By Andr\'e's theorem \cite[\S5, Thm.~1]{And92}, at a Hodge-generic point the connected monodromy group is a normal subgroup of the derived group $\Sp_{2g}$ of $\GSp_{2g}$, which is almost simple, so it is $1$ or $\Sp_{2g}$. If it were $1$, then on a finite cover the period map would lift to the Siegel space, which is a bounded domain. Its bounded coordinates would extend over the punctures and be constant on the completed curve, and $S$ would map to a point.

(b) A subgroup of finite index has the same connected Zariski closure, and the fundamental group of a nonempty open maps onto that of $S$. A conjugate of a curve in no proper special subvariety is again one, so (a) applies to $S^\tau$. Given a nonconstant map $W^\circ\to S$, a curve in $W^\circ$ on which it is nonconstant is, after normalization and removal of finitely many points, a finite cover of an open subset of $S$, and its monodromy lies in that of $W^\circ$.

(c) By (b) both projections of the connected monodromy group are $\Sp_{2g}$. Its image $G_{12}$ in the product $G_1\times G_2$ of two copies of $\mathrm{PGSp}_{2g}$ is connected with surjective projections. Each $G_i$ is simple with trivial center, so the kernel of each projection of $G_{12}$ is trivial or the whole other factor. Thus $G_{12}=G_1\times G_2$, which is the first case, or $G_{12}$ is the graph of an isomorphism $\varphi\colon G_1\to G_2$ over $\Q$ (in rational symplectic bases of $H$ and $H'$ at a point of $W^\circ$). In the second case, the generic Mumford--Tate group $\mathbf T$ of $H\oplus H'$ normalizes $G_{12}$. By Andr\'e's theorem the connected monodromy group is a product of simple factors of the derived group of $\mathbf T$, each of which the connected group $\mathbf T$ preserves. The normalizer of a graph is the graph, as the centers are trivial, so the image of $\mathbf T$ lies in the graph. The Dynkin diagram $C_g$ has no nontrivial automorphism, so $\varphi$ is conjugation by a unique element of $\mathrm{PGSp}_{2g}(\Qbar)$, which is therefore rational, and it lifts to $u\in\GSp_{2g}(\Q)$ because $H^1(\Q,\mathbb G_m)=1$. The Hodge cocharacters then satisfy $h_2=c\cdot uh_1u^{-1}$ for a character $c$ of the Deligne torus. Both polarizations take values in $\Q(1)$, so $c^2=1$, $c=1$, and $u$ is an isomorphism of Hodge structures; its multiplier is positive because both polarizations are positive, and an integral multiple of $u$ is a polarized isogeny. Every Mumford--Tate group on a simply connected open $U$ lies in the transport of $\mathbf T$, so the transport of this multiple is a polarized isogeny at every point of $U$.
\end{proof}

The lift of the curve to the Siegel space $\mathfrak H_g$ is what bounds the multipliers below, and it gives the count in \cref{sec:finiteness} its monodromy. Let $\Gamma(N)\subset\Sp_{2g}(\Z)$ be the principal congruence subgroup of level $N$. It acts freely on $\mathfrak H_g$, as $N\ge3$. The reductions modulo $N$ of all integral symplectic bases are symplectic for the Weil pairing and one primitive $N$-th root of unity, and on each connected component of $\cA_{g,N}(\C)$ the level structures, as bases of the $N$-torsion, are symplectic for the $u$-th power of that root, with $u\in(\Z/N)^\times$ depending on the component. We fix for each component a uniformization by $\mathfrak H_g$, a covering with group $\Gamma(N)$, such that a point of $\mathfrak H_g$ over a point of $\cA_{g,N}(\C)$ gives an integral symplectic basis of $H_1$ of the abelian variety there that is compatible with its level structure, that is, reduces modulo $N$ to the level basis composed with $\diag(I_g,u^{-1}I_g)$. We write $\pi_N$ for all of them. For $\tau\in\Hom(K,\Qbar)$ let $\mathcal D_\tau\subset \cA_{g,N}(\C)$ be the closure of the image of $S_0^\tau(\C)$. It is an irreducible closed curve, and its image in $\cA_g$, the closure of $\tau(C)$, lies in no proper special subvariety. We write $\mathcal D^{\mathrm{reg}}$ for the smooth locus of a curve $\mathcal D$.

\begin{lemma}\label{lem:components}
Let $\mathcal D\subset \cA_{g,N}(\C)$ be an irreducible closed curve whose image in $\cA_g$ lies in no proper special subvariety, and let $\pi_N\colon\mathfrak H_g\to \cA_{g,N}(\C)$ be the uniformization of the component that contains it.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pi_N^{-1}(\mathcal D)$ is a closed analytic subset of $\mathfrak H_g$ of pure dimension $1$. Its irreducible components are the closures $\bar U$ of the connected components $U$ of $\pi_N^{-1}(\mathcal D^{\mathrm{reg}})$. They are countably many, and finitely many pass through each point.
\item For such $U$ let $\Delta_U\subset\Gamma(N)$ be the stabilizer of $U$. Then $\Delta_U\backslash U\cong\mathcal D^{\mathrm{reg}}$, and $\Delta_U$ is the monodromy group of the universal abelian scheme over $\mathcal D^{\mathrm{reg}}$, in the basis given by a point of $U$. Its Zariski closure is $\Sp_{2g}$, and it stabilizes $\bar U$.
\item The stabilizer in $\Sp_{2g}(\R)$ of an irreducible component $Y$ of $\pi_N^{-1}(\mathcal D)$ is discrete.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow the first steps of the proof of \cite[Prop.~3.4]{OpenAIA2}. (i) As $\pi_N$ is a covering, $\pi_N^{-1}(\mathcal D)$ is a closed analytic subset of pure dimension $1$ whose regular locus is $\pi_N^{-1}(\mathcal D^{\mathrm{reg}})$, and the irreducible components of a reduced analytic set are the closures of the connected components of its regular locus. They are countably many, as $\mathfrak H_g$ is second countable, and locally finite.

(ii) The restriction of $\pi_N$ to $\pi_N^{-1}(\mathcal D^{\mathrm{reg}})$ is a principal $\Gamma(N)$-covering of $\mathcal D^{\mathrm{reg}}$. Two points of $U$ over one point of $\mathcal D^{\mathrm{reg}}$ differ by a unique element of $\Gamma(N)$, which then maps $U$ to itself; so $\Delta_U$ acts simply transitively on the fibers of the connected covering $U\to\mathcal D^{\mathrm{reg}}$, and $\Delta_U\backslash U\cong\mathcal D^{\mathrm{reg}}$. Hence $\Delta_U$ is the image of $\pi_1(\mathcal D^{\mathrm{reg}})$ under the monodromy of this covering, which is the monodromy of the integral homology of the universal abelian scheme in the basis given by a base point of $U$. The curve $\mathcal D^{\mathrm{reg}}$ is smooth and connected, with a quasi-finite map to $\cA_g$ whose image lies in no proper special subvariety, so the Zariski closure of $\Delta_U$ is $\Sp_{2g}$ by \cref{prop:monodromy}(a). An element of $\Delta_U$ maps $U$, and hence $\bar U$, to itself.

(iii) Let $L_Y$ be the stabilizer. If $g_n\in L_Y$ and $g_n\to g$, then $gY\subset Y$ as $Y$ is closed, and the same argument for $g_n^{-1}$ gives the reverse inclusion. So $L_Y$ is a closed subgroup of the Lie group $\Sp_{2g}(\R)$. By (i) and (ii), $Y=\bar U$ for some $U$ and $\Delta_U\subset L_Y$, so the Lie algebra of $L_Y$ is invariant under $\mathrm{Ad}(\Delta_U)$. The stabilizer of a linear subspace of $\mathfrak{sp}_{2g}(\R)$ under the adjoint action is algebraic, so by Zariski density the Lie algebra of $L_Y$ is invariant under $\Sp_{2g}(\R)$, hence an ideal of the simple Lie algebra $\mathfrak{sp}_{2g}(\R)$. If it were everything, $L_Y$ would contain the connected group $\Sp_{2g}(\R)$, which is transitive on $\mathfrak H_g$, of dimension $g(g+1)/2>1$. So it is zero, and $L_Y$ is discrete.
\end{proof}

\subsection{The center}\label{sec:center}

Let $V=H_1(A_{t_0}(\C),\Z)$, with its unimodular polarization form $\psi$, and let $\Gamma\subset\Sp(V)$ be the monodromy group of $S_0$ at $t_0$; by \cref{prop:monodromy} its Zariski closure is $\Sp(V_\Q)$. For each $\tau\in\Hom(K,\Qbar)$ we fix a point $o_\tau\in\mathfrak H_g$ over the image of $\tau(t_0)$ in $\mathcal D_\tau$, that is, an integral symplectic basis of $H_1(A_{t_0}^\tau(\C),\Z)$ compatible with the level structure, and we use the basis given by $o_{\mathrm{id}}$ on $V$. Let $\mathcal C_\tau$ be the finite set of irreducible components of $\pi_N^{-1}(\mathcal D_\tau)$ through $o_\tau$ (\cref{lem:components}(i)).

Write $\mathfrak A=\mathfrak A_{t_0}$, and let $B_1,\dots,B_m\in\End(A_{t_0})$ be a basis of the space $\cP^0(A_{t_0})$ of trace-free Rosati-symmetric elements of $\End^0(A_{t_0})$. The Rosati-symmetric elements of $\End^0(A_{t_0})$ are $\Q\oplus\cP^0(A_{t_0})$, so $1$ and the $B_i$ generate $\mathfrak A$. As $t_0$ has type $M$, a symplectic isomorphism $V\otimes\C\to\C^{2g}$ carries $\mathfrak A\otimes\C$ to $M$, and then $\cP^0(A_{t_0})\otimes\C$ to $M^0$.

For $\tau\in\Hom(K,\Qbar)$ write $A_0=A_{t_0}$ and $A_0^\tau$ for its conjugate. For a homomorphism $f\colon A_0\to A_0^\tau$ write $f^\dagger=\lambda_0^{-1}f^\vee\lambda_0^\tau$, where $\lambda_0$, $\lambda_0^\tau$ are the principal polarizations; $f$ is a polarized isogeny of multiplier $\mu$ when $f^\dagger f=\mu$ for an integer $\mu>0$. The proof meets families of such isogenies over subvarieties through the center, and the next lemma bounds their primitive multipliers. The lemma bounds them only for families over a variety that maps nonconstantly to $S_0$, and the homomorphisms at the center alone can have unbounded primitive multipliers. For instance, let $A_{t_0}=E^{g-1}\times F$ with the product polarization, where $E$ and $F$ are non-isogenous elliptic curves and $F$ has CM by an imaginary quadratic field $k'$, take $u\in k'$ with $\bar u=-u\ne0$, and let $z_n\in\End^0(A_{t_0})$ be $1$ on $E^{g-1}$ and $(n+u)/(n-u)$ on $F$. Then $z_n$ is central, so it commutes with every $B_i$, $z_n^\dagger z_n=1$, and the $z_n$, $n\ge1$, lie on distinct rational lines. As a homomorphism $f$ of multiplier $\mu$ has $\Tr(f^\dagger f)=2g\mu$, the primitive endomorphisms on these lines have unbounded multipliers.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:multiplier}
There is an integer $\mu_C\ge1$, depending only on $S_0$, $t_0$ and the points $o_\tau$, with the following property. Let $\rho\in\Hom(K,\Qbar)$, let $\tilde W$ be a normal connected variety over $\Qbar$ with a nonconstant morphism $\varpi\colon\tilde W\to S_0$ and a morphism $\varpi'\colon\tilde W\to S_0^\rho$, and let $f\colon\varpi^*A\to\varpi'^*A^\rho$ be a homomorphism of abelian schemes with $f^\dagger f=\mu\in\Z_{>0}$. If $w_0$ is a smooth point of $\tilde W$ with $\varpi(w_0)=t_0$ and $\varpi'(w_0)=\rho(t_0)$, then the primitive generators of $\Q f_{w_0}\cap\Hom(A_{t_0},A_{t_0}^\rho)$ have multiplier at most $\mu_C$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Prop.~3.4]{OpenAIA2}, with a condition at the center in place of its finite-area step. For $\rho\in\Hom(K,\Qbar)$, $Y\in\mathcal C_{\mathrm{id}}$ and $Y'\in\mathcal C_\rho$, the set of $\gamma\in\Sp_{2g}(\R)$ with $\gamma Y=Y'$ and $\gamma o_{\mathrm{id}}=o_\rho$ is finite. Indeed, if $\gamma_1$ is one of them, any other $\gamma$ has $\gamma_1^{-1}\gamma$ in the intersection of the stabilizer of $Y$, which is discrete and closed (\cref{lem:components}(iii)), with the stabilizer of $o_{\mathrm{id}}$, which is compact. Let $\mathcal G$ be the finite set of all such $\gamma$, for all $\rho$ and all pairs $(Y,Y')$. For $\gamma\in\mathcal G$, the matrices $\Phi\in M_{2g}(\Q)$ with $\Phi^{\mathsf T}J\Phi=\nu J$, $\nu>0$, and $\nu^{-1/2}\Phi=\gamma$ lie, if there are any, on one rational line, since two of them differ by a positive real factor that must be rational. Let $\mu_C$ be the largest multiplier of a primitive integral matrix on one of these lines, or $1$.

Let $f$ and $w_0$ be as in the statement. On a ball $B\ni w_0$ in the smooth locus of $\tilde W(\C)$, extend the bases of $H_1(A_{t_0}(\C),\Z)$ and $H_1(A_{t_0}^\rho(\C),\Z)$ given by $o_{\mathrm{id}}$ and $o_\rho$ to flat frames of the integral homology of $\varpi^*A$ and $\varpi'^*A^\rho$, and let $\tilde\varpi,\tilde\varpi'\colon B\to\mathfrak H_g$ be the period maps in these frames. The level structures are constant in flat frames, so $\pi_N\circ\tilde\varpi$ and $\pi_N\circ\tilde\varpi'$ are the maps to $\cA_{g,N}(\C)$ induced by $\varpi$ and $\varpi'$, and $\tilde\varpi(B)\subset\pi_N^{-1}(\mathcal D_{\mathrm{id}})$, $\tilde\varpi'(B)\subset\pi_N^{-1}(\mathcal D_\rho)$, with $\tilde\varpi(w_0)=o_{\mathrm{id}}$ and $\tilde\varpi'(w_0)=o_\rho$. A homomorphism of abelian schemes is horizontal, so $f$ has a constant integral matrix $\Phi$ in these frames, with $\Phi^{\mathsf T}J\Phi=\mu J$, and as each $f_w$ is an isogeny of Hodge structures, $\tilde\varpi'=\gamma\tilde\varpi$ on $B$ with $\gamma=\mu^{-1/2}\Phi$. As $\tilde W$ is irreducible and $\varpi$ is nonconstant, $\varpi$ is nonconstant on $B$, and so is $\tilde\varpi$, as $S_0\to\mathcal D_{\mathrm{id}}$ is finite. So there is a holomorphic disk $\Delta\subset B$ through $w_0$ on which $\tilde\varpi$ is nonconstant. Its image is an irreducible one-dimensional germ at $o_{\mathrm{id}}$ in $\pi_N^{-1}(\mathcal D_{\mathrm{id}})$, so it lies in some $Y\in\mathcal C_{\mathrm{id}}$, and $\gamma$ maps it to a germ at $o_\rho$ that lies in some $Y'\in\mathcal C_\rho$. The irreducible curves $\gamma Y$ and $Y'$ share a one-dimensional germ, so $\gamma Y=Y'$, and $\gamma o_{\mathrm{id}}=o_\rho$. So $\gamma\in\mathcal G$. The primitive generators of $\Q f_{w_0}\cap\Hom(A_{t_0},A_{t_0}^\rho)$ have as matrices the two primitive integral matrices on the line of $\Phi$, so their multiplier is at most $\mu_C$.
\end{proof}

When $K$ is enlarged later, we apply \cref{lem:multiplier} to the restrictions $\rho|_K$ of embeddings of the larger field, with this $K$, so $\mu_C$ is fixed before the prime $\ell$ of \cref{sec:lift} is chosen.

\subsection{The auxiliary prime and the cover}\label{sec:lift}

Fix a prime $\ell\nmid N$ with $\ell^2>8g\mu_C$. Let $\varphi_0\colon A_{t_0}[\ell]\to V/\ell V$ be the reduction of the frame, $s_0=(t_0,\varphi_0)$, and let $S$ be the component through $s_0$ of the cover of $S_0$ that parametrizes full symplectic level-$\ell$ structures $A[\ell]\to V/\ell V$ (for the Weil pairing with a fixed root of unity). It maps to $\cA_{g,N\ell}$. We enlarge $K$ so that it contains $\mu_\ell$, $A_{t_0}[\ell]$ is rational over it, and $S$ is defined and geometrically irreducible over it. Let $\bar\Gamma\subset\Sp(V/\ell V)$ be the reduction of $\Gamma$. A point of $S$ is a pair $s=(t,\varphi)$ with $A_s=A_t$, and we call $\varphi$ its marking.

\begin{lemma}\label{lem:lift}
Let $t\in S_0(\Qbar)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The fiber of $S$ over $t$ is $\{(t,\bar\gamma\varphi):\bar\gamma\in\bar\Gamma\}$ for any one of its points $(t,\varphi)$.
\item Every point $s$ of $S$ over $t$ has $[K(s):K]\le|\bar\Gamma|\,[K(t):K]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Over $\C$, transport of $\varphi_0$ around a loop at $t_0$ with monodromy $\gamma$ gives $\bar\gamma^{-1}\varphi_0$, so the fiber over $t_0$ is $\bar\Gamma\varphi_0$, and transport along a path gives the same over $t$. (ii) The group $\mathrm{Gal}(\Qbar/K(t))$ permutes the fiber, which has at most $|\bar\Gamma|$ points by (i).
\end{proof}

From now on we work on $S$, with $s_0$ as center. On $S$ fix a rational function $x$ with a simple zero at $s_0$, an affine open $S^\circ\ni s_0$ on which $x$ is regular, with coordinates $u=(u_1,\dots,u_k)$, and a symplectic frame of $H$ that is regular and invertible on $S^\circ$. Let $T(a)$ be the matrix in this frame of the horizontal transport of $H$ to $s_0$ from the point of the branch at $s_0$ where $x=a$, a symplectic matrix, and $f_\nu(a)$ the expansion of $u_\nu$ on that branch. For a matrix $X$ put $Y(a)X=T(a)XT(a)^{-1}$, the transport of endomorphisms. We do the same for each conjugate $S^\tau$, $\tau\in\Hom(K,\Qbar)$, conjugating all choices; the germs we use are $T$, $T^{-1}$ and the $f_\nu$, and their conjugates. We write $H_{s_0}=H_1^{\mathrm{dR}}(A_{t_0}/K)$, with the frame at $s_0$ as basis, so that $\End(H_{s_0})=M_{2g}(K)$. We omit the finitely many $s$ outside $S^\circ$, the zeros of $x$, including $s_0$, and the zeros of $\varsigma_1\varsigma_2$, for the sections $\varsigma_1,\varsigma_2$ fixed in the proof of \cref{lem:frames}; being finitely many, they do not affect \cref{thm:heights}. For a point $s$ of $S$ over a point of type $M$ let $a=x(s)$, so that $a\ne0$, and let $L$ be the field generated over $K(s)$ by the endomorphisms of $A_s$. Then $P_1,\dots,P_m$ is a basis of $\cP^0(A_s)$ of integral endomorphisms (chosen in \cref{prop:endomorphisms}), $\mathbf P$ lists the $4g^2m$ entries of their matrices in the frame at $s$, $P_j'=\rho(P_j)$ for $\rho\in\Hom(L,\Qbar)$, and $B_i'=\rho(B_i)$.

\section{Local equations}\label{sec:local}

This section gives, at each place where the lift $s$ of a point of type $M$ is close to $s_0$, a system of equations of fixed form in $a$ and the coordinates $\mathbf P$, and for the paired system also in $R$ and the coordinates $\mathbf P'$ of the $P_j'$ (\cref{prop:systems}), whose only constants that depend on $s$ are integer traces of controlled height (\cref{lem:coefficients}). Throughout, $s$ is a point of $S$ over a point of type $M$, with $a$, $L$, the $P_j$ and $\mathbf P$ as in \cref{sec:lift}.

\subsection{The finite set and the comparison}\label{sec:comparison}

Let $D_0\subset M_{2g}(K)=\End(H_{s_0})$ be the commutant of $B_1,\dots,B_m$, with a $K$-basis $1,D_1,\dots,D_{r_D}$, and let $N^-_0\subset M_{2g}(K)$ be the space of $n$ with $nB_i=-B_in$ for all $i$, with a $K$-basis $n_1,\dots,n_{r_N}$. The chart data of a conjugate $S^\tau$ are a smooth affine model of its $S^\circ$ over the ring of integers with finitely many primes inverted, with $s_0$ extending to a section along which $x$ is \'etale, and the morphism from the model to $\cA_{g,N\ell}$. They also include the frame and its inverse, as bases of the de Rham homology of the abelian scheme on the model, and the $B_i$, $D_k$ and $n_k$. We take the model, after inverting finitely many more primes, to be the complement of a divisor \'etale over the base in a smooth proper model of the smooth projective completion of $S^\tau$. Let $\cS$ be the set of primes consisting of $\ell_1$, $\ell_2$, $\ell$, the primes $p\le\mu_C$, the primes at which $A_{t_0}$ has bad reduction, the primes inverted in these models, and the primes below which the chart data of some conjugate are not integral. At a place $v$ over $p\notin\cS$ the \emph{residue disk} of $s_0$ is the set of points of $S$ that extend to integral points of the model with the same reduction as $s_0$; on it $x$ is a bijection onto the open unit disk.

At each place $v$ of $K$, archimedean or finite, let $\varrho_v$ be the minimum of $1$ and the common radius of convergence, in the coordinate $x$, of the germs of \cref{sec:lift} and their conjugates. At each archimedean place, and at each place over $\cS$ where $A_{t_0}$ has potentially good reduction, we fix a closed disk $\Delta_v$ about $s_0$ in the coordinate $x$, of radius at most $\varrho_v/2$. At a place over $p\in\cS$ we take it, after a fixed finite extension over which $A_{t_0}$ has good reduction, inside the set of points whose image in $\cA_{g,\ell_i}$ ($\ell_i\ne p$) has the same reduction as $s_0$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:comparison}
Let $v$ be a place of $L$ over $p\notin\cS$ with $s$ in the residue disk of $s_0$ and $|a|_v<p^{-1/(p-1)}$, or over $p\in\cS$ with $A_{t_0}$ potentially good at $v$ and $s\in\Delta_v$. There are a finite extension $L'$ of $L_v$, over which $A_{t_0}$ and $A_s$ have good reduction with the same polarized special fiber $\bar A$, whose residue field is a field of definition of all endomorphisms of $\bar A_{\bar\F_p}$, and an injective homomorphism of $\Q$-algebras $\iota\colon\End(\bar A)\otimes\Q\to\End(H_{s_0})\otimes_KL'$ with
\[
\iota(\bar e)=e\ \ (e\in\End(A_{t_0})),\qquad\iota(\bar e)=Y(a)e\ \ (e\in\End(A_s)),\qquad\Tr\iota(c)=\Tr(c\mid V_{\ell'}\bar A),
\]
where the bars denote reductions, $e\in\End(A_s)$ acts on $H_s$ in the frame at $s$, and $\ell'\ne p$ is any prime. If $\iota(c)$ is a scalar, then $c\in\Q$. If $p\notin\cS$, the markings of $s$ and $s_0$ reduce to one and the same isomorphism $\bar A[\ell]\to V/\ell V$, compatibly with the reduction of endomorphisms.
\end{proposition}

\begin{proof}
We follow the proof of \cite[Prop.~6.2]{OpenAIA2}. Let $\bar u$ be the common special point, on $\cA_{g,N\ell}$ if $p\notin\cS$ and on $\cA_{g,\ell_i}$ with $\ell_i\ne p$ otherwise, both smooth over $W(k')$, where $k'$ is the residue field of $L'$. Let $\mathfrak S$ be the $p$-adic completion of an affine open subscheme of that scheme containing $\bar u$, which is formally smooth over $W(k')$, and $\mathfrak X\to\mathfrak S$ the universal abelian scheme. The points $s_0$ and $s$ give $\mathcal O_{L'}$-valued points $\theta_0,\theta_1$ of $\mathfrak S$, congruent modulo the maximal ideal. The relative de Rham cohomology $H^\vee$ of $\mathfrak X/\mathfrak S$ with its Gauss--Manin connection is an $F$-crystal, so the connection gives the Taylor isomorphism $\varepsilon=\varepsilon(\theta_1,\theta_0)\colon\theta_1^*H^\vee\otimes L'\to\theta_0^*H^\vee\otimes L'$, from the cohomology of $A_s$ to that of $A_{t_0}$ \cite[Rem.~2.9]{BO83}. As $\mathfrak S$ is formally smooth over $W(k')$, $\bar u$ lifts to a $W(k')$-valued point $\theta_W$. By \cite[Rem.~2.9]{BO83}, for $i=0,1$ the Berthelot--Ogus isomorphism $\theta_i^*H^\vee\otimes L'\cong H^1_{\mathrm{cris}}(\bar A/W(k'))\otimes L'$ \cite[(2.4.2)]{BO83} is $\varepsilon(\theta_i,\theta_W)$ followed by the canonical isomorphism $\theta_W^*H^\vee\cong H^1_{\mathrm{cris}}(\bar A/W(k'))$, whatever the ramification of $L'$. As Taylor isomorphisms compose, $\varepsilon=\varepsilon(\theta_0,\theta_W)^{-1}\varepsilon(\theta_1,\theta_W)$. Pulled back to the branch of $S$ at $s_0$, $\varepsilon$ is the Taylor series in $x$ of the horizontal transport of $H^\vee$ from the point $x=a$ to $s_0$, wherever this series converges at $a$; the transport of homology is $(\varepsilon^{-1})^\vee$, whose matrix is $T(a)$. Papas proves the corresponding identity on his model by Ogus's convergent $F$-isocrystals \cite[Thm.~3.4(2)]{PapVadic}. If $p\notin\cS$, $s$ has the reduction of $s_0$ by the definition of the residue disk, and $|a|_v<p^{-1/(p-1)}$ puts $a$ inside the disk of convergence of $T$, since its $n$-th coefficient times $n!$ is integral (see the proof of \cref{lem:coefficients}). If $p\in\cS$, $s\in\Delta_v$, chosen inside the points with the reduction of $s_0$.

Let $\iota(c)$ be the endomorphism of $H_{s_0}\otimes L'$ that corresponds, under the Berthelot--Ogus isomorphism for $s_0$, to the transpose of the action of $c$ on $H^1_{\mathrm{cris}}(\bar A/W(k'))\otimes L'$. It is a homomorphism of algebras. The comparison isomorphisms are functorial for homomorphisms of abelian schemes over $\mathcal O_{L'}$, which extend from the generic fibers \cite[Prop.~3.3.1.5]{Lan13}; this gives $\iota(\bar e)=e$ for $e\in\End(A_{t_0})$, and, through $\varepsilon$, $\iota(\bar e)=T(a)eT(a)^{-1}=Y(a)e$ for $e\in\End(A_s)$. For an endomorphism $c$ of $\bar A$ and every integer $n$ with $n-c$ an isogeny, so for all but finitely many $n$, $\det(n-c)$ on crystalline cohomology is the degree of $n-c$, since $H^{2g}_{\mathrm{cris}}=\Lambda^{2g}H^1_{\mathrm{cris}}$ and an isogeny acts on it by its degree. So the characteristic polynomial of $c$ on $H^1_{\mathrm{cris}}$ is the one on $V_{\ell'}\bar A$, which has integer coefficients \cite[Thm.~10.9 and Prop.~10.20]{Mil08}, and the traces agree. If $\iota(c)=0$, then $\Tr(cc^\dagger)=\Tr\iota(cc^\dagger)=0$, so $c=0$ by the positivity of the Rosati involution \cite[Thm.~14.3]{Mil08}. If $\iota(c)=\lambda$, then $\lambda=\Tr(c\mid V_{\ell'}\bar A)/2g\in\Q$ and $\iota(c-\lambda)=0$. The last statement holds because the universal level-$\ell$ structure on the model is an isomorphism of constant finite \'etale group schemes. All of this holds on each conjugate $S^\tau$, with $\tau(s_0)$ and its conjugate level structure, since $\cS$ was chosen for all conjugates.
\end{proof}

\subsection{The places where the center is not potentially good}\label{sec:bad}

For $i=1,2$ let $\mathfrak X_i$ be the smooth projective toroidal compactification of $\cA_{g,\ell_i}$ over $\Z[1/\ell_i]$ for a smooth projective admissible cone decomposition, with its semiabelian scheme $G_i$ \cite[Thm.~6.4.1.1, Prop.~7.3.1.4 and Thm.~7.3.3.4]{Lan13}, and let $\mathcal H$ be the vector bundle on $\mathfrak X_i$ of \cref{prop:lattice}, which is $H_1^{\mathrm{dR}}$ on the interior. Daw and Orr obtain relations between periods from the toric part of a totally degenerate reduction \cite[Lemma~5.2]{DO-LGO}. We use the toric part at every positive toric rank, through the de Rham cohomology of a unit polytorus.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:torus}
Let $w$ be a finite place of $K$ at which $A_{t_0}$ does not have potentially good reduction. There are a closed disk $\Delta_w$ about $s_0$ in $S(\C_w)$, in the coordinate $x$, contained in $S^\circ$ and of radius at most $\varrho_w/2$, and an integer $r$ with $1\le r\le g$, with the following property. For every point $s\in\Delta_w$ algebraic over $K$ there is a subspace $\Lambda_s\subset H_s\otimes\C_w$ of dimension $r$, preserved by every endomorphism of $A_s$, with $T(x(s))\Lambda_s=\Lambda_{s_0}$.
\end{lemma}

\begin{proof}
Let $p$ be the residue characteristic of $w$, and fix $i$ with $\ell_i\ne p$. After a finite extension $F$ of $K_w$, fixed with $t_0$, $A_{t_0}$ has semistable reduction and $s_0$ extends by properness to an $\mathcal O_F$-point of $\mathfrak X_i$, with closed point $\bar z$. The fiber $G_{i,\bar z}$ is an extension of an abelian variety by a torus of dimension $r\le g$. If $r=0$, the pullback of $G_i$ to $\mathcal O_F$ would be an abelian scheme \cite[Cor.~3.3.1.6]{Lan13}, and $A_{t_0}$ would have good reduction over $F$; so $r\ge1$. After an unramified extension of $F$, the torus is split; let $\mathcal T_0\cong\mathbb G_m^r$ be it. Let $\pi$ be a uniformizer of $F$.

Choose an affine open $\Spec\mathcal A\subset\mathfrak X_i\otimes\mathcal O_F$ containing $\bar z$ on which $\mathcal H$ is free, with a basis $\varepsilon_1,\dots,\varepsilon_{2g}$, and generators $y_1,\dots,y_q$ of the $\mathcal O_F$-algebra $\mathcal A$. They pull back to rational functions on $S$ that are regular at $s_0$, with $y_j(s_0)\in\mathcal O_F$. As $\mathcal H$ is $H_1^{\mathrm{dR}}$ on the abelian locus, which contains $s_0$, the $\varepsilon_k$ pull back to a frame of $H$ near $s_0$; let $Q$ be the matrix of the frame of $H$ of \cref{sec:lift} in it, so that the entries of $Q$ and $Q^{-1}$ are rational functions on $S$ regular at $s_0$. Take $\Delta_w=\{|x|\le|\pi|^b\}$ with $b$ so large that $\Delta_w$ lies in $S^\circ$, has radius at most $\varrho_w/2$ and at most half the radius of convergence of the expansions of the $y_j$ and of the entries of $Q$ and $Q^{-1}$, and, with $u=x/\pi^b$, every $y_j$ lies in $y_j(s_0)+\pi\mathcal O_F\langle u\rangle$. Then $y_j\mapsto y_j(u)$ defines a morphism $\Spec R\to\Spec\mathcal A$, $R=\mathcal O_F\langle u\rangle$, whose reduction modulo $\pi$ factors through $\bar z$, and every point of $\Delta_w$ algebraic over $K$ gives an integral point of $\Spec\mathcal A$ with closed point $\bar z$. Let $G_R$ be the pullback of $G_i$ to $R$. Modulo $\pi$ it is the constant group $G_{i,\bar z}\otimes R/\pi$, and $\mathcal T_0$ gives a closed immersion $\varphi_1\colon\mathbb G_m^r\otimes R/\pi\to G_R\otimes R/\pi$. By \cite[Thm.~3.1.1.2]{Lan13}, applied to the square-zero thickenings $\Spec R/\pi^j\subset\Spec R/\pi^{j+1}$, given by the surjections $R/\pi^{j+1}\to R/\pi^j$, it lifts uniquely to homomorphisms $\varphi_j\colon\mathbb G_m^r\otimes R/\pi^j\to G_R\otimes R/\pi^j$, which are closed immersions. Their limit is a homomorphism of formal groups over $\operatorname{Spf}R$. The generic fiber of the $\pi$-adic completion of $G_i\times_{\mathfrak X_i}\Spec\mathcal A$, which is separated and of finite type over $\mathcal O_F$, is an open subspace of its analytification, by a theorem of Berthelot, as stated in \cite[Prop.~2.2]{DO-LGO}. So the limit gives a family of rigid analytic homomorphisms $\phi_s\colon\mathbb T\to A_s^{\mathrm{an}}$, $s\in\Delta_w$, analytic in $s$, where $\mathbb T=\{|t_1|=\dots=|t_r|=1\}$ is the unit polytorus.

As $\mathbb T$ is affinoid, $H^1_{\mathrm{dR}}(\mathbb T)$ is the space of closed $1$-forms modulo exact ones. Write a $1$-form as $\eta=\sum_k\sum_{n\in\Z^r}c_{k,n}t^n\,dt_k/t_k$, and put $c_n=(c_{k,n})_k$ and $\zeta(\eta)=c_0$. An exact form $d(\sum_na_nt^n)$ has $c_n=a_nn$, so $\zeta$ vanishes on it and is defined on $H^1_{\mathrm{dR}}(\mathbb T)$. A closed form has $n_jc_{k,n}=n_kc_{j,n}$, so for $n\ne0$ the vector $c_n$ is a multiple of $n$. Put $\zeta_s=\zeta\circ\phi_s^*\colon H^1_{\mathrm{dR}}(A_s)\to\C_w^r$.

Pullback along the family $\phi$ commutes with the Gauss--Manin connections. On the constant family $\mathbb T\times\Delta_w$, projection onto the zero Laurent mode commutes with the differential and respects the filtration by degree in the base, and on the mode $n$ the differential along the torus is exterior multiplication by $\sum_kn_k\,dt_k/t_k$; so on the zero mode only differentiation in $u$ survives, and $\zeta_s(\eta(s))$ is constant for every horizontal section $\eta$ of $H^1_{\mathrm{dR}}$ over $\Delta_w$. Invariant differentials on $A_s$ pull back under the homomorphism $\phi_s$ to the forms $\sum_kc_k\,dt_k/t_k$ by the dual of the Lie algebra map of $\phi_s$. Over the ring of integers of a finite extension, this map reduces to the Lie algebra map of $\mathcal T_0\to G_{i,\bar z}$, which is injective, so it is injective; hence $\zeta_s$ is surjective.

Let $e$ be an endomorphism of $A_s$, defined over a finite extension with ring of integers $\mathcal O'$ and uniformizer $\pi'$. It extends to the semiabelian scheme over $\mathcal O'$ \cite[Prop.~3.3.1.5]{Lan13}, whose special fiber preserves the maximal torus $\mathcal T_0$ and acts on it by a matrix $\mathsf M\in M_r(\Z)$. The homomorphisms $e\circ\phi_s$ and $\phi_s\circ\mathsf M$ are the generic fibers of the formal homomorphisms obtained from the lifts $\varphi_j$ by base change along $s$, composed with $e$, respectively preceded by $\mathsf M$. Reduced modulo $(\pi')^j$, these are homomorphisms from $\mathbb G_m^r\otimes\mathcal O'/(\pi')^j$ that agree for $j=1$, so they agree for every $j$ by the uniqueness in \cite[Thm.~3.1.1.2]{Lan13}; taking generic fibers, $e\circ\phi_s=\phi_s\circ\mathsf M$. As $\mathsf M^*(dt_k/t_k)=\sum_l\mathsf M_{kl}\,dt_l/t_l$ and $\mathsf M^*t^n=t^{\mathsf M^{\mathsf T}n}$, the constant coefficient of $\mathsf M^*\eta$ for a closed $\eta$ is $\mathsf M^{\mathsf T}c_0$, plus the vectors $\mathsf M^{\mathsf T}c_n$ for the $n\ne0$ with $\mathsf M^{\mathsf T}n=0$, which vanish as $c_n$ is a multiple of $n$. So $\zeta_s\circ e^*=\mathsf M^{\mathsf T}\circ\zeta_s$, and $e^*$ preserves $\ker\zeta_s$.

Let $\Lambda_s\subset H_s\otimes\C_w$ be the annihilator of $\ker\zeta_s$. It has dimension $r$, and every endomorphism of $A_s$ preserves it. Horizontal transport of $H^1_{\mathrm{dR}}$ from $s_0$ to $s$ carries $\ker\zeta_{s_0}$ into $\ker\zeta_s$, as $\zeta$ is constant on horizontal sections, hence onto it. Dually, $T(x(s))\Lambda_s=\Lambda_{s_0}$.
\end{proof}

\subsection{The systems}\label{sec:systems}

At a place $v$ of $L$ over $p\notin\cS$ with $s$ in the residue disk of $s_0$, the reductions of $\mathfrak A_{t_0}$ and $\mathfrak A_s$ are subalgebras of $\End(\bar A_{\bar\F_p})\otimes\Q$. We call $v$ \emph{commuting} if some nonscalar element of $\End(\bar A_{\bar\F_p})\otimes\Q$ commutes with both, and we write $\mathcal J_v$ for the space of elements of $\End(\bar A_{\bar\F_p})\otimes\Q$ that anticommute with every $\bar B_i$ and every $\bar P_j$. The excepted types are those of the last sentence of \cref{thm:classification}.

Let $s$ be as above and $v$ a place of $L$, or an archimedean embedding, with $|a|_v<1$. Put $\beta_p=\log p/(p-1)$. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v$ is archimedean, or lies over $\cS$ with $A_{t_0}$ potentially good at $v$, and $s\in\Delta_v$.
\item $v$ lies over $\cS$, $A_{t_0}$ is not potentially good at $v$, and $s\in\Delta_w$ for $w=v|_K$.
\item $v$ lies over $p\notin\cS$, $s$ is in the residue disk of $s_0$, and $|a|_v<\exp(-2\beta_p)$.
\item None of these: $v$ is as in (a) or (b) with $s$ outside the disk, or $v$ lies over $p\notin\cS$ with $s$ outside the residue disk, or inside it with $|a|_v\ge\exp(-2\beta_p)$.
\end{enumerate}
We keep the places of kinds (a)--(c) and drop those of kind (d). The places of kind (c) are of three kinds:
\begin{enumerate}[label=\textup{(c\arabic*)},leftmargin=*]
\item $v$ is commuting,
\item $v$ is not commuting, and $M$ is not an excepted type or $\mathcal J_v=0$,
\item $v$ is not commuting, $M$ is an excepted type and $\mathcal J_v\ne0$.
\end{enumerate}
At a place $v$ of kind (c) we fix, for each place $\fP$ over $v$ of a Galois closure $\tilde L$ of $L$ over $\Q$, a Frobenius lift $\sigma_\fP$ in its decomposition group; at a place of kind (c2) we split $v$ into these $\fP$, with their weights.

The systems use three matrices. Let $\mathcal W$ be the set of words of length at most $4g^2-1$ in $2m$ letters, the empty word included, and let $\Omega(a)$ be the $4g^2\times|\mathcal W|$ matrix whose columns are the entries of the values of the words at $(B_1,\dots,B_m,Y(a)P_1,\dots,Y(a)P_m)$. Let $\Xi(a)$ be the $r_D\times4g^2m$ matrix whose $k$-th row lists the entries of $[D_k,Y(a)P_j]$ for $j=1,\dots,m$, and $\Xi^-(a)$ the $r_N\times4g^2m$ matrix whose $k$-th row lists those of $n_kY(a)P_j+Y(a)P_jn_k$.

\needspace{6\baselineskip}
\begin{proposition}\label{prop:systems}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item At a place of kind \textup{(a)} there is $\mathbf r=(r_{ij})\in M_m(\Z)$ with
\begin{equation}\label{eq:single}
\langle B_i,Y(a)P_j\rangle=r_{ij}\quad(1\le i,j\le m),\qquad r_{ij}^2\le\Tr(B_i^2)\Tr(P_j^2)\,c_v
\end{equation}
for a constant $c_v$ depending only on the restriction of $v$ to $K$.
\item At a place $\fP$ over a place of kind \textup{(c)}, with $\sigma=\sigma_\fP$ and $R=\sigma(a)/a$,
\begin{equation}\label{eq:pairedsystem}
\langle B_i,Y(a)P_j\rangle=\langle B_i',Y'(aR)P_j'\rangle\quad(1\le i,j\le m),\qquad |R|_\fP=1,
\end{equation}
where $Y'$ is the transport on $S^{\sigma}$ and the primes denote images under $\sigma$.
\item At a place of kind \textup{(c)} the reduction of $A^\sigma$ is $\bar A^{(p)}$, and for every endomorphism $e$ of $A_{t_0}$ or of $A_s$ the reductions satisfy $\overline{\sigma(e)}\mathrm{Fr}=\mathrm{Fr}\,\bar e$, where $\mathrm{Fr}\colon\bar A\to\bar A^{(p)}$ is the relative Frobenius; moreover $\mathrm{Fr}^\dagger\mathrm{Fr}=p$.
\item At a place of kind \textup{(b)}, every $4g^2\times4g^2$ minor of $\Omega(a)$ vanishes:
\begin{equation}\label{eq:words}
\det\Omega(a)_I=0\qquad\text{for every set $I$ of $4g^2$ columns}.
\end{equation}
\item At a place of kind \textup{(c1)}, $r_D\ge1$ and every $r_D\times r_D$ minor of $\Xi(a)$ vanishes:
\begin{equation}\label{eq:commutator}
\det\Xi(a)_I=0\qquad\text{for every set $I$ of $r_D$ columns}.
\end{equation}
\item At a place of kind \textup{(c3)}, $r_N\ge1$ and every $r_N\times r_N$ minor of $\Xi^-(a)$ vanishes:
\begin{equation}\label{eq:anticommutator}
\det\Xi^-(a)_I=0\qquad\text{for every set $I$ of $r_N$ columns}.
\end{equation}
\end{enumerate}
\end{proposition}

We call \eqref{eq:single} the single system, \eqref{eq:pairedsystem} the paired system with label $\rho=\sigma_\fP|_L$, \eqref{eq:words}--\eqref{eq:anticommutator} the systems of minors, and \eqref{eq:anticommutator} the anticommutator system.

\begin{proof}
(i) Over $\cS$, by \cref{prop:comparison}, $\langle B_i,Y(a)P_j\rangle=\Tr\iota(\bar B_i\bar P_j)=\Tr(\bar B_i\bar P_j\mid V_{\ell'}\bar A)\in\Z$, and the bound is the Cauchy--Schwarz inequality for the positive form $\Tr(ee'^\dagger)$ on $\End(\bar A)\otimes\Q$ \cite[Thm.~14.3]{Mil08}; reduction preserves $\Tr(B_i^2)$ and $\Tr(P_j^2)$. At an archimedean place, on the simply connected disk $\Delta_v$ the de Rham transport is the transport of integral Betti homology, so $r_{ij}$ is the trace of a product of integral matrices. The Hodge metrics at points of the compact disk $\Delta_v$ are uniformly comparable, and the Hodge norm of an endomorphism $e$ is $\Tr(ee^\dagger)^{1/2}$, which gives the bound.

(ii) By \cref{prop:comparison} the left side, evaluated $\fP$-adically, is the rational number $\Tr(\bar B_i\bar P_j\mid V_{\ell'}\bar A)$. As $\sigma$ preserves $|\cdot|_\fP$, it is continuous on $\tilde L_\fP$, so it maps the convergent series $\sum_n\langle B_i,Y_nP_j\rangle a^n$ to $\sum_n\langle\sigma B_i,\sigma(Y_n)\sigma P_j\rangle\sigma(a)^n$ and fixes the value.

(iii) $\sigma$ induces the $p$-th power map on the residue field, so the reduction of $A^\sigma$ is the Frobenius twist and that of $\sigma(e)$ is $\bar e^{(p)}$; relative Frobenius is natural, and $\mathrm{Fr}^\vee\lambda^{(p)}\mathrm{Fr}=p\lambda$.

(iv) By \cref{lem:torus}, the $B_i$ preserve $\Lambda_{s_0}$, and $Y(a)P_j=T(a)P_jT(a)^{-1}$ preserves $T(a)\Lambda_s=\Lambda_{s_0}$. So every column of $\Omega(a)$ lies in the stabilizer of $\Lambda_{s_0}$ in $M_{2g}(\C_w)$, which is a proper subspace, as $0<\dim\Lambda_{s_0}<2g$.

(v) Let $c\in\End(\bar A)\otimes\Q$ be a nonscalar element that commutes with the reductions of $\mathfrak A_{t_0}$ and $\mathfrak A_s$, and $\iota$ as in \cref{prop:comparison}. Then $\iota(c)$ commutes with every $B_i=\iota(\bar B_i)$, so $\iota(c)\in D_0\otimes_KL'$, and it is not a scalar by \cref{prop:comparison}; so $r_D\ge1$ and $\iota(c)=\lambda_0+\sum_k\lambda_kD_k$ with $(\lambda_1,\dots,\lambda_{r_D})\ne0$. As $\iota(c)$ commutes with every $Y(a)P_j=\iota(\bar P_j)$, $\sum_k\lambda_k[D_k,Y(a)P_j]=0$ for all $j$, so the rows of $\Xi(a)$ are linearly dependent.

(vi) For a nonzero $c\in\mathcal J_v$, $\iota(c)$ is nonzero and anticommutes with every $B_i$, so $r_N\ge1$ and $\iota(c)=\sum_k\lambda_kn_k$ with $\lambda\ne0$; and $\sum_k\lambda_k(n_kY(a)P_j+Y(a)P_jn_k)=0$ for all $j$.
\end{proof}

\section{Nonvanishing on branches}\label{sec:nonid}

This section verifies the last hypothesis of the interpolation theorem (\cref{thm:interpolation}\textup{(iv)}): no system of \cref{sec:local} vanishes identically on a branch over $a=0$ of an algebraic subvariety through its point. This is \cref{prop:single} for the single system, \cref{prop:minors} for the systems of minors, and \cref{thm:paired} for the paired system.

Let $s$ be a point of $S$ over a point of type $M$. For the single system and the systems of kinds (b), (c1) and (c3) the point is $z=(a,u,\mathbf P)$ in the affine space with coordinates $(a,u,\mathbf P)$. The equations $\mathcal E$ are the members of the system, written as $\langle B_i,T(a)P_jT(a)^{-1}\rangle-r_{ij}$ or as the minors, with $Y(a)P_j=T(a)P_jT(a)^{-1}$, and the base expressions $u_\nu-f_\nu(a)$. For the paired system with label $\rho\in\Hom(L,\Qbar)$ the point is $z=(a,u,u',\mathbf P,\mathbf P',R)$, with $u'$ the coordinates of $\rho(s)$ on $S^\rho$, and $\mathcal E$ consists of the differences of the two sides of \eqref{eq:pairedsystem} and the base expressions $u_\nu-f_\nu(a)$, $u'_\nu-f'_\nu(aR)$. In all cases let $W$ be an irreducible closed subvariety of the affine space, defined over $\Qbar$ and containing $z$ on which $a$ is not constant, and $\Theta$ a prime divisor of its normalization lying over a component of $W\cap\{a=0\}$. We say that $\mathcal E$ \emph{vanishes on the branch} if every member is identically zero as an analytic germ on the local branch at a general point of $\Theta$. For a point $w$ of $W$ we write $P_j(w)$ for the matrix with the coordinates of $w$.

\begin{lemma}[{\cite[Lemma~7.1]{OpenAIA2}}]\label{lem:continuation}
Suppose that $\mathcal E$ vanishes on the branch. Then the coordinates $u$ define a nonconstant morphism $\varpi\colon W\to S^\circ$ with $x\circ\varpi=a$, and in the paired case $u'$ defines $\varpi'\colon W\to(S^\rho)^\circ$ with $x'\circ\varpi'=aR$. On a smooth connected open $W^\circ\subset W$ meeting the branch, the identities continue along every path; a loop changes the transports by the monodromy of the pulled-back local systems and returns the algebraic coordinates to their values.
\end{lemma}

Its proof applies here; it uses the base expressions, that $s_0$ is an ordinary point of the connections, and the identity theorem.

\begin{lemma}\label{lem:conjugates}
Let $\Phi\colon M_{2g}(\C)^m\to\C^q$ be a polynomial map, and suppose that the system made of the coordinates of $\Phi(T(a)P_1T(a)^{-1},\dots,T(a)P_mT(a)^{-1})$ and the base expressions vanishes on the branch. Then $\Phi(\eta P_1\eta^{-1},\dots,\eta P_m\eta^{-1})=0$ for every $\eta\in\Sp_{2g}(\C)$, where the $P_j$ are the matrices at $z$, in the frame at $s$.
\end{lemma}

\begin{proof}
Let $\varpi$ and $W^\circ$ be as in \cref{lem:continuation}, $w\in W^\circ$, and $T_w$ the continuation of $T(a)$ to $w$ along a path from the branch. The frames are symplectic and the polarization form is horizontal, so $T_w\in\Sp_{2g}(\C)$. Continuation along loops at $w$ gives $\Phi(T_w\gamma P_j(w)\gamma^{-1}T_w^{-1})=0$ for all $\gamma$ in the monodromy group of $\varpi^*H$ on $W^\circ$ at $w$, in the frame at $\varpi(w)$, where the argument of $\Phi$ is the tuple over $j$. The Zariski closure of this group contains $\Sp_{2g}$ (\cref{prop:monodromy}(b)), and the condition is Zariski closed in $\gamma$; so $\Phi(\eta P_j(w)\eta^{-1})=0$ for all $\eta\in T_w\Sp_{2g}(\C)=\Sp_{2g}(\C)$. For a fixed $\eta$ this is a polynomial identity in the coordinates of $w$ that holds on $W^\circ$, hence on the irreducible $W$, and at $w=z$ it is the assertion.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:single}
The single system does not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{proposition}

\begin{proof}
If it does, \cref{lem:conjugates} gives $\langle B_1,\eta P_1\eta^{-1}\rangle=r_{11}$ for all $\eta\in\Sp_{2g}(\C)$. Both $B_1$ and $P_1$ are nonzero, trace-free and self-adjoint for the standard form, so this contradicts \cref{cor:coefficients}(i), with $\Gamma=\Sp_{2g}(\C)$ and $\Psi=1$.
\end{proof}

\subsection{The systems of minors}\label{sec:minors}

For a type $M\subset\End(V)$ let $N^-\subset\End(V)$ be the space of elements that anticommute with every element of $M^0$. The anticommutator system needs $N^-$ and a conjugate to meet only in $0$. For the first two excepted types a nonzero element of $N^-\cap\gamma N^-\gamma^{-1}$ is, for general $\gamma$, a multiple of a self-adjoint or skew-adjoint involution, and a count of dimensions excludes both.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:antirigid}
Let $g\ge4$ be even, and let $M$ be isomorphic to $M_2(\C)$, or to $M_2(\C)\times M_2(\C)$ with the adjoint exchanging the two factors. Then $N^-\cap\gamma N^-\gamma^{-1}=0$ for all $\gamma$ in a nonempty Zariski-open subset of $\Sp(V)$.
\end{lemma}

\begin{proof}
By \cref{prop:blocks,lem:sym-blocks}, $M$ is a single block $\blO{2,b}$ or $\blU{2,b}$, with $b=g/2\ge2$. A block $\blU{2,b}$ contains, on the same space, the algebra of the block $\blO{2,b}$ (\cref{lem:monotone}). The trace-free self-adjoint elements of this algebra lie in $M^0$, so the space $N^-$ of $\blU{2,b}$ lies in that of $\blO{2,b}$, and it suffices to treat $\blO{2,b}$.

So let $V=S\otimes X$ and $M=\End(S)\otimes1$, with $\dim S=2$, $\beta$ symmetric, $\dim X=2b$ and $\beta'$ alternating. In an orthonormal basis of $S$ the adjoint on $\End(S)$ is the transpose, and $M^0$ consists of the $y\otimes1$ with $y$ symmetric and trace-free, which are spanned by $\diag(1,-1)$ and $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$. The symmetric matrices generate $M_2(\C)$, so $1$ and $M^0$ generate $M$. The $2\times2$ matrices that anticommute with these two are the multiples of $J_2=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, and $(iJ_2)^2=1$, $J_2^{\mathsf T}=-J_2$. As $\End(V)=\End(S)\otimes\End(X)$, the elements of $N^-$ are the $iJ_2\otimes E$ with $E\in\End(X)$, and $(iJ_2\otimes E)^\dagger=-iJ_2\otimes E^*$, where $E^*$ is the adjoint of $E$ for $\beta'$.

Let $\gamma$ be in the nonempty open set at which $M$ and $\gamma M\gamma^{-1}$ generate $\End(V)$ (\cref{thm:classification}, as $M$ is not in \textup{(F)}), and suppose that $N^-\cap\gamma N^-\gamma^{-1}$ contains some $Z\ne0$. The kernel of $Z$ is invariant under $M^0$ and $\gamma M^0\gamma^{-1}$, whose elements anticommute with $Z$, hence under $M$ and $\gamma M\gamma^{-1}$, which they generate with $1$, and so under $\End(V)$. So $Z$ is invertible. For another element $Z'$ of $N^-\cap\gamma N^-\gamma^{-1}$, $Z^{-1}Z'$ commutes with $M^0$ and $\gamma M^0\gamma^{-1}$, hence with $\End(V)$, and is a scalar; in the same way $Z^2$ is a scalar, and it is not $0$. As the elements of $M^0$ and $\gamma M^0\gamma^{-1}$ are self-adjoint, $Z^\dagger$ anticommutes with them as well, so $Z^\dagger=cZ$, and $c^2=1$. After scaling, $Z^2=1$ and $Z^\dagger=\varepsilon Z$ with $\varepsilon=\pm1$, and $\gamma^{-1}Z\gamma$, which lies in $N^-$, has the same two properties.

For $\varepsilon=\pm1$ let $F_\varepsilon$ be the variety of the $Z\in N^-$ with $Z^2=1$ and $Z^\dagger=\varepsilon Z$. For such $Z=iJ_2\otimes E$ let $V_\pm$ and $X_\pm$ be the eigenspaces of $Z$ and $E$ for $\pm1$; then $E^2=1$ and $E^*=-\varepsilon E$.

If $\varepsilon=1$, then $\beta'(Eu,Ev)=-\beta'(u,v)$, so $X_+$ and $X_-$ are isotropic. They are complementary Lagrangian subspaces of $X$, and they determine $E$, so $F_1$ has dimension $b(b+1)$. As $Z$ is self-adjoint, $V_+$ and $V_-$ are orthogonal, and $V_+=S_+\otimes X_+\oplus S_-\otimes X_-$, for the eigenlines $S_\pm$ of $iJ_2$, is nondegenerate of dimension $2b$. The self-adjoint involutions of $V$ with such an eigenspace for $1$ correspond to the nondegenerate subspaces of dimension $2b$, which form one orbit of $\Sp(V)$, of dimension $o(2b,0)=4b^2$ (\cref{sec:criterion}). So $F_1$ lies in an orbit $\mathcal O_1$ of this dimension.

If $\varepsilon=-1$, then $E$ is self-adjoint, so $X_+$ and $X_-$ are orthogonal and nondegenerate, and $X_+$ determines $E$; so $\dim F_{-1}\le\max_r2r(2b-2r)\le b^2$. As $Z$ is skew-adjoint, $V_+$ and $V_-$ are isotropic, hence complementary Lagrangian subspaces of $V$. The skew-adjoint involutions correspond to the ordered pairs of complementary Lagrangian subspaces, which form one orbit $\mathcal O_{-1}$, of dimension $2o(2b,2b)=2b(2b+1)$.

In both cases $2\dim F_\varepsilon<\dim\mathcal O_\varepsilon$, as $2b(b+1)<4b^2$ for $b\ge2$ (for $b=1$ the two are equal) and $2b^2<2b(2b+1)$. As in the proof of \cref{lem:criterion}, the pairs $(\gamma,Z)$ with $Z$ and $\gamma^{-1}Z\gamma$ in $F_\varepsilon$ form a set of dimension at most $2\dim F_\varepsilon+\dim\Sp(V)-\dim\mathcal O_\varepsilon<\dim\Sp(V)$, since over $Z$ it is the preimage of $F_\varepsilon$ under the orbit map $\gamma\mapsto\gamma^{-1}Z\gamma$, whose fibers are cosets of the centralizer of $Z$. So the $\gamma$ for which some such $Z$ exists lie in a proper closed subset of $\Sp(V)$, and $N^-\cap\gamma N^-\gamma^{-1}=0$ for all $\gamma$ in the open set above outside the two subsets.
\end{proof}

For the third the space $N^-$ is already $0$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:clifford}
Let $M$ be isomorphic to $M_4(\C)$, with the adjoint restricting to a symplectic involution of $M$. Then $N^-=0$.
\end{lemma}

\begin{proof}
Identify $M$ with $M_4(\C)$ so that the adjoint becomes the adjoint for a nondegenerate alternating form $J_4$ on $\C^4$. The trace on $V$ is a positive multiple of the trace on $\C^4$, so $M^0=\cP^0(\C^4,J_4)$, of dimension $5$ by \cref{lem:wedge}. First, $X^2$ is a scalar for every $X\in M^0$. The $X$ with $X^2$ scalar form a Zariski-closed subset of $M^0$, stable under scaling and under conjugation by $\Sp(\C^4,J_4)$. In a symplectic basis $e_1,e_2,f_1,f_2$ of $\C^4$ it contains $X_0=X_{e_1\wedge f_1}-X_{e_2\wedge f_2}$, which by \cref{lem:wedge} is the difference of the projections onto $\langle e_1,f_1\rangle$ and $\langle e_2,f_2\rangle$, so that $\Tr X_0=0$ and $X_0^2=1$. The stabilizer of $X_0$ preserves its two eigenspaces, so it is $\Sp_2(\C)\times\Sp_2(\C)$, of dimension $6$, and the orbit of $X_0$ has dimension $10-6=4$. So the union of the orbits of the $\lambda X_0$, $\lambda\in\C^\times$, has dimension $5$ and is dense in $M^0$.

Polarizing, $XY+YX=2\beta(X,Y)$ for the symmetric bilinear form $\beta(X,Y)=\tfrac14\Tr_{\C^4}(XY)$, which is nondegenerate on $M^0$ by \cref{lem:wedge}. Choose a $\beta$-orthonormal basis $Y_1,\dots,Y_5$ of $M^0$, so that $Y_i^2=1$ and $Y_iY_j=-Y_jY_i$ for $i\ne j$, and put $\omega=Y_1Y_2Y_3Y_4Y_5$. Each $Y_i$ anticommutes with four of the factors of $\omega$, so it commutes with $\omega$. As $1$ and $M^0$ generate $M$, $\omega$ lies in the center of $M\cong M_4(\C)$, so it is a scalar, and $\omega^2=\pm1$. If $n\in N^-$, then $n\omega=(-1)^5\omega n=-\omega n$, so $n=0$.
\end{proof}

\begin{proposition}\label{prop:minors}
The systems of kinds \textup{(b)}, \textup{(c1)} and \textup{(c3)} do not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{proposition}

\begin{proof}
The frames at $s_0$ and at $s$ identify $H_{s_0}\otimes\C$ and $H_s\otimes\C$ with $\C^{2g}$ and its standard form. The comparison with Betti homology identifies the de Rham realizations of $\mathfrak A_{t_0}$ and $\mathfrak A_s$ with their actions on $H_1(\cdot,\C)$, and the forms up to a scalar. As $t_0$ and $t$ have type $M$, there are $\theta_0,\theta_s\in\Sp_{2g}(\C)$ with $\theta_0(\mathfrak A_{t_0}\otimes\C)\theta_0^{-1}=M=\theta_s(\mathfrak A_s\otimes\C)\theta_s^{-1}$; they carry $\cP^0(A_{t_0})\otimes\C$ and $\cP^0(A_s)\otimes\C$ onto $M^0$. Suppose that one of the three systems vanishes on the branch. Let $\eta\in\Sp_{2g}(\C)$ be arbitrary, and put $\gamma=\theta_0\eta\theta_s^{-1}$. By \cref{lem:conjugates} the system holds with $\eta P_j\eta^{-1}$ in place of $Y(a)P_j$.

Kind (b): the words in the $B_i$ and the $\eta P_j\eta^{-1}$ span a proper subspace of $M_{2g}(\C)$. By \cref{lem:words} they span the algebra generated by $\mathfrak A_{t_0}\otimes\C$ and $\eta(\mathfrak A_s\otimes\C)\eta^{-1}$, which $\theta_0$ conjugates to the algebra generated by $M$ and $\gamma M\gamma^{-1}$. As $\eta$ is arbitrary, this contradicts \cref{thm:classification}(ii).

Kind (c1): some nonzero $(\lambda_k)$ makes $Z=\sum_k\lambda_kD_k$ commute with every $\eta P_j\eta^{-1}$, hence with $\eta(\mathfrak A_s\otimes\C)\eta^{-1}$. As $Z$ commutes with $\mathfrak A_{t_0}\otimes\C$ and is not a scalar, $\theta_0Z\theta_0^{-1}$ is a nonscalar element of $D\cap\gamma D\gamma^{-1}$, with $D$ the commutant of $M$. This contradicts \cref{thm:classification}(iii).

Kind (c3): some nonzero $n=\sum_k\lambda_kn_k$ anticommutes with every $\eta P_j\eta^{-1}$, hence with $\eta(\cP^0(A_s)\otimes\C)\eta^{-1}$, and with every $B_i$, hence with $\cP^0(A_{t_0})\otimes\C$. So $\theta_0n\theta_0^{-1}$ is a nonzero element of $N^-\cap\gamma N^-\gamma^{-1}$. As $M$ is an excepted type, this contradicts \cref{lem:antirigid} or \cref{lem:clifford}.
\end{proof}

\subsection{The paired system}\label{sec:paired}

From now on suppose that the paired system with label $\rho$ vanishes on the branch, and let $\varpi$, $\varpi'$ be as in \cref{lem:continuation}. On $\Theta$ the expansions give $\varpi=s_0$ and $\varpi'=\rho(s_0)$. If $\varpi'$ were constant, then $aR=x'(\varpi')=0$ on $W$, while $a\ne0\ne R$ at $z$. So both maps are nonconstant, and by \cref{prop:monodromy}(c) the connected monodromy group on $W^\circ$ is the product of the two images of $\Sp_{2g}$, or there are polarized isogenies as in its second case.

\begin{lemma}\label{lem:product}
The connected monodromy group is not the product.
\end{lemma}

\begin{proof}
Suppose it is. Let $\mathrm{pr}(X)=\frac12(X+X^\dagger)-\frac1{2g}\Tr(X)$ be the projection of $M_{2g}(\C)$ onto the trace-free self-adjoint matrices. It commutes with conjugation by $\Sp_{2g}(\C)$, and $\langle B,X\rangle=\langle B,\mathrm{pr}(X)\rangle$ for every trace-free self-adjoint $B$. As in the proof of \cref{lem:conjugates}, continuation at $w\in W^\circ$ gives $\langle B_1,T_w\gamma\,\mathrm{pr}(P_1(w))\gamma^{-1}T_w^{-1}\rangle=\langle B_1',T'_w\gamma'\,\mathrm{pr}(P_1'(w))\gamma'^{-1}T_w'^{-1}\rangle$ for all $(\gamma,\gamma')$ in the monodromy group of $\varpi^*H\oplus\varpi'^*H$ on $W^\circ$. This identity depends on $(\gamma,\gamma')$ only through their action on $\cP^0\oplus\cP^0$, and the Zariski closure of the group of these actions contains the product of the two images of $\Sp_{2g}$ (\cref{prop:monodromy}(c)). So $\langle B_1,\eta P_1(w)\eta^{-1}\rangle=\langle B_1',\eta'P_1'(w)\eta'^{-1}\rangle$ for all $\eta,\eta'\in\Sp_{2g}(\C)$, on $W^\circ$ and hence on $W$. At $z$, with $\eta'=1$, this contradicts \cref{cor:coefficients}(i).
\end{proof}

\begin{lemma}\label{lem:family}
There are a normal integral variety $\tilde W$ with a finite surjective morphism $\pi\colon\tilde W\to W^\nu$ to the normalization of $W$, a positive integer $\mu$ and a homomorphism of abelian schemes $f\colon \varpi^*A\to \varpi'^*A^\rho$ over $\tilde W$ with $f^\dagger f=\mu$, where $\varpi,\varpi'$ also denote their composites with $\pi$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item On a component $\tilde\Theta$ of $\pi^{-1}(\Theta)$, $f$ is a constant isogeny $f_0\colon A_{t_0}\to A_{t_0}^\rho$, and at every point $\tilde z$ over $z$ it is an isogeny $f_{\tilde z}\colon A_s\to A_{\rho(s)}=\rho(A_s)$.
\item In the level-$\ell$ markings pulled back from $S$ and $S^\rho$, the matrix of $f$ on $\ell$-torsion is one constant matrix on $\tilde W$.
\item $f$ can be chosen with $f_0$ primitive in $\Hom(A_{t_0},A_{t_0}^\rho)$, and then $\mu\le\mu_C$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:product} and \cref{prop:monodromy}(c) there are polarized isogenies of a multiplier $\mu$ between the fibers over a simply connected open $U\subset W^\circ(\C)$. The polarized homomorphisms $\varpi^*A\to \varpi'^*A^\rho$ of multiplier $\mu$ are parametrized by a scheme of finite type over $W$, as in the proof of \cite[Lemma~6.3]{OpenAIA2}. For the sheaf $p_1^*\mathcal L\otimes p_2^*\mathcal L'$ on the product, with $\mathcal L$ and $\mathcal L'$ relatively ample and inducing $2\lambda$ and $2\lambda'$, where $\lambda,\lambda'$ are the principal polarizations (for instance $(1,\lambda)^*\mathcal P$ and $(1,\lambda')^*\mathcal P'$, with $\mathcal P$ and $\mathcal P'$ the Poincar\'e bundles), the graph of a homomorphism $f$ of multiplier $\mu$ has Hilbert polynomial $(2(1+\mu)n)^g$, since the sheaf induces $2\lambda+2f^\vee\lambda'f=2(1+\mu)\lambda$ on it. The graph condition is open, and the conditions of being a homomorphism of multiplier $\mu$ are closed. The fiber of this scheme over the generic point is finite, by rigidity and the bound on the degree, and its image contains the Zariski-dense set $U$. So one of its components dominates $W$, and there is an isogeny $f_F$ of multiplier $\mu$ over a finite extension $F$ of the function field of $W$. Let $\tilde W$ be the normalization of $W^\nu$ in $F$. The abelian schemes $\varpi^*A$ and $\varpi'^*A^\rho$ are defined over all of $\tilde W$, which is normal and noetherian. As both are of finite presentation, $f_F$ spreads out to a homomorphism over a dense open subscheme of $\tilde W$, and this extends uniquely to $f$ over $\tilde W$ \cite[Prop.~3.3.1.5]{Lan13}, including over the singular points of $W$; by the same uniqueness, $f^\vee\lambda'f=\mu\lambda$ everywhere. On $\tilde\Theta$ both abelian schemes are constant, and a homomorphism of constant abelian schemes over a connected reduced base is constant. At $\tilde z$ the base coordinates are those of $s$ and of $\rho(s)$. For (b), both $\ell$-torsion group schemes are constant over $\tilde W$, trivialized by the markings, and a morphism of constant finite \'etale schemes over a connected base is constant.

For (c), write $f_0=n_0f_0^\flat$ with $n_0\ge1$ and $f_0^\flat$ primitive. The locus of $\tilde W$ over which the restriction of $f$ to the finite \'etale group scheme $\varpi^*A[n_0]$ vanishes is open and closed, and it contains $\tilde\Theta$; as $\tilde W$ is connected, it is everything, so $f=n_0f'$ for a homomorphism $f'$ over $\tilde W$, which again satisfies (a) and (b). For $f'$, take a smooth point $\tilde w_0$ of $\tilde W$ on $\tilde\Theta$, which exists as $\tilde W$ is normal. Composed with $S\to S_0$ and $S^\rho\to S_0^\rho$, $\varpi$ and $\varpi'$ map $\tilde w_0$ to $t_0$ and to $\rho(t_0)$, and $f'_{\tilde w_0}=f_0^\flat$ is primitive; so \cref{lem:multiplier}, for $\rho|_K$, bounds its multiplier by $\mu_C$.
\end{proof}

From now on $f$ is as in \cref{lem:family}(c).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:intertwine}
There is $\lambda\in\{1,-1\}$ such that for all $i,j$ and every point $\tilde z$ over $z$, $f_0^{-1}\rho(B_i)f_0=\lambda B_i$ and $f_{\tilde z}^{-1}\rho(P_j)f_{\tilde z}=\lambda P_j$. If $M$ is not an excepted type, then $\lambda=1$.
\end{lemma}

\begin{proof}
Near a general point $\tilde w_0$ of $\tilde\Theta$, $\tilde W$ is smooth, and as $\pi$ is finite onto the normal $W^\nu$, hence open, the paired identities hold on a ball about $\tilde w_0$. There the transport $T(w)$ of $\varpi^*H$ from $w$ to $\tilde w_0$ is the transport on $S$ from $\varpi(w)$ to $s_0$, so it is $T(a(w))$; likewise $T'(w)=T'(a(w)R(w))$. A homomorphism of abelian schemes is horizontal for the Gauss--Manin connections, so $f_0T(w)=T'(w)f_w$ on the ball, and this persists under continuation, as $f$ is single-valued. Put $C_i=f_0^{-1}B_i'f_0$ and $\hat P_j(w)=f_w^{-1}P_j'(w)f_w$, which is algebraic on $\tilde W$. Conjugation preserves the trace pairing, so the paired identity becomes
\[
\langle B_i,T(w)P_j(w)T(w)^{-1}\rangle=\langle C_i,T(w)\hat P_j(w)T(w)^{-1}\rangle.
\]
As in the proof of \cref{lem:conjugates}, with the monodromy of $\varpi^*H$ on the smooth locus of $\tilde W$, whose Zariski closure contains $\Sp_{2g}$ as $\varpi$ is nonconstant on $\tilde W$, we get $\langle B_i,\eta P_j(w)\eta^{-1}\rangle=\langle C_i,\eta\hat P_j(w)\eta^{-1}\rangle$ for all $\eta\in\Sp_{2g}(\C)$, on $\tilde W$, and in particular at $\tilde z$. There $P_j(\tilde z)=P_j$ and $\hat P_j(\tilde z)=f_{\tilde z}^{-1}\rho(P_j)f_{\tilde z}$, and these, as well as $B_i$ and $C_i$, are trace-free and self-adjoint, as $f^\dagger f=\mu$. By \cref{cor:coefficients}(ii), as in the exceptional case of \cite[Prop.~7.4]{OpenAIA2}, $B_i\otimes P_j=C_i\otimes\hat P_j(\tilde z)$. All these vectors are nonzero, so there is one $\lambda$ with $C_i=\lambda B_i$ and $\hat P_j(\tilde z)=\lambda^{-1}P_j$ for all $i,j$. Since $\Tr(C_i^2)=\rho(\Tr(B_i^2))=\Tr(B_i^2)>0$, $\lambda=\pm1$. The two relations hold on de Rham homology, which is a faithful representation of the rational endomorphisms in characteristic $0$, so they hold in $\End^0(A_{t_0})$ and $\End^0(A_s)$.

Suppose that $\lambda=-1$ and $M$ is not an excepted type. By \cref{thm:classification} the $X\in\cP^0(A_{t_0})\otimes\C$ with $X^2$ scalar form a proper Zariski-closed subset, so it misses some rational $X\in\cP^0(A_{t_0})$, and $Z=X^2-\frac1{2g}\Tr(X^2)$ is a nonzero element of $\cP^0(A_{t_0})$. The map $\alpha(y)=f_0^{-1}\rho(y)f_0$ is a ring endomorphism of $\End^0(A_{t_0})$ that fixes $\Q$ and is $-1$ on $\cP^0(A_{t_0})$. So $\alpha(Z)=\alpha(X)^2-\frac1{2g}\Tr(X^2)=Z$ and $\alpha(Z)=-Z$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:equal}
Let $\fP$ be a place over a place of kind \textup{(c)}, over $p$, with $\rho=\sigma_\fP|_L$. Then $f_0$ and $f_{\tilde z}$ have the same reduction $\bar f\colon\bar A\to\bar A^{(p)}$.
\end{lemma}

\begin{proof}
Both extend over the valuation ring after a finite extension, as $\bar A$ and $\bar A^{(p)}$ are good reductions. Since $s$ is in the residue disk of $s_0$ at $\fP$, $\rho(s)=\sigma_\fP(s)$ is in that of $\rho(s_0)$. By the last statement of \cref{prop:comparison} on $S$, the markings of $s$ and $s_0$ reduce to one marking of $\bar A[\ell]$; by the same statement on the conjugate cover $S^\rho$, with its conjugate level structure, those of $\rho(s)$ and $\rho(s_0)$ reduce to one marking of $\bar A^{(p)}[\ell]$. Here $p\ne\ell$. By \cref{lem:family}(b), $f_0$ and $f_{\tilde z}$ have the same matrix in these markings, so $\xi=\bar f_0-\bar f_{\tilde z}$ kills $\bar A[\ell]$, and $\xi=\ell e$ with $e\in\Hom(\bar A,\bar A^{(p)})$. On $\Hom(\bar A,\bar A^{(p)})$ the form $q(y)=\Tr(y^\dagger y)$, with the trace on $V_{\ell}\bar A$, is integral, and it is positive definite by \cite[Thm.~14.3]{Mil08} on $\bar A\times\bar A^{(p)}$, applied to the endomorphism $(x,y')\mapsto(0,yx)$. A homomorphism of multiplier $\mu$ has $q=2g\mu$, so the triangle inequality for $q^{1/2}$ gives $q(\xi)\le8g\mu\le8g\mu_C<\ell^2$. If $e\ne0$, then $q(\xi)=\ell^2q(e)\ge\ell^2$. So $\xi=0$.
\end{proof}

\begin{theorem}\label{thm:paired}
For a place $\fP$ over a place $v$ of kind \textup{(c2)}, the paired system with label $\rho=\sigma_\fP|_L$ does not vanish on the branch, for every $W$ and $\Theta$ as above.
\end{theorem}

\begin{proof}
Suppose it does, and put $\sigma=\sigma_\fP$. By \cref{lem:intertwine,lem:equal}, $\bar f^{-1}\overline{\sigma(B_i)}\bar f=\lambda\bar B_i$ and $\bar f^{-1}\overline{\sigma(P_j)}\bar f=\lambda\bar P_j$. As in the first step of \cite[Lemma~7.3]{OpenAIA2}, let $\chi=\bar f^{-1}\mathrm{Fr}\in\End(\bar A)\otimes\Q$. By \cref{prop:systems}(iii), $\chi\bar B_i\chi^{-1}=\bar f^{-1}\overline{\sigma(B_i)}\bar f=\lambda\bar B_i$, and likewise $\chi\bar P_j\chi^{-1}=\lambda\bar P_j$.

If $\lambda=1$, then $\chi$ commutes with the reductions of $\mathfrak A_{t_0}$ and $\mathfrak A_s$, which the $\bar B_i$, the $\bar P_j$ and $1$ generate. Since $\bar f\bar f^\dagger=\mu$ and $\mathrm{Fr}^\dagger\mathrm{Fr}=p$, $\chi^\dagger\chi=p/\mu$. As $p\notin\cS$, $p>\mu_C\ge\mu$, so $p/\mu$ is not the square of a rational number, and $\chi$ is not a scalar. So $v$ is commuting, which kind (c2) excludes. If $\lambda=-1$, then $M$ is an excepted type by \cref{lem:intertwine}, and the invertible $\chi$ anticommutes with every $\bar B_i$ and $\bar P_j$; so $\mathcal J_v\ne0$, which kind (c2) excludes.
\end{proof}

\section{Heights}\label{sec:heights}

This section proves \cref{thm:heights}. We state the interpolation theorem, bound the sizes of its inputs, select a group of places that carries a share $1/O(d)$ of the height, and apply the theorem to that group. Below, $c$ and $\kappa$ denote positive constants that depend only on $g$, $C$, $K$, $t_0$, $h$ and choices made with them; they change from line to line.

\subsection{The interpolation theorem}\label{sec:interpolation}

For a tuple $y=(y_1,\dots,y_n)$ over a number field $K'$ let $\haff(y)=\sum_vw_v\log\max(1,|y_1|_v,\dots,|y_n|_v)$, with $w_v=[K'_v:\Q_v]/[K':\Q]$, and for a polynomial let $\haff$ be that of its coefficients. A weighted collection of places of $K'$ may split a place into places of a larger field, with weights that add up to the weight of the place they split. We use the following theorem of OpenAI's preprint, in our notation.

\begin{theorem}[{\cite[Thm.~2.1]{OpenAIA2}}]\label{thm:interpolation}
Fix integers $n,s_1,b\ge1$, a real number $C_0\ge2$, and a finite list of regular algebraic germs and of horizontal matrix germs, in rational frames, of connections regular at their centers, on fixed algebraic curves over number fields, with their duals and inverses. There is $c_1$, depending only on these data, with the following property. Let $d,h\ge2$, let $z=(a,U)\in\mathbb A^n(\Qbar)$ with $a\ne0$, let $\Omega$ be a weighted collection of places of a number field $K'$ containing the coordinates of $z$, with no bound on $[K':\Q]$, and let
\[
E_\alpha(a,U)=\sum_{j\ge0}a^je_{\alpha,j}(U)\qquad(1\le\alpha\le s_2\le s_1)
\]
be such that each equation $E_\alpha(a,U)=0$ holds in $\C_v$ for every $v\in\Omega$, and:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\haff(z)\le C_0d^{C_0}h$, $|a|_v<1$ for $v\in\Omega$, $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h/(C_0d^{C_0})$ and $\sum_{v\in\Omega}w_v\log^+\|U\|_v\le C_0d^{C_0}(1+\log h)^{C_0}$, where $\log^+\|U\|_v$ is the logarithm of $\max(1,|U_1|_v,\dots,|U_{n-1}|_v)$.
\item the $e_{\alpha,j}$ are polynomials over $K'$ with $\deg e_{\alpha,j}\le C_0(1+j)$ and $\haff(e_{\alpha,j})\le C_0(1+j+d)^{C_0}(1+\log h)^{C_0}$, and there are $b_v\ge0$ with $\sum_{v\in\Omega}w_vb_v\le C_0d^{C_0}(1+\log h)^{C_0}$ and
\[
\Bigl|\sum_{j\ge l}a^je_{\alpha,j}(U)\Bigr|_v\le|a|_v^l\exp((l+1)b_v)\qquad(l\ge0,\ v\in\Omega).
\]
\item as analytic functions of $(a,U)$, the $E_\alpha$ are polynomial combinations of degree at most $b$ of the coordinates and the fixed germs evaluated at $a$, and possibly at $aR$ for a coordinate $R$ of $U$, with constant coefficients that may depend on $z$. The algebraic germs are regular functions on fixed local charts of their curves.
\item for every irreducible closed $W\subset\mathbb A^n_{\Qbar}$ containing $z$ on which $a$ is nonconstant, and every prime divisor $D$ of the normalization of $W$ above a component of $W\cap\{a=0\}$, some $E_\alpha$ is not identically zero on the branch of $W$ at a general point of $D$.
\end{enumerate}
Then $h\le c_1d^{c_1}$.
\end{theorem}

\subsection{Heights and endomorphisms}\label{sec:endomorphisms}

Let $\bar S$ be the smooth projective completion of $S$. For $s\in S(\Qbar)$, put $d=\max(2,[K(s):K])$ and $h=h_{[s_0]}(s)+c_0$, with $h_{[s_0]}$ a Weil height for the divisor $[s_0]$ on $\bar S$ and $c_0$ chosen so that $h\ge2$ everywhere. (From here to \cref{sec:proof-height}, $h$ denotes this height on $\bar S$.)

\needspace{4\baselineskip}
\begin{lemma}\label{lem:functions}
For each nonconstant rational function $\phi$ on $\bar S$ there is $c_\phi$ with $h(\phi(s))\le c_\phi h$ wherever $\phi$ is defined.
\end{lemma}

\begin{proof}
By functoriality $h(\phi(s))=h_{(\phi)_\infty}(s)+O(1)$, with $(\phi)_\infty$ the divisor of poles. For an integer $n>\deg(\phi)_\infty$ the divisor $n[s_0]-(\phi)_\infty$ has positive degree, so it is ample and its height is bounded below.
\end{proof}

We apply the lemma to finitely many functions: the coordinates $u_\nu$ and $x$, and their conjugates. This gives $h(a)\le ch$ and $\haff(u)\le ch$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:endomorphisms}
Let $s\in S(\Qbar)$, let $L$ be the field generated over $K(s)$ by the endomorphisms of $A_s$, $q(e)=\Tr(ee^\dagger)$ on $\End(A_s)$, with the trace on $H_1$, and $m_s=\dim\cP^0(A_s)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The stable Faltings height satisfies $h_F(A_s)\le ch$.
\item $[L:K(s)]\le|\GL_{4g^2}(\F_3)|$, so $[L:\Q]\le cd$.
\item There are $P_1,\dots,P_{m_s}\in\End(A_s)$, a basis of $\cP^0(A_s)$, with $q(P_j)\le c(dh)^\kappa$, and $\End^0(A_s)$ is spanned by elements $e\in\End(A_s)$ with $q(e)\le c(dh)^\kappa$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the proof of \cite[Prop.~5.2]{OpenAIA2}. (i) Over a finite extension of the function field of $S$ containing the $16$-th roots of unity, we choose a symmetric ample line bundle $\mathcal L$ inducing the principal polarization, with a theta structure of level $2$ in the sense of \cite[\S2.3]{Paz12}, which is carried by $\mathcal L^{\otimes4}\cong[2]^*\mathcal L$, and a generator of $H^0(\mathcal L)$. The theta null point of \cite[Prop.~2.5 and Def.~2.6]{Paz12} is given by the resulting $4^g$ sections of $\mathcal L^{\otimes4}$; another generator rescales all of them together, so it is a well-defined point of $\mathbb P^{4^g-1}$. It spreads out to a morphism from a dense open subset of a finite cover $\tilde S$ of $S$, which extends to the smooth projective completion of $\tilde S$, and the finitely many points of $S$ not under the open subset only enlarge the constant. The pullback of $\mathcal O(1)$ has a height at most $ch$ by the argument of \cref{lem:functions}. Its height at $s$ is Pazuki's theta height $h_\Theta$ of $A_s$, and $|h_\Theta-\tfrac12h_F|\le c\log(\max(h_\Theta,1)+2)$ \cite[Cor.~1.3(1)]{Paz12}. (ii) $\End(A_s\otimes\Qbar)$ is a free $\Z$-module of rank at most $4g^2$, as it embeds in $\End(H_1(A_s,\Z))$. The Galois group acts on it through a finite subgroup of $\GL_{4g^2}(\Z)$, which injects into $\GL_{4g^2}(\F_3)$. (iii) By \cite[\S4, Proposition]{MW94}, applied with both of its integers equal to $g$, every element of $\End(A_s\otimes\Qbar)$ is a rational linear combination of elements $e$ with $q(e)\le c\max([L:\Q],h_F)^\kappa\le c(dh)^\kappa$, by (i) and (ii); its other alternative, that $e(A_s)$ lies in an abelian subvariety of dimension $0$, gives only $e=0$. The map $\pi(e)=\tfrac12(e+e^\dagger)-\tfrac1{2g}\Tr(e)$ is the orthogonal projection onto $\cP^0(A_s)$ for the positive form $q$, and $2g\pi(e)$ is integral since the polarization is principal. Take for the $P_j$ independent elements among the $2g\pi(e)$; then $q(P_j)\le(2g)^2q(e)$.
\end{proof}

For $s$ over a point of type $M$, $m_s=m$, and the $P_j$ are those of \cref{sec:lift}.

\subsection{Lattices and coordinates}\label{sec:lattices}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:lattice}
For every finite place $v$ of $L$ there is a lattice $\mathcal H_v\subset H_s\otimes L_v$ over the ring of integers of $L_v$ preserved by $\End(A_s)$. At a place over $p\notin\cS$ with $s$ in the residue disk of $s_0$ it is the lattice spanned by the frame.
\end{proposition}

\begin{proof}
We follow the proof of \cite[Prop.~5.3]{OpenAIA2}, which carries the divisor argument of Edixhoven and Lido \cite[Prop.~6.7.1]{EL23} from a trait to a regular base. Let $\mathfrak X_i$ and $G_i$ be as in \cref{sec:bad}. Every vertical prime divisor of the smooth scheme $G_i\times_{\mathfrak X_i}G_i$ over $\mathfrak X_i$ is pulled back from $\mathfrak X_i$, since the fibers are geometrically integral, so the Poincar\'e biextension over the abelian locus extends uniquely to a normalized biextension $\mathcal B$ of $G_i\times G_i$. Its two partial group laws extend as well, by the same argument: each is a rational isomorphism of line bundles rigidified along the identity on a fiber product of copies of $G_i$ over $\mathfrak X_i$, so its divisor is vertical, hence pulled back from $\mathfrak X_i$, and it is zero because the isomorphism respects the rigidifications. Restricting $\mathcal B$ to the product of $G_i$ with the first infinitesimal neighborhood of the identity gives an extension of $G_i$ by its invariant differentials. Over each point of $G_i$, the trivializations of $\mathcal B$ on the product of that point with the first-order neighborhood of the identity that reduce to the rigidification at the identity form a torsor under the invariant differentials, because the ideal is square-zero, and the first biextension law makes these torsors a group extension. Its Lie algebra $\mathcal H$ is locally free of rank $2g$, an extension of ranks $g$ and $g$. On the abelian locus over $\Q$ it is the Lie algebra of the universal vector extension, which is $H_1^{\mathrm{dR}}$. Over a trait whose generic point lies in that locus, an endomorphism $e$ of the generic fiber and $e^\dagger$ extend \cite[Prop.~3.3.1.5]{Lan13}, and $e$ acts on the extension through the isomorphism $(e,1)^*\mathcal B\cong(1,e^\dagger)^*\mathcal B$, which extends from the generic fiber by the same argument, so it preserves $\mathcal H$. By properness, $s$ extends to $\mathfrak X_i$ at every finite place of residue characteristic not $\ell_i$, and $\ell_1\ne\ell_2$. At $p\notin\cS$ with $s$ in the residue disk, the abelian scheme over the model of $S^\circ$ gives the same lattice, which the frame spans.
\end{proof}

At a place of kind \textup{(b)}, $s$ lies in the disk $\Delta_w$ about the center at one of its places $w$ of toric reduction (\cref{lem:torus}). The height step keeps these places, and the coordinate bound there is the next lemma, in every genus and for every type: integral endomorphisms have bounded denominators in the frame on $\Delta_w$, independently of their size, of the point, of its degree and of the ramification. The $\cA_2$ preprint excludes these places from its coordinate bound \cite[Prop.~5.5]{OpenAIA2}, as the points it bounds avoid a small disk about its center there, where they would share its toric subspace \cite[Lemma~4.3 and Prop.~4.5]{OpenAIA2}.

\begin{lemma}\label{lem:toric-frames}
Let $w$ be a finite place of $K$ at which $A_{t_0}$ does not have potentially good reduction, and $\Delta_w$ the disk of \cref{lem:torus}. There is $c_w$ with the following property. Let $s$ be a point of $S$ algebraic over $K$, $e\in\End(A_s)$, and $v$ a place over $w$ of a finite extension of $K(s)$ over which $e$ is defined, and suppose that the realization $s_v$ of $s$ at $v$ lies in $\Delta_w$. Then every entry of the matrix of $e$ in the frame at $s$ has absolute value at most $c_w$ at $v$. The same holds on the conjugates $S^\tau$.
\end{lemma}

\begin{proof}
Let $p$, $i$, $F$, $\Spec\mathcal A$, its basis $(\varepsilon_k)$ of $\mathcal H$ and the matrix $Q$ be as in the proof of \cref{lem:torus}. On $\Delta_w$ the entries of $Q$ and $Q^{-1}$ are power series in $x$ over $F$ that converge on a disk of twice its radius, so at every point of $\Delta_w$, over every finite extension of $F$, they have absolute value at most a constant $c'_w$. Let $s$, $e$ and $v$ be as in the statement; enlarging the extension, we may assume that it contains $F$, which changes no absolute value. By the proof of \cref{lem:torus}, $s_v$ gives an integral point of $\Spec\mathcal A$, so by the proof of \cref{prop:lattice}, with the model $\mathfrak X_i$ and $\ell_i\ne p$, the lattice spanned by the $\varepsilon_k(s_v)$ over the ring of integers at $v$ is preserved by $e$. So the matrix $E$ of $e$ in this basis is integral at $v$, and the matrix of $e$ in the frame at $s$ is $Q(s_v)^{-1}EQ(s_v)$, whose entries have absolute value at most $c_w'^2$ at $v$ by the ultrametric inequality. The constant depends only on the choices made with $t_0$ and $w$. On $S^\tau$ we conjugate all choices.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:frames}
For $e\in\End(A_s)$ let $\|e\|_v$ be the largest absolute value of an entry of the matrix of $e$ in the frame at $s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sum_{v\nmid\infty}w_v\log^+\|e\|_v\le ch$. The term at $v$ is $0$ if $v$ is of kind \textup{(c)}, and at most $c$ if $v$ is of kind \textup{(a)} or \textup{(b)}.
\item At an archimedean $v$, $\|e\|_v\le c_v(s)q(e)^{1/2}$, with $\sum_{v\mid\infty}w_v\log^+c_v(s)\le ch$, and $c_v(s)\le c$ if $s\in\Delta_v$.
\end{enumerate}
The same holds on the conjugates $S^\tau$.
\end{lemma}

\begin{proof}
We follow the construction at the end of \cite[\S5.2]{OpenAIA2}, the proof of \cite[Lemma~5.4]{OpenAIA2} and, at infinity, \cite[\S5, (5.7)--(5.8)]{OpenAIA2}. (i) For $i=1,2$ let $\mathcal X_i$ be the closure of the graph of $S\to\mathfrak X_i$ in $\mathcal X[1/\ell_i]\times_{\Z[1/\ell_i]}\mathfrak X_i$, where $\mathcal X$ is a projective model of $\bar S$ over $\mathcal O_K$. The frame vectors of $H$, their duals and the coordinate maps are finitely many rational sections of vector bundles over $\mathcal O_K[1/\ell_i]$, extended as coherent sheaves to $\mathcal X_i$. Let $\overline{\mathcal X}_i$ be the closure of $\mathcal X_i$ in a projective space over $\mathcal O_K$, for a projective embedding of $\mathcal X_i$ over $\mathcal O_K[1/\ell_i]$. A fixed section $\varsigma_i$ of a power of an ample line bundle on $\overline{\mathcal X}_i$, not vanishing at $s_0$, clears their denominators over $\mathcal O_K[1/\ell_i]$. For $s$ not a zero of $\varsigma_1\varsigma_2$ and $e$ preserving $\mathcal H_v$, this gives $\log^+\|e\|_v\le-c\log\|\varsigma_i(s)\|_v$ at the finite places $v$ not over $\ell_i$, which is nonnegative there; at the places over $\ell_i$ we use the other model, as $\ell_1\ne\ell_2$. The sum of $-\log\|\varsigma_i(s)\|_v$ over all places is a height of $s$ for an ample bundle, so the two partial sums together are at most $ch$. At places of kind (c) the frame is integral and spans $\mathcal H_v$. At places of kind (a) over $\cS$, after a fixed extension the frame and its inverse are bounded on $\Delta_v$, uniformly in further extensions. At places of kind (b) the term is at most $c$ by \cref{lem:toric-frames}. (ii) Rosati adjunction is adjunction for the Hodge metric, so the Hodge operator norm of $e$ is at most $q(e)^{1/2}$. On a finite cover making the local monodromy at the punctures unipotent, the Hodge norms of the frame vectors and their duals are at most $c|y|^{-\kappa}(1+|\log|y||)^\kappa$ in a local parameter $y$ at a puncture, by Schmid's norm estimates \cite{Sch73}. In a bounded angular sector the canonical extension frame differs from a flat frame by a polynomial in $\log y$, and regular singularity makes the changes between our algebraic frame and the canonical frame, in both directions, meromorphic at the puncture. So $\log^+c_v(s)$ is bounded by a multiple of a Weil function of the boundary divisor plus a constant, and the sum is at most $ch$. On the compact disk $\Delta_v$ the bound is uniform.
\end{proof}

\begin{corollary}\label{cor:coordinates}
For $s$ over a point of type $M$, $\haff(\mathbf P)\le c(h+\log d)$; at places of kind \textup{(c)} the coordinates of $\mathbf P$ are integral; at places of kinds \textup{(a)} and \textup{(b)}, $\log^+\|\mathbf P\|_v\le c(1+\log(dh))$. For $\mathbf P'=\rho(\mathbf P)$ in the conjugate frame, the heights agree, and at a place $\fP$ over a place of kind \textup{(c)} with $\rho=\sigma_\fP|_L$ its coordinates are integral.
\end{corollary}

\begin{proof}
Combine \cref{prop:endomorphisms}(iii), \cref{prop:lattice} and \cref{lem:frames}; at the finite places of kind (b) the bound is \cref{lem:toric-frames}. For $\mathbf P'$, coordinates in the conjugate frame are conjugates of coordinates, so heights agree; at a place $\fP$ over a place of kind (c) with $\rho=\sigma_\fP|_L$, $\rho(s)=\sigma_\fP(s)$ is in the residue disk of $\rho(s_0)$ and $\cS$ was chosen for all conjugates.
\end{proof}

\subsection{Groups of places}\label{sec:groups}

We group the kept places. A place of kind (a) gets the label (archimedean or not, $\mathbf r$), with $\mathbf r$ from \cref{prop:systems}(i). The places of kind (b) form one group, and so do those of kind (c1), and those of kind (c3). A place $\fP$ over a place of kind (c2) gets the label $\rho=\sigma_\fP|_L\in\Hom(L,\Qbar)$. Places with the same label form a group, and all places of a group carry the same system, since its constants, among the $B_i$, $D_k$, $n_k$, $\mathbf r$ and $B_i'=\rho(B_i)$, the conjugate curve and its germs depend only on the label. There are at most $(1+\#\cS)[L:\Q]$ groups of kind (a), since each embedding of $L$ over $\infty$ or $\cS$ gives one label, and at most $[L:\Q]$ of kind (c2). So there are at most $(2+\#\cS)[L:\Q]+3\le cd$ groups.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:mass}
Let $\mathcal T(a)$ be the set of primes $p\notin\cS$ with $|a|_v<1$ for some place $v\mid p$. Then $\sum_{p\in\mathcal T(a)}\beta_p\le c(1+\log(dh))^2$. Either $h\le cd^\kappa$, or some group $\Omega$ has $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h/(cd)$.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~6.1]{OpenAIA2}. Take local Weil functions $\lambda_v$ for $[s_0]$ with $\sum_vw_v\lambda_v(s)=h_{[s_0]}(s)+O(1)$, normalized so that at $p\notin\cS$, $\lambda_v(s)=\log|a|_v^{-1}$ on the residue disk of $s_0$ and $\lambda_v(s)=0$ off it. At each of the finitely many embeddings of $K$ over $\infty$ or over $\cS$, $\lambda_v=\log|x|_v^{-1}+O(1)$ on $\Delta_v$, respectively $\Delta_w$. Off the open disk with the same center and radius, $\lambda_v$ is bounded above, since that complement of a disk is compact in the Berkovich analytification of $\bar S$ (or in $\bar S(\C)$) and does not contain $s_0$. This holds over every finite extension, so of the places that are not kept, those at which $s$ lies outside $\Delta_v$, $\Delta_w$ or the residue disk of $s_0$ contribute at most $c$, and the others lie over $p\notin\cS$, with $s$ in the residue disk and $|a|_v\ge\exp(-2\beta_p)$. These lie over primes $p\in\mathcal T(a)$, and they contribute at most $2\beta_p$ per unit of weight above $p$. A place of $\Q(a)$ over $p$ at which $|a|<1$ contributes at least $\log 2/[\Q(a):\Q]$ to $h(1/a)=h(a)$, so $\#\mathcal T(a)\le[\Q(a):\Q]h(a)/\log 2\le cdh$. The $i$-th prime is at least $i+1$ and $\log u/(u-1)$ decreases, so
\[
\sum_{p\in\mathcal T(a)}\beta_p\le\sum_{i\le cdh}\frac{\log(i+1)}{i}\le c(1+\log(dh))^2.
\]
In all, the kept places carry at least $h-c(1+\log(dh))^2$, which is at least $h/2$ unless $h\le cd^\kappa$; then one of the at most $cd$ groups carries at least $h/(cd)$. Splitting a place of $L$ into the places of $\tilde L$ above it preserves the sum.
\end{proof}

\subsection{Coefficients and tails}\label{sec:coefficients}

Write $T(a)=\sum_nT_na^n$, $T(a)^{-1}=\sum_nT^-_na^n$ and $f_\nu(a)=\sum_nf_{\nu,n}a^n$. Each member of a system, other than a base expression, is a polynomial with coefficients in $K$, or in $K\rho(K)$ for the paired system with label $\rho$, in the entries of $T(a)$, $T(a)^{-1}$ and $\mathbf P$, and, for the paired system, of $T'(aR)$, $T'(aR)^{-1}$ and $\mathbf P'$, minus $r_{ij}$ for the single system. Its degree is bounded in terms of $g$. Expanding in $a$ writes it as $\sum_ne_na^n$, with $e_n$ a polynomial in the coordinates $U$ of $z$ other than $a$. The base expressions have coefficients $u_\nu-f_{\nu,0}$, $-f_{\nu,n}$, and $u'_\nu-f'_{\nu,0}$, $-f'_{\nu,n}R^n$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:coefficients}
For each group, with its point $z=(a,U)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\haff(z)\le c(h+\log d)$, and $\sum_{v\in\Omega}w_v\log^+\|U\|_v\le c(1+\log(dh))$, with zero terms at places over places of kind \textup{(c)}.
\item $\deg e_n\le c(1+n)$ and $\haff(e_n)\le c(1+n)^2+c(1+\log(dh))$.
\item the tails satisfy the inequality of \cref{thm:interpolation}\textup{(ii)} with $b_v=\beta_p$ at places over places of kind \textup{(c)} and $\sum_{v\in\Omega}w_vb_v\le c(1+\log(dh))^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
We adapt the coefficient and tail estimates in the proof of \cite[Prop.~6.5]{OpenAIA2} to the systems of minors and to the toric disks.

(i) The coordinates are $a$, $u$, $\mathbf P$, and for the paired system $u'$, $\mathbf P'$ and $R$, with $h(R)\le2h(a)$ and $|R|_\fP=1$. Use \cref{lem:functions}, \cref{cor:coordinates}, and the boundedness of $u$ on the disks $\Delta_v$ and $\Delta_w$ and its integrality on the residue disks.

(ii) The degree of $e_n$ in $U$ is bounded in terms of $g$, except for the factor $R^n$ in the paired system and the base expressions $-f'_{\nu,n}R^n$. At $p\notin\cS$, $n!T_n$ and $n!T^-_n$ are integral, by the recurrence for the solution of an integral connection at an ordinary point with value $1$ there, and $f_{\nu,n}$ is integral. The coefficient of $a^n$ in a product of power series whose $n$-th coefficients times $n!$ are integral has the same property, by the multinomial theorem, so the coefficients of $n!e_n$ are integral at $p\notin\cS$. At the finitely many other places $\|T_n\|_v,\|T^-_n\|_v\le c_v^{n+1}$, and $e_n$ has at most $c(1+n)^c$ terms. So for $n\ge1$ the coefficients of $e_n$ have height at most $c(1+n\log(n+1))$. Those of $e_0$ also involve the $r_{ij}$, which are integers with $|r_{ij}|\le c(dh)^\kappa$ by \cref{prop:systems}(i) and \cref{prop:endomorphisms}(iii), and are the only constants that depend on $s$.

(iii) At a place over a place of kind (c), all coordinates and constants are integral, so $|e_n(U)|_v\le|n!|_v^{-1}\le e^{n\beta_p}$, and as $|a|_ve^{\beta_p}<e^{-\beta_p}<1$, $|\sum_{j\ge l}a^je_j(U)|_v\le|a|_v^le^{l\beta_p}$. These places lie over primes in $\mathcal T(a)$, so \cref{lem:mass} bounds $\sum_vw_vb_v$ there. At a place of kind (a) or (b) over $v_0=v|_K$, each germ converges on $|x|_v=3\varrho_v/4$, with $\varrho_v$ as in \cref{sec:comparison}, so $|e_n(U)|_v\le M_v(3\varrho_v/4)^{-n}$ with $M_v=c_v\max(1,\|U\|_v)^c\max(1,\|\mathbf r\|_v)$ and $c_v$ depending only on $v_0$ (Cauchy's estimate). As $|a|_v\le\varrho_v/2$, the tail from $l$ on is at most $3M_v(4|a|_v/3\varrho_v)^l$, so $b_v=\log(3M_v)+\log(4/3\varrho_v)$ works. These places have total weight at most $1+\#\cS$, and $\log^+\|\mathbf r\|_v$ is $0$ at finite places and at most $c(1+\log(dh))$ at infinite ones.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:heights}}{Theorem 1.8}}\label{sec:proof-height}

\emph{Reductions.} The bound over the enlarged field $K$ gives it over the original one. Let $\Sigma$ be the finite set of singular points of $C$; the points $\tilde t$ over $\Sigma$ are finitely many, and we take $c$ larger than their heights. For $t\notin\Sigma$, $K(\tilde t)=K(t)$, and the finite map $S_0\to\tilde C$, of degree $b_0$, is flat over the regular curve $\tilde C$; so $t$ has a lift to $S_0$ of degree at most $b_0[K(t):K]$, and by \cref{lem:lift} a lift $s\in S$ with $[K(s):K]\le|\bar\Gamma|b_0[K(t):K]$. If $\Delta$ is the divisor of $h_D$ on the completion of $\tilde C$ and $\Delta_S$ its pullback to $\bar S$, then for an integer $n>\deg\Delta_S$ the divisor $n[s_0]-\Delta_S$ has positive degree, so $h_D(\tilde t)\le n\,h_{[s_0]}(s)+c$. It therefore suffices to prove $h\le cd^\kappa$ for the points $s$ of $S$ over points of type $M$ other than the finitely many omitted in \cref{sec:lift}.

\emph{Selection.} By \cref{lem:mass}, either $h\le cd^\kappa$ or there is a group $\Omega$ with $\sum_{v\in\Omega}w_v\log|a|_v^{-1}\ge h/(cd)$. Its equations hold at every place of $\Omega$ by \cref{prop:systems}.

\emph{Hypotheses.} We apply \cref{thm:interpolation} to $\Omega$, with the fixed data $n=1+k+4g^2m$, or $2+2k+8g^2m$ for the paired system, a number $s_1$ that depends only on $g$ and the number $k$ of coordinates of the chart, a number $b$ that depends only on $g$, a suitable $C_0$, and the germs $T^\tau$, $(T^\tau)^{-1}$, $f_\nu^\tau$ of the conjugates $S^\tau$. Hypothesis (i) is \cref{lem:coefficients}(i) with the lower bound for $\Omega$ of \cref{lem:mass}, and (ii) is \cref{lem:coefficients}(ii) and (iii). For (iii), each $E_\alpha$ is a polynomial of degree bounded in terms of $g$ in the entries of $T(a)$, $T(a)^{-1}$ (or $T'(aR)$, $T'(aR)^{-1}$) and the coordinates of $\mathbf P$ (or $\mathbf P'$), or linear in $u$ and $f_\nu(a)$, and its only constants depending on $s$ are the $r_{ij}$. Hypothesis (iv) is \cref{prop:single} for groups of kind (a), \cref{prop:minors} for those of kinds (b), (c1) and (c3), and \cref{thm:paired} for those of kind (c2). The fixed data depend only on the kind of the group, so \cref{thm:interpolation} gives $h\le cd^\kappa$. \qed

\section{Finiteness}\label{sec:finiteness}

This section deduces \cref{thm:main} and its corollaries from \cref{thm:heights}: a Galois-stable set of points of $C$ of types other than the scalar one, with heights bounded polynomially in their degree, is finite (\cref{prop:count}). At the end we compute the types of the points in \cref{thm:first,a3:thm:main,cor:simple,cor:products} (\cref{sec:corollaries}), and describe the points of the three excepted types of \cref{thm:classification} (\cref{sec:exceptional}).

Let $\check{\mathfrak H}_g$ be the compact dual of $\mathfrak H_g$, the variety of Lagrangian subspaces of $\C^{2g}$ for the standard form $\psi$, and $F_\tau\in\check{\mathfrak H}_g$ the Hodge filtration of $\tau\in\mathfrak H_g$; the map $\tau\mapsto F_\tau$ identifies $\mathfrak H_g$ with an open subset of $\check{\mathfrak H}_g$, equivariantly for $\Sp_{2g}(\R)$. A point $\tau$ gives an integral symplectic basis of $H_1$ of the abelian variety it represents, and in it the endomorphisms are the integral matrices that preserve $F_\tau$. For $\tau=\gamma\cdot\tau_0$, $\gamma\in\Sp_{2g}(\R)$, with $\tau_0$ the point fixed by the maximal compact subgroup $K_\infty$, the Hodge metric at $\tau$ is $\|y\|_\tau=\|\gamma^{-1}y\|$, the Euclidean norm.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:siegel}
Let $\mathfrak F$ be a finite union of translates $\delta\mathfrak S\tau_0$, with $\delta\in\Sp_{2g}(\Q)$, of a standard Siegel set $\mathfrak S\subset\Sp_{2g}(\R)$. There is $c$ such that for every $\tau\in\mathfrak F$ and every nonzero $e\in M_{2g}(\Z)$ commuting with the complex structure of $\tau$, every entry of $e$ has absolute value at most $c\,q(e)$, where $q(e)=\Tr(ee^\dagger)$ is the squared Hilbert--Schmidt norm for the Hodge metric at $\tau$.
\end{lemma}

\begin{proof}
Conjugating by these $\delta$ changes $e$ by bounded denominators and entries by bounded factors, so we may take $\tau=\gamma\tau_0$ with $\gamma=n\alpha k\in\mathfrak S$, where $n$ lies in a compact set of upper triangular unipotent matrices, $\alpha=\diag(\alpha_1,\dots,\alpha_{2g})$ in the positive chamber, and $k\in K_\infty$, in a basis $e_1,\dots,e_g,f_g,\dots,f_1$ ordered so that the Borel subgroup is upper triangular. Then $\alpha_i/\alpha_j\ge c_0>0$ for $i\le j$, and the vectors paired by $\psi$ have indices $i$ and $\bar\imath=2g+1-i$, with $\alpha_{\bar\imath}=\alpha_i^{-1}$. Let $X=n^{-1}en$ and $\tilde X=\alpha^{-1}X\alpha$, so that $\tilde X_{ij}=X_{ij}\alpha_j/\alpha_i$. As $\gamma^{-1}e\gamma=k^{-1}\tilde Xk$, the Hilbert--Schmidt norm of $\tilde X$ is $q(e)^{1/2}$, and $|X_{ij}|\le q(e)^{1/2}\alpha_i/\alpha_j$. Since $n$ is upper triangular, $e_{ij}$ is a bounded combination of the $X_{i'j'}$ with $i'\ge i$ and $j'\le j$, for which $\alpha_{i'}/\alpha_{j'}\le c_0^{-2}\alpha_i/\alpha_j$; so $|e_{ij}|\le c\,q(e)^{1/2}\alpha_i/\alpha_j$. As $e$ is integral, $e_{ij}=0$ when $\alpha_i/\alpha_j<c^{-1}q(e)^{-1/2}$. As $n$ and $n^{-1}$ are upper triangular, $X_{ij}$ is a bounded combination of the $e_{i'j'}$ with $i'\ge i$ and $j'\le j$, for which $\alpha_{i'}/\alpha_{j'}\le c_0^{-2}\alpha_i/\alpha_j$; so, for a larger $c$, all of them vanish when $\alpha_i/\alpha_j<c^{-1}q(e)^{-1/2}$, and then $X_{ij}=0$. Since $\gamma^{-1}e\gamma$ commutes with the complex structure of $\tau_0$, which exchanges the vectors $i$ and $\bar\imath$ up to sign, $|\tilde X_{ij}|=|\tilde X_{\bar\imath\bar\jmath}|$. If $\alpha_i/\alpha_j>c\,q(e)^{1/2}$, then $\alpha_{\bar\imath}/\alpha_{\bar\jmath}=\alpha_j/\alpha_i<c^{-1}q(e)^{-1/2}$, so $X_{\bar\imath\bar\jmath}=0$, hence $\tilde X_{ij}=0$ and $X_{ij}=0$. So a nonzero $X_{ij}$ has $\alpha_i/\alpha_j\le c\,q(e)^{1/2}$ and $|X_{ij}|\le c\,q(e)$, and $e=nXn^{-1}$ has entries of absolute value at most $c\,q(e)$.
\end{proof}

With \cref{prop:endomorphisms}(iii) and \cref{thm:heights}, \cref{lem:siegel} bounds the height of $\mathfrak A_t$ as a rational point of a Grassmannian, in the frame at a point of a fundamental set (\cref{prop:count}). This is what Daw and Orr call a parameter height bound, with the algebra itself as the parameter, and we follow their scheme \cite[\S6.5]{DO22}, \cite[\S1.D]{DO23}. Such bounds were proved for simple $A_s$ whose endomorphism algebra is of type I or II by Daw and Orr \cite[Thm.~1.2 and Prop.~7.1]{DO23}, and of type III or IV by Bhatta \cite[Thms.~1.8 and~3.7]{Bhatta}. Daw and Orr expect that for non-simple $A_s$ they can be proved with the existing techniques, possibly with technical complications \cite[\S1.A]{DO-LGO}. \Cref{lem:siegel} is the case we need, for endomorphisms and with a linear bound, of Urbanik's bound for integral Hodge vectors on Hodge-theoretic Siegel sets \cite[Lemma~2.2]{Urb25}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:galois}
Let $t\in\cA_g(\Qbar)$ and $\sigma\in\mathrm{Gal}(\Qbar/\Q)$. Then $\sigma(t)$ has the same type as $t$.
\end{lemma}

\begin{proof}
Let $\ell'$ be a prime. The action of $\sigma$ on torsion points is an isomorphism $V_{\ell'}A_t\to V_{\ell'}A_{\sigma(t)}$ that carries $\mathfrak A_t$ onto $\mathfrak A_{\sigma(t)}$ and multiplies the Weil pairings by a scalar; divided by a square root of it, it is symplectic over $\bar\Q_{\ell'}$. By the comparison of Betti and \'etale homology it is a $\bar\Q_{\ell'}$-point of the scheme of symplectic isomorphisms $H_1(A_t,\Q)\to H_1(A_{\sigma(t)},\Q)$ that carry $\mathfrak A_t$ onto $\mathfrak A_{\sigma(t)}$. This scheme is of finite type over $\Q$, so it has a $\C$-point.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:lagrangians}
Let $g\ge3$ and let $M$ be the type of a point of $\cA_g$, other than the scalar type. Some $X\in M^0$ is such that the $X$-invariant Lagrangian subspaces of $V$ form a variety of dimension at most $g(g-1)/2+1$. So the variety of $M$-invariant Lagrangian subspaces of $V$ has dimension $\delta\le g(g-1)/2+1$, and $\delta+1<g(g+1)/2$.
\end{lemma}

\begin{proof}
Let $t$ be a point of type $M$, and identify $V$ with $H_1(A_t,\C)$ by a symplectic isomorphism that carries $M$ to $\mathfrak A_t\otimes\C$. As $M$ is not scalar, $\cP^0(A_t)$ contains some $X\ne0$, which is not a scalar as it is trace-free. It is self-adjoint for the Hodge metric, since the Rosati involution is the adjoint for it, so it is semisimple with real eigenvalues, at least two of them. Its eigenspaces $V_\lambda$ in $H_1(A_t,\C)$ are orthogonal for $\psi$, since $\psi(Xu,v)=\psi(u,Xv)$, so they are nondegenerate, of dimensions $2g_\lambda$ with $g_\lambda\ge1$ and $\sum_\lambda g_\lambda=g$. An $X$-invariant Lagrangian $\Lambda$ is the sum of the isotropic spaces $\Lambda\cap V_\lambda$, which then have dimensions $g_\lambda$, and every sum of Lagrangians of the $V_\lambda$ is an $X$-invariant Lagrangian. So the $X$-invariant Lagrangians form a variety isomorphic to $\prod_\lambda\mathrm{LG}(V_\lambda)$, of dimension $\sum_\lambda g_\lambda(g_\lambda+1)/2$, and the $M$-invariant ones a closed subvariety of it. By convexity this sum is largest for the partition $(g-1,1)$, where it is $g(g-1)/2+1$. Finally $g(g-1)/2+2<g(g+1)/2$ as $g\ge3$.
\end{proof}

\begin{lemma}\label{lem:algebraic}
Let $C$ be as in \cref{thm:main} and let $t\in C(\C)$ have a type other than the scalar one. Then $t$ is algebraic.
\end{lemma}

\begin{proof}
The Mumford--Tate group of $A_t$ commutes with the nonscalar elements of $\cP^0(A_t)$, so it lies in a proper reductive subgroup of $\GSp_{2g}$, and the smallest special subvariety of $\cA_g$ containing $t$ is proper. It is defined over $\Qbar$ and does not contain $C$, so it meets $C$ in finitely many points, which are algebraic.
\end{proof}

\begin{proposition}\label{prop:count}
Let $K$ be a number field, $C\subset\cA_g$, $g\ge3$, a geometrically irreducible curve over $K$ contained in no proper special subvariety, $h$ as in \cref{thm:heights}, and $c,\kappa>0$. Let $\mathcal N$ be a set of points of $C(\Qbar)$ of types other than the scalar one, stable under $\mathrm{Gal}(\Qbar/K)$, such that every $\tilde t\in\tilde C(\Qbar)$ above a point $t\in\mathcal N$ has $h(\tilde t)\le c[K(t):K]^\kappa$. Then $\mathcal N$ is finite.
\end{proposition}

\begin{proof}
The argument is the strategy of Habegger and Pila in the form of Daw and Ren \cite[Thm.~14.2]{DR18}, written out for the sets we need. As there are finitely many types in genus $g$ and conjugates have the same type (\cref{lem:galois}), we may assume that all points of $\mathcal N$ have one type $M$. Enlarging $K$ changes neither the hypothesis, with other constants, nor the conclusion, so we may take $K$, $S_0$ and $t_0$ as in \cref{sec:curve}, with $t_0$ any point of $S_0(K)$. Let $t\in\mathcal N$ be a nonsingular point of $C$, $d_0=[K(t):K]$ and $d=\max(2,d_0)$. Below, $c$ and $\kappa$ change from line to line.

\emph{Small generators.} As in the reductions of \cref{sec:proof-height}, $t$ has a lift $s\in S_0$ with $[K(s):K]\le b_0d_0$, and $h_{\Delta_0}(s)=h(\tilde t)+O(1)\le cd^\kappa$ for the pullback $\Delta_0$ of the divisor of $h_D$ to the completion of $S_0$, which has positive degree. The proof of \cref{prop:endomorphisms}, on $S_0$ in place of $S$ and with $h_{\Delta_0}$ in place of $h_{[s_0]}$, then shows that $\End^0(A_t)$ is spanned by elements $e\in\End(A_t)$ with $q(e)\le cd^\kappa$, so $\cP^0(A_t)$ is spanned by the integral elements $2g\pi(e)$ of norm at most $(2g)^2q(e)$. By \cref{lem:words}, $\mathfrak A_t$ is spanned by the words of length at most $4g^2-1$ in them, and $q(xy)\le q(x)q(y)$, as $q^{1/2}$ is the Hilbert--Schmidt norm for the Hodge metric. So $\mathfrak A_t$ is spanned by elements $e\in\End(A_t)$ with $q(e)\le cd^\kappa$.

\emph{Rational points.} Let $\pi_N\colon\mathfrak H_g\to \cA_{g,N}(\C)$ be the uniformization of the component containing $\mathcal D=\mathcal D_{\mathrm{id}}$ (\cref{sec:curve}), and $\mathfrak F=\bigcup_i\gamma_i\mathfrak F_g$, with $\mathfrak F_g$ Siegel's fundamental set and $\gamma_i\in\Sp_{2g}(\Z)$ coset representatives of $\Gamma(N)$. As $\mathfrak F_g$ lies in a standard Siegel set, $\mathfrak F$ lies in a set as in \cref{lem:siegel}. The uniformization $\mathfrak H_g\to\cA_g(\C)$ is definable in $\R_{\mathrm{an},\exp}$ on $\mathfrak F_g$ by \cite[Thm.~8.3]{PS13}, and so on $\mathfrak F$, as it is invariant under $\Sp_{2g}(\Z)$ and each $\gamma_i$ acts on $\mathfrak H_g$ by a semialgebraic map. The forgetful map $\cA_{g,N}\to\cA_g$ is finite and algebraic, so the pairs $(\tau,y)\in\mathfrak F\times \cA_{g,N}(\C)$ for which $y$ lies over the image of $\tau$ in $\cA_g(\C)$ form a definable set with finite fibers over $\mathfrak F$. By cell decomposition, $\mathfrak F$ is a finite union of connected definable cells over each of which this set is the union of the disjoint graphs of finitely many continuous definable maps. On each cell the continuous map $\pi_N$, whose graph lies in this set, agrees with one of these maps, since the set where it agrees with a given one is open and closed. So $\pi_N|_{\mathfrak F}$ is definable. The $d_0$ conjugates of $t$ over $K$ lie in $\mathcal N$, with the same degree, so the bound above holds for them. The conjugates of $s$ are at least $d_0$, and their images in $\mathcal D$ at least $d_0/c$; each image has a preimage $\tau\in\mathfrak F$, and we take one for each. For such $\tau$, the basis given by $\tau$ carries $\mathfrak A_{t'}$, for the point $t'$ under $\tau$, to a subspace $\mathfrak b_\tau\subset M_{2g}(\Q)$ that preserves $F_\tau$. By \cref{lem:galois}, $\mathfrak b_\tau\otimes\C$ lies in the orbit $\mathcal O$ of $M$ under conjugation by $\Sp_{2g}(\C)$ in the Grassmannian of subspaces of $M_{2g}(\C)$ of dimension $\dim M$, a constructible set. By the bound above and \cref{lem:siegel}, $\mathfrak b_\tau$ is spanned by integral matrices with entries of absolute value at most $cd^\kappa$, so in one of finitely many affine charts of the Grassmannian it has rational coordinates, quotients of integral minors, of multiplicative height at most $\mathsf T=cd^\kappa$.

\emph{The count.} Let
\[
Z=\{(\mathfrak b,\tau)\in\mathcal O(\R)\times\mathfrak F:\ \pi_N(\tau)\in\mathcal D,\ \mathfrak bF_\tau\subset F_\tau\},
\]
in one affine chart, with $\mathcal O(\R)$ the real points of $\mathcal O$; it is definable. Apply \cite[Cor.~7.2]{HP16} to $Z$, for points whose first coordinates are rational, and with $\epsilon=1/(2\kappa)$, in each of the finitely many charts. If $d_0$ is large, then $d_0/c>c'\mathsf T^\epsilon$, and there is a continuous definable $\beta\colon[0,1]\to Z$ whose first projection is semialgebraic and whose second projection $\tau(\cdot)$ is not constant.

\emph{Dimensions.} As in Orr's proof of \cite[Prop.~3.5 and Lemma~3.6]{Orr21}, the complex Zariski closure $\mathcal Y$ of the first projection, a semialgebraic arc, has dimension at most $1$. Every $\mathfrak b\in\mathcal O(\C)$ is conjugate to $M$, so its invariant Lagrangians form a variety of dimension $\delta$, as in \cref{lem:lagrangians}. So the pairs $(\mathfrak b,F)$ with $\mathfrak b\in\mathcal Y\cap\mathcal O(\C)$ and $\mathfrak bF\subset F$ form a constructible set of dimension at most $1+\delta$, whose projection to $\check{\mathfrak H}_g$ has a Zariski closure $\mathcal X$ of dimension at most $1+\delta$, and $F_{\tau(u)}\in\mathcal X$ for all $u$.

\emph{Monodromy.} The set $\tau([0,1])$ is uncountable, and $\pi_N^{-1}(\mathcal D)$ has countably many irreducible components (\cref{lem:components}(i)), so one of them, $Y$, contains uncountably many $\tau(u)$. The image of $Y$ in $\check{\mathfrak H}_g$ is an irreducible analytic curve that meets the algebraic set $\mathcal X$ in an uncountable set, which has an accumulation point on the curve, so it lies in $\mathcal X$. By \cref{lem:components}(ii), $Y$ is stable under a subgroup $\Delta_U$ of $\Sp_{2g}(\Z)$ whose Zariski closure is $\Sp_{2g}$, so its Zariski closure in $\check{\mathfrak H}_g$ is stable under $\Sp_{2g}(\C)$, which is transitive; so it is $\check{\mathfrak H}_g$, of dimension $g(g+1)/2$. This contradicts $\dim\mathcal X\le1+\delta<g(g+1)/2$ (\cref{lem:lagrangians}).

So $d_0$ is bounded on $\mathcal N$, and the points $\tilde t$ above $\mathcal N$ have bounded degree and bounded height. By Northcott's theorem they are finitely many.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
$C$ is defined and geometrically irreducible over a number field $K$. By \cref{thm:classification}, $M$ is not in \textup{(F)}. The scalar type is in \textup{(F1)}, so $M$ is not scalar, and the points of $C$ of type $M$ are algebraic by \cref{lem:algebraic}. If there is one, enlarge $K$ so that it is a $K$-point $t_0$. The points of type $M$ form a set stable under $\mathrm{Gal}(\Qbar/K)$ (\cref{lem:galois}), and by \cref{thm:heights} every $\tilde t$ above one of them has $h(\tilde t)\le c[K(t):K]^\kappa$. By \cref{prop:count} they are finitely many.
\end{proof}

\subsection{The types of the corollaries}\label{sec:corollaries}

The corollaries need the algebra generated by the symmetric elements of a simple algebra with a positive involution.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:symmetric}
Let $\mathfrak D$ be a simple $\Q$-algebra with a positive involution $\dagger$, with center $F$, and let $F_0\subset F$ be the subfield fixed by $\dagger$ and $\mathcal S$ the space of symmetric elements of $\mathfrak D$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The algebra generated by $\mathcal S$ is $\mathfrak D$ if $\mathcal S\not\subset F$, and $F_0$ if $\mathcal S\subset F$.
\item If $\mathcal S\subset F$, then $\mathfrak D=F$, or $F=F_0$ is totally real and $\mathfrak D$ is a totally definite quaternion algebra over $F$.
\item If $\mathfrak D$ is a totally definite quaternion algebra over a totally real field $F$, then $\mathcal S=F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $\mathcal S\subset F$, then $\mathcal S=F_0$, which is a field. Suppose $\mathcal S\not\subset F$, and let $\mathfrak B$ be the algebra generated by $\mathcal S$. For a skew element $y$ and a symmetric $x$, $[y,x]$ is symmetric, so $[y,\mathfrak B]\subset\mathfrak B$ by the Leibniz rule, and $\mathfrak B$ is a Lie ideal of $\mathfrak D=\mathcal S\oplus\{y:y^\dagger=-y\}$. Over $\Qbar$, $\mathfrak D$ is a product of copies of $M_n(\Qbar)$, one for each embedding of $F$, permuted transitively by the Galois group. The bracket of $\mathfrak D\otimes\Qbar$ with $\mathfrak B\otimes\Qbar$ is an ideal of the product of the $\mathfrak{sl}_n(\Qbar)$, so a product of some of them, and it is stable under the Galois group. It is not $0$, as $\mathfrak B$ is not central, so it is all of $\prod\mathfrak{sl}_n(\Qbar)$, and $n\ge2$. As $\mathfrak{sl}_n$ generates $M_n$ for $n\ge2$, $\mathfrak B=\mathfrak D$.

(ii) If $\dagger$ is not the identity on $F$, choose $f\in F$ with $\epsilon=f-f^\dagger\ne0$. For a skew $y$, $y\epsilon$ is symmetric, so it lies in $F$, and $y\in F$; so $\mathfrak D=\mathcal S+F=F$. If $\dagger$ is the identity on $F$, every $x\in\mathfrak D$ satisfies $x^2-(x+x^\dagger)x+x^\dagger x=0$, a quadratic equation over $F$, as $x+x^\dagger$ and $x^\dagger x$ are symmetric. A maximal subfield of $\mathfrak D$ is generated over $F$ by one element, so $\mathfrak D$ has degree at most $2$ over $F$. If it is $2$, $\mathfrak D$ is a quaternion algebra on which $\dagger$ is an involution of the first kind with a one-dimensional space of symmetric elements, so $\dagger$ is the canonical involution and $xx^\dagger$ is the reduced norm. Positivity on $F$ makes $F$ totally real, and positivity of $\Tr_{\mathfrak D/\Q}(xx^\dagger)$ makes the reduced norm totally positive definite, as $\mathfrak D$ is dense in $\mathfrak D\otimes\R$; so $\mathfrak D$ is totally definite.

(iii) By Albert's classification \cite[\S21]{Mum70} the positive involution of a totally definite quaternion algebra is the canonical one, whose symmetric elements are those of $F$.
\end{proof}

\begin{proof}[Proof of \cref{thm:first,a3:thm:main,cor:simple,cor:products}]
In each case we show that the points in question have types outside \textup{(F)}. As there are finitely many types in genus $g$, \cref{thm:classification,thm:main} then give the statement. The Rosati involution of a principally polarized $A$ fixes the central idempotents of $\End^0(A)$, by positivity, and is a positive involution on each simple factor; so the symmetric part of $\End^0(A)$ is the product of those of the factors, and so is $\mathfrak A$, by \cref{lem:symmetric}(i).

If $A_s$ is simple with $\End^0(A_s)=\mathfrak D$ of type I, III or commutative IV, then $\mathcal S\subset F$ by \cref{lem:symmetric}(iii) in type III and directly otherwise, so $\mathfrak A_s=F_0$. It acts on $H_1(A_s,\Q)$, a vector space over $F_0$ of dimension $2g/e$, $e=[F_0:\Q]$, so $M\cong\C^e$ with isotypic components of dimension $2g/e$. This is in \textup{(F1)} exactly when $e=1$, in \textup{(F2)} exactly when $e=2$, and in \textup{(F3)} exactly when $e=3$ and $g$ is $3$ or $4$, where $g=4$ is excluded as $e$ divides $2g$. In types II and non-commutative IV, \cref{lem:symmetric}(ii) gives $\mathcal S\not\subset F$, as $\mathfrak D$ is not a field and, in type II, not totally definite, and in type IV $F\ne F_0$; so $\mathfrak A_s=\mathfrak D$, and $M=\mathfrak D\otimes\C$ has no factor $\C$. This proves \cref{thm:first-simple,cor:simple}.

If $A_s$ is isogenous to $B_1^{k_1}\times\dots\times B_r^{k_r}$ as in \cref{cor:products}, then $\End^0(A_s)=\prod_iM_{k_i}(\Q)$, and $\mathfrak A_s=\prod_iM_{k_i}(\Q)$ by \cref{lem:symmetric}(i) and (ii), as $M_{k}(\Q)$ with $k\ge2$ is neither a field nor totally definite. So $M=\prod_iM_{k_i}(\C)$, acting on $\bigoplus_iH_1(B_i^{k_i},\C)$, and its factors $\C$ are those with $k_i=1$, with isotypic components of dimension $2b_i$. So $M$ is in \textup{(F1)}, \textup{(F2)} or \textup{(F3)} exactly in the cases (i), (ii) and (iii) of \cref{cor:products}.

For \cref{cor:power}, $\End^0(A_s)$ is $M_g(\Q)$, or $M_g(k)$ with $k$ imaginary quadratic, and \cref{lem:symmetric}(i) and (ii) give $\mathfrak A_s=\End^0(A_s)$, of type $M_g(\C)$ or $M_g(\C)\times M_g(\C)$, with no factor $\C$. For \cref{a3:thm:main}, $\End^0(A_s)$ is $\End^0(E^2)\times\End^0(F)$ or $\End^0(B)\times\End^0(F)$. The symmetric part of $\End^0(F)$ is $\Q$, and \cref{lem:symmetric} gives $\mathfrak A_s=\End^0(E^2)\times\Q$ or $\End^0(B)\times\Q$, of type $M_2(\C)\times\C$ or $M_2(\C)\times M_2(\C)\times\C$, with the factor $\C$ acting on a component of dimension $2<3$. These types are not in \textup{(F)}.
\end{proof}

\subsection{The excepted types}\label{sec:exceptional}

We describe the points of the three excepted types of \cref{thm:classification}, the types at which \cref{lem:antirigid,lem:clifford} are needed. A $\C$-linear involution of $M_k(\C)$ is the adjoint of a nondegenerate bilinear form on $\C^k$, unique up to a scalar and either symmetric or alternating, and it is called orthogonal or symplectic accordingly. So the adjoint on the algebra of a block $\blO{k,b}$ is an orthogonal involution, and on that of a block $\blS{k,m}$ a symplectic one. We write $\mathbb H$ for Hamilton's quaternions.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:kind}
Let $\mathfrak B$ be $M_n(\R)$ or $M_r(\mathbb H)$, acting faithfully on a real vector space with a positive definite inner product, and stable under the adjoint $\dagger$ for it. Then the involution that $\dagger$ induces on $\mathfrak B\otimes_\R\C$, which is $M_n(\C)$ or $M_{2r}(\C)$, is orthogonal in the first case and symplectic in the second.
\end{lemma}

\begin{proof}
If $xx^\dagger=0$, then $x^\dagger=0$, as $\langle xx^\dagger v,v\rangle=\|x^\dagger v\|^2$, and $x=0$. In the first case, by the Skolem--Noether theorem, $x^\dagger=Q^{-1}x^{\mathsf T}Q$ for some $Q\in\GL_n(\R)$, and $Q^{\mathsf T}=\pm Q$ as $\dagger$ has order $2$. If $Q$ were alternating, then $x=uv^{\mathsf T}$, for nonzero $u,v\in\R^n$, would have $xx^\dagger=u(v^{\mathsf T}Q^{-1}v)u^{\mathsf T}Q=0$. So $Q$ is symmetric. In the second case, every $x\in\mathfrak B$ with $x^\dagger=x$ is self-adjoint for the inner product, so $\R[x]\cong\R^k$, where $k$ is the number of eigenvalues of $x$, all real. The minimal idempotents of $\R[x]$ are orthogonal idempotents of $M_r(\mathbb H)$ with sum $1$, and their images in $\mathbb H^r$ are nonzero $\mathbb H$-subspaces, so $k\le r$, and $x$ has at most $r$ eigenvalues on $\C^{2r}$. If the induced involution were orthogonal, the elements of $M_{2r}(\C)$ that it fixes would include $\diag(1,2,\dots,2r)$, in a basis orthonormal for its form. So those with $2r$ distinct eigenvalues would form a nonempty Zariski-open subset of the complex span of the fixed elements of $\mathfrak B$, and would include one of these, which has at most $r<2r$ eigenvalues.
\end{proof}

\begin{proposition}\label{prop:exceptional}
Let $g\ge2$. If $g$ is odd, no point of $\cA_g$ has one of the three excepted types. Let $g$ be even, $b=g/2$, and $s\in\cA_g(\C)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The point $s$ has the type $\blO{2,b}$, that is, $M_2(\C)$ with the adjoint an orthogonal involution, if and only if $A_s$ is isogenous to $B^2$ for a simple $B$ with $\End^0(B)=\Q$, or $A_s$ is simple and $\End^0(A_s)$ is an indefinite quaternion division algebra over $\Q$.
\item It has the type $\blU{2,b}$, that is, $M_2(\C)\times M_2(\C)$ with the adjoint exchanging the factors, if and only if $A_s$ is isogenous to $B^2$ for a simple $B$ for which $\End^0(B)$ is an imaginary quadratic field, or $A_s$ is simple and $\End^0(A_s)$ is a quaternion division algebra over an imaginary quadratic field.
\item It has the type $\blS{4,b}$, that is, $M_4(\C)$ with the adjoint a symplectic involution, if and only if $A_s$ is isogenous to $B^2$ for a simple $B$ for which $\End^0(B)$ is a definite quaternion division algebra over $\Q$.
\end{enumerate}
\end{proposition}

\begin{proof}
The blocks $\blO{2,b'}$, $\blU{2,b'}$ and $\blS{4,b'}$ have dimension $4b'$, and by \cref{prop:blocks} each of the three types is a single such block, of dimension $2g$; so $g$ is even and $b'=b$.

Let $M$ be the type of $s$, and write $A_s$ up to isogeny as $\prod_iB_i^{n_i}$, with pairwise non-isogenous simple $B_i$. As in the proof of \cref{thm:first} in \cref{sec:corollaries}, the Rosati involution fixes the central idempotents of $\End^0(A_s)=\prod_iM_{n_i}(\End^0(B_i))$, and $\mathfrak A_s$ is the product of the algebras generated by the symmetric elements of the factors, each the factor itself or a field (\cref{lem:symmetric}(i)). These idempotents give central idempotents of $M$ fixed by the adjoint, and in each of the three types the only such idempotents are $0$ and $1$. So if $M$ is one of them, $A_s$ is isogenous to $B^n$ for a simple $B$, and as $M$ is not commutative, $\mathfrak A_s=\mathfrak D=M_n(\Delta)$ with $\Delta=\End^0(B)$. Let $F$ be the center of $\Delta$ and $d^2=[\Delta:F]$. Then $\mathfrak D\otimes\C$ is the product of copies of $M_{nd}(\C)$, one for each embedding $\sigma$ of $F$ in $\C$, and the adjoint exchanges the copies of $\sigma$ and $\sigma\circ\dagger$.

For $\blU{2,b}$ there are two copies, exchanged, so $[F:\Q]=2$, $\dagger$ is not the identity on $F$, and $nd=2$. Write $F=\Q(\sqrt\delta)$ with $\delta\in\Q$. If $\delta>0$, then $x=\sqrt\delta$ has $xx^\dagger=-\delta$, against the positivity of $\Tr(xx^\dagger)$, the trace being taken on $H_1(A_s,\Q)$. So $F$ is imaginary quadratic, and either $n=2$ and $\Delta=F$, or $n=1$ and $\Delta$ is a quaternion division algebra over $F$. For $\blO{2,b}$ and $\blS{4,b}$ there is one copy, so $F=\Q$, and $nd$ is $2$ or $4$. The Rosati involution is the adjoint for the Hodge metric on $H_1(A_s,\R)$, so \cref{lem:kind} applies to $\mathfrak D\otimes\R$. If $nd=2$, then $\Delta$ is $\Q$, with $n=2$, or a quaternion algebra, with $n=1$, and the adjoint is an orthogonal involution of $M$ exactly when $\mathfrak D\otimes\R\cong M_2(\R)$, that is, when $\Delta$ is $\Q$ or indefinite. If $nd=4$, then $d\le2$ by Albert's classification \cite[\S21]{Mum70}, and the adjoint is a symplectic involution of $M$ exactly when $\mathfrak D\otimes\R\cong M_2(\mathbb H)$, that is, when $n=2$ and $\Delta$ is a definite quaternion algebra. This gives the direct implications in (a), (b) and (c).

Conversely, for the algebras listed in (a), (b) and (c), $\mathfrak D$ is neither a field nor a totally definite quaternion algebra, so $\mathfrak A_s=\mathfrak D$ by \cref{lem:symmetric}(i) and (ii). In (b) the Rosati involution induces complex conjugation on the center $F=\Q(\sqrt\delta)$, as $x=\sqrt\delta$, with $\delta<0$, would otherwise have $xx^\dagger=\delta$; so $\mathfrak D\otimes\C\cong M_2(\C)\times M_2(\C)$, with the factors exchanged. In (a) and (c), $\mathfrak D\otimes\C$ is $M_2(\C)$ with an orthogonal involution or $M_4(\C)$ with a symplectic one, by \cref{lem:kind}. By \cref{prop:blocks} this determines the type.
\end{proof}

\section{A center of one type and points of another}\label{sec:mixed}

This section proves a form of \cref{thm:main,thm:heights} in which the center and the points it bounds have different types, and deduces \cref{thm:power-center}. The sign $\lambda=-1$ of \cref{lem:intertwine} is excluded by an element of either algebra (\cref{lem:mixed-sign}), so the paired system serves at every place of kind (c) that is not commuting, and the systems of kind (c3) are not used. Of the other steps of the proof of \cref{thm:heights}, only two use that the two types are equal, the nonvanishing at the places of kinds (b) and (c1), and in both the generation of $\End(V)$ by the two algebras takes the place of \cref{thm:classification}.

\begin{theorem}\label{thm:mixed}
Let $g\ge3$, let $C\subset\cA_g$ be as in \cref{thm:main}, and let $M$ and $M'$ be types in genus $g$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some $\gamma\in\Sp(V)$, the algebras $M$ and $\gamma M'\gamma^{-1}$ generate $\End(V)$.
\item $M$ or $M'$ contains a trace-free $X$ with $X^\dagger=X$ and $X^2$ not scalar.
\end{enumerate}
If $C$ contains a point of type $M$, then it contains only finitely many points of type $M'$. More precisely, let $K$, $C$ and $h$ be as in \cref{thm:heights}, and let $t_0\in C(K)$ have type $M$. There are $c,\kappa>0$, depending on $g$, $C$, $K$, $t_0$, $h$ and $M'$, such that every point $\tilde t\in\tilde C(\Qbar)$ above a point $t$ of type $M'$ satisfies
\[
h(\tilde t)\le c\,[K(t):K]^{\kappa}.
\]
\end{theorem}

For $M'=M$ outside \textup{(F)}, \textup{(i)} is \cref{thm:classification}\textup{(ii)}, and \textup{(ii)} holds unless $M$ is one of the three excepted types; so \cref{thm:mixed} contains \cref{thm:heights} for the other types. The count (\cref{prop:count}) uses $\delta+1<g(g+1)/2$ at $M'$, which holds for the type of every point other than the scalar type (\cref{lem:lagrangians}).

\subsection{Proof of \texorpdfstring{\cref{thm:mixed}}{Theorem 8.1}}\label{sec:mixed-proof}

Let $K$, $C$, $h$ and $t_0$ be as in \cref{thm:mixed}. We may assume that $M'$ is the type of a point, as otherwise there is nothing to prove. The algebra of a point preserves the Hodge filtration of its first homology, a Lagrangian subspace, so the type of a point is not $\End(V)$, and \textup{(i)} implies that neither $M$ nor $M'$ is scalar. With $t_0$, of type $M$, as the center, the constructions of \crefrange{sec:setup}{sec:heights} apply to the points $s$ of $S$ over points of type $M'$ as they do to the points over points of type $M$. So $B_1,\dots,B_m$ is a basis of $\cP^0(A_{t_0})$, with $m=\dim M^0\ge1$, and for such $s$ the $P_j$ are $P_1,\dots,P_{m'}$, the basis of $\cP^0(A_s)$ of \cref{prop:endomorphisms}, with $m'=\dim M'^0\ge1$. The systems of \cref{sec:systems} are formed with these: the matrix $\mathbf r$ of \eqref{eq:single} is $m\times m'$, \eqref{eq:pairedsystem} runs over $1\le i\le m$ and $1\le j\le m'$, the words of $\Omega(a)$ are in $m+m'$ letters, and $\Xi(a)$ has $4g^2m'$ columns. In this section a place of kind (c) is of kind (c1) if it is commuting and of kind (c2) otherwise, whether or not $M$ is an excepted type and whether or not $\mathcal J_v=0$. At a place of kind (c2) we split $v$ into the places $\fP$ over it, as in \cref{sec:systems}.

The proofs in \crefrange{sec:setup}{sec:heights} use that $M$ is outside \textup{(F)}, and the type of $s$ other than through the number of the $P_j$, only in \cref{prop:minors}, in the second statement of \cref{lem:intertwine} and in the case $\lambda=-1$ of the proof of \cref{thm:paired}. So the other results of these sections hold for these $s$, with $m'$ in place of $m$ for the $P_j$, and the three are replaced as follows.

\begin{proposition}\label{prop:mixed-minors}
Under \textup{(i)}, the systems of kinds \textup{(b)} and \textup{(c1)} do not vanish on the branch, for every $W$ and $\Theta$ as in \cref{sec:nonid}.
\end{proposition}

\begin{proof}
We follow the proof of \cref{prop:minors}. As $t_0$ has type $M$ and $s$ lies over a point of type $M'$, there are $\theta_0,\theta_s\in\Sp_{2g}(\C)$ with $\theta_0(\mathfrak A_{t_0}\otimes\C)\theta_0^{-1}=M$ and $\theta_s(\mathfrak A_s\otimes\C)\theta_s^{-1}=M'$. Suppose that one of the two systems vanishes on the branch. Let $\eta\in\Sp_{2g}(\C)$ be arbitrary, put $\gamma=\theta_0\eta\theta_s^{-1}$, and let $G_\gamma$ be the algebra generated by $M$ and $\gamma M'\gamma^{-1}$; as $\eta$ ranges over $\Sp_{2g}(\C)$, so does $\gamma$. By \cref{lem:conjugates} the system holds with $\eta P_j\eta^{-1}$ in place of $Y(a)P_j$.

Kind (b): the words in the $B_i$ and the $\eta P_j\eta^{-1}$ span a proper subspace of $M_{2g}(\C)$. By \cref{lem:words} they span the algebra generated by $\mathfrak A_{t_0}\otimes\C$ and $\eta(\mathfrak A_s\otimes\C)\eta^{-1}$, which $\theta_0$ conjugates to $G_\gamma$. So $G_\gamma\ne\End(V)$ for every $\gamma$, against \textup{(i)}.

Kind (c1): the rows $([D_k,\eta P_j\eta^{-1}])_j$, $k=1,\dots,r_D$, are linearly dependent. So some nonzero $(\lambda_k)$ makes $Z=\sum_k\lambda_kD_k$ commute with every $\eta P_j\eta^{-1}$, hence with $\eta(\mathfrak A_s\otimes\C)\eta^{-1}$. As $Z$ commutes with $\mathfrak A_{t_0}\otimes\C$ and is not a scalar, $\theta_0Z\theta_0^{-1}$ is a nonscalar element of the commutant of $G_\gamma$. For $\gamma$ as in \textup{(i)} that commutant is $\C$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:mixed-sign}
Under \textup{(ii)}, the number $\lambda$ of \cref{lem:intertwine} is $1$.
\end{lemma}

\begin{proof}
Suppose that $\lambda=-1$. If \textup{(ii)} holds for $M$, the proof of the second statement of \cref{lem:intertwine} applies, since $\theta_0$ carries $\cP^0(A_{t_0})\otimes\C$ onto $M^0$, so the $X\in\cP^0(A_{t_0})\otimes\C$ with $X^2$ scalar form a proper Zariski-closed subset. If \textup{(ii)} holds for $M'$, we argue at $s$ in the same way. The map $\alpha(y)=f_{\tilde z}^{-1}\rho(y)f_{\tilde z}$ is a ring endomorphism of $\End^0(A_s)$ that fixes $\Q$, and by \cref{lem:intertwine} it is $-1$ on $\cP^0(A_s)$. As $\theta_s$ carries $\cP^0(A_s)\otimes\C$ onto $M'^0$, the $X$ with $X^2$ scalar form a proper Zariski-closed subset of $\cP^0(A_s)\otimes\C$, which misses some $X\in\cP^0(A_s)$, and $Z=X^2-\frac1{2g}\Tr(X^2)$ is a nonzero element of $\cP^0(A_s)$. Then $\alpha(Z)=\alpha(X)^2-\frac1{2g}\Tr(X^2)=Z$ and $\alpha(Z)=-Z$, a contradiction.
\end{proof}

Let $\fP$ be a place over a place $v$ of kind (c2). If the paired system with label $\rho=\sigma_\fP|_L$ vanished on the branch, the proof of \cref{thm:paired} would give $\chi=\bar f^{-1}\mathrm{Fr}$ with $\chi\bar B_i\chi^{-1}=\lambda\bar B_i$ and $\chi\bar P_j\chi^{-1}=\lambda\bar P_j$, and $\lambda=1$ by \cref{lem:mixed-sign}; so $\chi$ would be an element, not a scalar by that proof, commuting with the reductions of $\mathfrak A_{t_0}$ and $\mathfrak A_s$, and $v$ would be commuting. So the paired system does not vanish on the branch.

For the first statement, a point of type $M$ on $C$ is algebraic by \cref{lem:algebraic}, as $M$ is not scalar by \textup{(i)}, and after enlarging $K$ it is a point $t_0\in C(K)$. The proof of \cref{thm:heights} in \cref{sec:proof-height} now applies, with $n=1+k+4g^2m'$, or $2+2k+8g^2m'$ for the paired system, and with hypothesis \textup{(iv)} of \cref{thm:interpolation} from \cref{prop:single} at the archimedean places and the places over $\cS$ where the center has potentially good reduction, from \cref{prop:mixed-minors} at the other places over $\cS$ and at the commuting places, and from the last paragraph at the remaining places over primes outside $\cS$. The fixed data depend on $M'$ only through $m'$, and $s_1$ only on $g$ and $k$. This gives the height bound. The points of type $M'$ are algebraic by \cref{lem:algebraic}, as $M'$ is not scalar, and they form a set stable under $\mathrm{Gal}(\Qbar/K)$ by \cref{lem:galois}; by \cref{prop:count} they are finitely many. \qed

\subsection{Points isogenous to \texorpdfstring{$E^g$}{E\^{}g} as centers}\label{sec:power-center}

We now show that at a point isogenous to $E^g$ the two conditions of \cref{thm:mixed} hold against every type other than the scalar one, and deduce \cref{thm:power-center}. Let $Q=\C^n$ with the standard symmetric form $\beta$, and let $\C^2$ carry the alternating form $\omega$ with $\omega(x_1,x_2)=1$ for its standard basis. Then $\beta\otimes\omega$ is a symplectic form on $Q\otimes\C^2$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:power-type}
Let $s\in\cA_g(\C)$, let $n\ge2$, and let $e$ be a central idempotent of $\End^0(A_s)$ such that $e\End^0(A_s)$ is isomorphic to $M_n(\Q)$, to an indefinite quaternion division algebra over $\Q$ \textup{(}with $n=2$\textup{)}, or to $M_n(k)$ for an imaginary quadratic field $k$, and $H=eH_1(A_s,\C)$ has dimension $2n$. Then $H$ is nondegenerate, $e\mathfrak A_s=e\End^0(A_s)$, and there is a symplectic isomorphism $H\to Q\otimes\C^2$ that carries $e\mathfrak A_s\otimes\C$ onto $\End(Q)\otimes1$ in the first two cases, and in the third onto the algebra of the operators that preserve $Q\otimes x_1$ and $Q\otimes x_2$, which contains $\End(Q)\otimes1$.
\end{lemma}

\begin{proof}
The Rosati involution fixes $e$, so $H$ is orthogonal to $(1-e)H_1(A_s,\C)$ and nondegenerate. By \cref{lem:symmetric}(i) and (ii), $e\mathfrak A_s=e\End^0(A_s)=:\mathfrak D$, as $\mathfrak D$ is neither a field nor a totally definite quaternion algebra.

In the first two cases $\mathfrak D\otimes\R\cong M_n(\R)$, and the involution is the adjoint on $H_\R=eH_1(A_s,\R)$ for the positive definite form $\psi(\cdot,J\cdot)$, where $J$ is the complex structure, which commutes with endomorphisms. By \cref{lem:kind} it induces on $\mathfrak D\otimes\C\cong M_n(\C)$ an orthogonal involution, so by \cref{prop:blocks} the space $H$, with $\psi$ and $\mathfrak D\otimes\C$, is a block $\blO{n,1}$, which gives the isomorphism.

In the third case $\mathfrak D\otimes\C\cong M_n(\C)\times M_n(\C)$, through the two embeddings of $k$, and $H=V^+\oplus V^-$ for the eigenspaces of $k$, each of dimension $n$, on which the two factors act. The involution induces complex conjugation on the center $k$, since an $x\in k$ with $x^2\in\Q_{<0}$ fixed by it would have $\Tr(xx^\dagger)<0$. So $\psi(xv,w)=\psi(v,\bar xw)$ for $x\in k$ shows that $V^+$ and $V^-$ are isotropic, and $\psi$ puts them in duality. For a basis $v_i^+$ of $V^+$ and the dual basis $v_i^-$ of $V^-$, with $\psi(v_i^+,v_j^-)=\delta_{ij}$, the map $v_i^+\mapsto q_i\otimes x_1$, $v_i^-\mapsto q_i\otimes x_2$, with $q_i$ the standard basis of $Q$, is symplectic and carries $\mathfrak D\otimes\C=\End(V^+)\times\End(V^-)$ onto the operators preserving $Q\otimes x_1$ and $Q\otimes x_2$. These contain the $a\otimes1$, $a\in\End(Q)$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:power-generation}
Let $g\ge3$, let $M$ be the type of a point $t_0$ for which $A_{t_0}$ is isogenous to $E^g$ for an elliptic curve $E$, and let $M'$ be the type of a point, other than the scalar type. Then $M$ and $M'$ have the properties \textup{(i)} and \textup{(ii)} of \cref{thm:mixed}.
\end{lemma}

\begin{proof}
By \cref{lem:power-type} with $e=1$ and $n=g$, we may take $V=Q\otimes\C^2$ with the form $\beta\otimes\omega$ and $M\supset\End(Q)\otimes1$. For \textup{(ii)}, $X=\diag(1,-1,0,\dots,0)\otimes1$ is trace-free and self-adjoint, and $X^2=\diag(1,1,0,\dots,0)\otimes1$ is not scalar, as $g\ge3$.

For \textup{(i)}, by \cref{lem:lagrangians} some $X'\in M'$ is such that the $X'$-invariant Lagrangian subspaces of $V$ form a variety $\mathcal L$ of dimension at most $g(g-1)/2+1$. As a module over $\End(Q)$, $Q\otimes\C^2$ is the sum of two copies of $Q$, so its submodules are the $Q\otimes Y$ for the subspaces $Y\subset\C^2$, and the nonzero proper ones are the $Q\otimes l$ for the lines $l\subset\C^2$, which are Lagrangian. So if $\End(Q)\otimes1$ and $\gamma X'\gamma^{-1}$ have a common invariant subspace other than $0$ and $V$, then $\gamma^{-1}(Q\otimes l)\in\mathcal L$ for some line $l$. Let $I\subset\Sp(V)\times\mathbb P^1$ be the closed set of the pairs $(\gamma,l)$ with $\gamma^{-1}(Q\otimes l)\in\mathcal L$. For a fixed $l$, the map $\gamma\mapsto\gamma^{-1}(Q\otimes l)$ from $\Sp(V)$ onto the variety of Lagrangians, of dimension $g(g+1)/2$, has as fibers the cosets of a stabilizer, of dimension $\dim\Sp(V)-g(g+1)/2$. So
\[
\dim I\le1+\Bigl(\frac{g(g-1)}2+1\Bigr)+\dim\Sp(V)-\frac{g(g+1)}2=\dim\Sp(V)-(g-2),
\]
and as $g\ge3$ the projection of $I$ to $\Sp(V)$ is not dense. For $\gamma$ outside its closure, $\End(Q)\otimes1$ and $\gamma X'\gamma^{-1}$ have no common invariant subspace other than $0$ and $V$, so by Burnside's theorem they generate $\End(V)$, and so do $M$ and $\gamma M'\gamma^{-1}$, which contain them.
\end{proof}

\begin{proof}[Proof of \cref{thm:power-center}]
A point $s$ has a Rosati-symmetric element of $\End^0(A_s)$ outside $\Q$ exactly when $\mathfrak A_s\ne\Q$, that is, when its type is not the scalar one. There are finitely many types in genus $g$, and for the type $M'$ of each point other than the scalar type, \cref{lem:power-generation} and \cref{thm:mixed}, with $M$ the type of $t_0$, show that $C$ has only finitely many points of type $M'$.
\end{proof}

\section{Centers in \texorpdfstring{$\cA_3$}{A₃}}\label{sec:a3}

In the next theorem, as in \cref{thm:power-center}, the center may have another type than the points it counts.

\begin{theorem}\label{a3:thm:wide}
Let $C\subset\cA_3$ be as in \cref{thm:main}. If $C$ contains a point $t_0$ for which $A_{t_0}$ is isogenous to $E^2\times F$, with $E$ and $F$ non-isogenous elliptic curves and $E$ with CM, then $C$ contains only finitely many points $s$ for which $\End^0(A_s)$ contains a Rosati-symmetric element that is not in $\Q$. If $C$ contains a point as in \cref{a3:thm:main}, the same holds except possibly for the points $s$ for which $A_s$ is isogenous to $E\times B$, with $E$ an elliptic curve and $B$ a simple abelian surface with $\End^0(B)=\Q$.
\end{theorem}

In genus $3$ the types in \textup{(F)} other than the scalar one are those of $E\times B$ with $\End^0(B)=\Q$ and of $E_1\times E_2\times E_3$, isomorphic to $\C\times\C$ and to $\C\times\C\times\C$. With a center as in the first sentence of \cref{a3:thm:wide}, the theorem gives finiteness for the points of both, and with the other centers for all points of type $\C\times\C\times\C$, simple ones included. Between the two kinds of points of \cref{a3:thm:main} generation holds, so a center of either kind bounds the heights of the points of both kinds polynomially in their degree (\cref{cor:a3-heights}).

The theorem follows from \cref{thm:main,thm:mixed} and a count of invariant subspaces in genus $3$. The points of types outside \textup{(F)} are finitely many by \cref{thm:main,thm:classification}, and for the two types in \textup{(F)} other than the scalar one we apply \cref{thm:mixed} with $t_0$ as the center. Condition \textup{(i)} of \cref{thm:mixed} fails for exactly one of the pairs of types that occur, and that pair is the exception in \cref{a3:thm:wide}.

Let $V=\C^6$ with its standard symplectic form. We write $V=V_4\oplus V_2$, an orthogonal sum of nondegenerate subspaces of dimensions $4$ and $2$, with $V_4=Q\otimes\C^2$ and $Q=\C^2$ as in \cref{sec:power-center}, and we use four algebras.
\begin{itemize}
\item $M_{\mathrm A}$, the operators $(a\otimes1)\oplus c$ with $a\in\End(Q)$ and $c\in\C$.
\item $M_{\mathrm C}$, the operators that preserve $Q\otimes x_1$ and $Q\otimes x_2$ and act on $V_2$ by a scalar.
\item $M_{\mathrm T}$, the operators that act by a scalar on each of $V_2$ and two nondegenerate planes $P_1$, $P_2$ with $V_4=P_1\oplus P_2$ orthogonally.
\item $M_{\mathrm D}$, the operators that act by a scalar on $V_4$ and on $V_2$.
\end{itemize}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:a3-types}
Let $s\in\cA_3(\C)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $A_s$ is isogenous to $E^2\times F$ with $E$ without CM, or to $F\times B$ as in \cref{a3:thm:main}, then $s$ has type $M_{\mathrm A}$; if $A_s$ is isogenous to $E^2\times F$ with $E$ with CM, then $s$ has type $M_{\mathrm C}$. Here $E$ and $F$ are non-isogenous elliptic curves.
\item If $A_s$ is isogenous to $E_1\times E_2\times E_3$ with pairwise non-isogenous elliptic curves, or to $E\times B$ with $B$ a simple abelian surface for which $\End^0(B)$ is a real quadratic field or a quartic CM field, then $s$ has type $M_{\mathrm T}$. If $A_s$ is isogenous to $E\times B$ with $\End^0(B)=\Q$, then $s$ has type $M_{\mathrm D}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As in the proof of \cref{a3:thm:main} in \cref{sec:corollaries}, $\mathfrak A_s=e\mathfrak A_s\times\Q(1-e)$, where $e$ is the central idempotent with image the homology of $E^2$, respectively $B$, and $e\End^0(A_s)$ is $M_2(\Q)$, an indefinite quaternion algebra, or $M_2(k)$. By \cref{lem:power-type} with $n=2$, $eH_1(A_s,\C)$ is nondegenerate, of dimension $4$, and a symplectic isomorphism carries it to $V_4$ and $e\mathfrak A_s\otimes\C$ to the first factor of $M_{\mathrm A}$ or $M_{\mathrm C}$; its orthogonal complement, on which $\mathfrak A_s$ acts through scalars, goes to $V_2$.

(b) As in the proof of \cref{cor:simple}, the symmetric part of $\End^0(B)$ is $\Q$, or the real quadratic field, or the real quadratic subfield $F_0$ of the CM field, and that of $\End^0(E)$ is $\Q$. So $\mathfrak A_s$ is $\Q^3$, $\Q\times F_0$ or $\Q^2$. It is commutative and generated by symmetric elements, so all its elements are symmetric, and $\mathfrak A_s\otimes\C$ is spanned by self-adjoint idempotents with mutually orthogonal images. These are the three planes $H_1(E_i,\C)$, respectively the plane $H_1(E,\C)$ and the two eigenspaces of $F_0$ in $H_1(B,\C)$, which have dimension $2$ as $H_1(B,\Q)$ has dimension $2$ over $F_0$, respectively $H_1(E,\C)$ and $H_1(B,\C)$. Orthogonal images are nondegenerate, so a symplectic isomorphism carries them to $V_2$, $P_1$, $P_2$, respectively $V_2$ and $V_4$.
\end{proof}

For an orbit $\mathcal O$ of $\Sp(V)$ on the subspaces of $V$ and a subalgebra $M\subset\End(V)$, let $\mathcal O^M$ be the closed subset of the members of $\mathcal O$ invariant under $M$. The lines (all of them isotropic), the isotropic planes, the Lagrangian subspaces and the nondegenerate planes form four orbits. Their dimensions, and those of the $\mathcal O^M$, are as follows.
\begin{center}
\begin{tabular}{lcccc}
\toprule
& lines & isotropic planes & Lagrangians & nondegenerate planes\\
\midrule
$\dim\mathcal O$ & $5$ & $7$ & $6$ & $8$\\
\midrule
$M_{\mathrm A}$ & $1$ & $1$ & $2$ & $0$\\
$M_{\mathrm C}$ & $1$ & $0$ & $1$ & $0$\\
$M_{\mathrm T}$ & $1$ & $2$ & $3$ & $0$\\
$M_{\mathrm D}$ & $3$ & $4$ & $4$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
Indeed, the subspaces invariant under $M_{\mathrm A}$ are the $(Q\otimes Y)\oplus Z$ with $Y\subset\C^2$ and $Z\subset V_2$, and those of the four kinds are the lines of $V_2$, the $Q\otimes l$ for lines $l\subset\C^2$, the $(Q\otimes l)\oplus l'$ for lines $l'\subset V_2$, and $V_2$. Those invariant under $M_{\mathrm C}$ are the sums of some of $Q\otimes x_1$, $Q\otimes x_2$ and a subspace of $V_2$, and those of the four kinds are the lines of $V_2$, $Q\otimes x_1$ and $Q\otimes x_2$, the $(Q\otimes x_i)\oplus l'$, and $V_2$. Those invariant under $M_{\mathrm T}$ are the $Z_1\oplus Z_2\oplus Z_3$ with $Z_1\subset P_1$, $Z_2\subset P_2$, $Z_3\subset V_2$, and those of the four kinds are the lines of one of the three planes, the sums of lines of two of them, the sums of lines of all three, and the three planes. Those invariant under $M_{\mathrm D}$ are the $Z\oplus Z'$ with $Z\subset V_4$ and $Z'\subset V_2$, and those of the four kinds are the lines of $V_4$ or $V_2$; the isotropic planes of $V_4$, a family of dimension $3$, and the $l\oplus l'$ with lines $l\subset V_4$, $l'\subset V_2$; the $\Lambda\oplus l'$ with $\Lambda$ a Lagrangian subspace of $V_4$; and the nondegenerate planes of $V_4$, and $V_2$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:a3-generation}
For each of the pairs $(M,M')=(M_{\mathrm A},M_{\mathrm C})$, $(M_{\mathrm A},M_{\mathrm T})$, $(M_{\mathrm C},M_{\mathrm T})$ and $(M_{\mathrm C},M_{\mathrm D})$, the algebras $M$ and $\gamma M'\gamma^{-1}$ generate $\End(V)$ for all $\gamma$ in a nonempty Zariski-open subset of $\Sp(V)$. For every $\gamma\in\Sp(V)$, the algebras $M_{\mathrm A}$ and $\gamma M_{\mathrm D}\gamma^{-1}$ preserve a common Lagrangian subspace, so they do not generate $\End(V)$.
\end{lemma}

\begin{proof}
Let $(M,M')$ be one of the first four pairs. The four algebras are stable under the adjoint, and so is $\gamma M'\gamma^{-1}$. If $W$ is a nonzero proper subspace invariant under $M$ and $\gamma M'\gamma^{-1}$, then so are $W^\perp$ and $W\cap W^\perp$. Either $W\cap W^\perp\ne0$, and it is a line, an isotropic plane or a Lagrangian subspace, or $W$ and $W^\perp$ are nondegenerate, of even dimensions with sum $6$, and one of them is a plane. So it suffices to show that, for each of the four orbits $\mathcal O$ and for $\gamma$ in a nonempty open set, no member of $\mathcal O$ is invariant under both; Burnside's theorem then gives generation. Let $I\subset\Sp(V)\times\mathcal O^M$ be the closed set of the pairs $(\gamma,U)$ with $\gamma^{-1}U\in\mathcal O^{M'}$. As in the proof of \cref{lem:power-generation}, its fiber over $U$ has dimension at most $\dim\mathcal O^{M'}+\dim\Sp(V)-\dim\mathcal O$, so
\[
\dim I\le\dim\mathcal O^M+\dim\mathcal O^{M'}+\dim\Sp(V)-\dim\mathcal O.
\]
By the table, $\dim\mathcal O^M+\dim\mathcal O^{M'}$ is $2,1,3,0$ for $(M_{\mathrm A},M_{\mathrm C})$, $2,3,5,0$ for $(M_{\mathrm A},M_{\mathrm T})$, $2,2,4,0$ for $(M_{\mathrm C},M_{\mathrm T})$ and $4,4,5,4$ for $(M_{\mathrm C},M_{\mathrm D})$, below $5,7,6,8$ in each case. So the projection of $I$ to $\Sp(V)$ is not dense, which is what we need.

For $(M_{\mathrm A},M_{\mathrm D})$, $\gamma M_{\mathrm D}\gamma^{-1}$ acts by scalars on $W=\gamma V_2$ and on $W^\perp$. A Lagrangian subspace $\Lambda$ that contains a nonzero $w\in W$ is invariant under it: $\Lambda\subset w^\perp=\C w\oplus W^\perp$, so $\Lambda=\C w\oplus(\Lambda\cap W^\perp)$. It suffices therefore to find lines $l\subset\C^2$ and $l'\subset V_2$ with $((Q\otimes l)\oplus l')\cap W\ne0$. The set of $\gamma$ for which such lines exist is closed, being the projection of a closed subset of $\Sp(V)\times\mathbb P^1\times\mathbb P^1$, so it suffices to find them for $\gamma$ in the dense open set where $W\cap V_4=0$. There $W$ is the graph of a linear map $V_2\to V_4$, $v\mapsto q_1\otimes\phi_1(v)+q_2\otimes\phi_2(v)$, with $q_1,q_2$ the standard basis of $Q$ and $\phi_1,\phi_2\colon V_2\to\C^2$. The map $v\mapsto\phi_1(v)\wedge\phi_2(v)\in\Lambda^2\C^2$ is a quadratic form on the plane $V_2$, so it vanishes at some $v\ne0$. Then $\phi_1(v)$ and $\phi_2(v)$ lie on a line $l\subset\C^2$, and $q_1\otimes\phi_1(v)+q_2\otimes\phi_2(v)+v$ is a nonzero element of $((Q\otimes l)\oplus\C v)\cap W$.
\end{proof}

\begin{proof}[Proof of \cref{a3:thm:wide}]
A point $s$ has a Rosati-symmetric element of $\End^0(A_s)$ outside $\Q$ exactly when its type is not the scalar one, and there are finitely many types in genus $3$. We treat them in turn.

\emph{Types outside \textup{(F)}.} For each of them $C$ has only finitely many points of that type, by \cref{thm:main,thm:classification}.

\emph{The types in \textup{(F)}.} Those other than the scalar one are $M_{\mathrm D}$, with the blocks $\blO{1,2}$ and $\blO{1,1}$, and $M_{\mathrm T}$, with three blocks $\blO{1,1}$. Indeed, a type in \textup{(F1)} has a block $\blO{1,b}$ with $b\ge2$; if $b=3$ the type is $\C$, and if $b=2$ the other block has dimension $2$, so it is $\blO{1,1}$ by \cref{lem:types}. A type in \textup{(F2)} or \textup{(F3)} consists of two blocks $\blO{1,b_1}$ and $\blO{1,b_2}$ with $b_1+b_2=3$, or of three blocks $\blO{1,1}$.

\emph{The type $M_{\mathrm D}$.} Its points are those for which $A_s$ is isogenous to $E\times B$ with $\End^0(B)=\Q$. These have type $M_{\mathrm D}$ by \cref{lem:a3-types}(b). Conversely, let $s$ have type $M_{\mathrm D}$, so that $\mathfrak A_s$ is commutative of dimension $2$ and $\mathfrak A_s\otimes\C$ is spanned by two idempotents, with images of dimensions $4$ and $2$. If $A_s$ were simple, $\mathfrak A_s$ would be a quadratic subfield of the division algebra $\End^0(A_s)$, and $H_1(A_s,\Q)$ would have dimension $3$ over it, so both images would have dimension $3$. So $A_s$ is not simple. By Poincar\'e's complete reducibility theorem it is then isogenous to a product of three elliptic curves or to $E\times B$ with $B$ a simple abelian surface, and then $\End^0(B)$ is $\Q$, a real quadratic field, an indefinite quaternion division algebra over $\Q$ or a quartic CM field \cite[\S2.F and Table~1]{DO21}. The type of $E^3$ is not commutative by \cref{lem:symmetric}, as $\End^0(E^3)=M_3(\End^0(E))$ is neither a field nor a quaternion algebra. Nor are $M_{\mathrm A}$ and $M_{\mathrm C}$, which by \cref{lem:a3-types}(a) are the types of the points isogenous to $E^2\times F$ or to $E\times B$ with $\End^0(B)$ quaternion. The remaining non-simple points, other than those isogenous to $E\times B$ with $\End^0(B)=\Q$, have type $M_{\mathrm T}$ by \cref{lem:a3-types}(b).

\emph{The types $M_{\mathrm T}$ and $M_{\mathrm D}$.} By \cref{lem:a3-types}(a) the point $t_0$ has type $M_{\mathrm C}$ in the first case of \cref{a3:thm:wide}, and $M_{\mathrm A}$ or $M_{\mathrm C}$ in the second. Each of the four algebras contains $X=3e-1$, where $e$ is the self-adjoint idempotent with image $V_2$; it is trace-free, and $X^2=3e+1$ is not scalar. So \textup{(ii)} of \cref{thm:mixed} holds, and by \cref{lem:a3-generation} so does \textup{(i)} for $(M_{\mathrm C},M_{\mathrm T})$, $(M_{\mathrm C},M_{\mathrm D})$ and $(M_{\mathrm A},M_{\mathrm T})$. By \cref{thm:mixed} with $t_0$ as the center, $C$ has only finitely many points of type $M_{\mathrm T}$, and, if $t_0$ has type $M_{\mathrm C}$, of type $M_{\mathrm D}$. With the previous steps this proves the theorem. In its second case the points of type $M_{\mathrm D}$ are the points excepted there.
\end{proof}

The pair $(M_{\mathrm A},M_{\mathrm C})$ gives a height bound in genus $3$ with a center of either kind of \cref{a3:thm:main}.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:a3-heights}
Let $K$, $C\subset\cA_3$ and $h$ be as in \cref{thm:heights}, and let $t_0\in C(K)$ be a point for which $A_{t_0}$ is isogenous to $E^2\times F$ or to $F\times B$ as in \cref{a3:thm:main}. There are $c,\kappa>0$, depending on $C$, $K$, $t_0$ and $h$, such that every point $\tilde t\in\tilde C(\Qbar)$ above a point $t$ of either of these kinds satisfies
\[
h(\tilde t)\le c\,[K(t):K]^{\kappa}.
\]
\end{corollary}

\begin{proof}
By \cref{lem:a3-types}(a), each of $t_0$ and the points $t$ has the type $M_{\mathrm A}$ or $M_{\mathrm C}$, and these types are not in \textup{(F)} (\cref{sec:corollaries}). For the points of the type of $t_0$ the bound is \cref{thm:heights}. For those of the other type we apply \cref{thm:mixed}, with $M$ the type of $t_0$. Condition \textup{(ii)} holds as in the proof of \cref{a3:thm:wide}. Condition \textup{(i)} holds by \cref{lem:a3-generation} for $(M_{\mathrm A},M_{\mathrm C})$, and for $(M_{\mathrm C},M_{\mathrm A})$ as well, since $M_{\mathrm C}$ and $\gamma M_{\mathrm A}\gamma^{-1}$ generate $\End(V)$ exactly when $M_{\mathrm A}$ and $\gamma^{-1}M_{\mathrm C}\gamma$ do. We take the larger of the two values of $c$ and of $\kappa$.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:classification}}{Theorem 1.3}}\label{sec:induction}

This section completes the proof of \cref{thm:classification}. By \cref{lem:free} the types in \textup{(F)} fail \textup{(iii)}. We show that every other type made of blocks $\blO{k,b}$ satisfies \eqref{eq:criterion}, then pass to the other types by \cref{lem:monotone} and prove the last statement of the theorem. For a nondegenerate or totally isotropic shape $a$, the difference $o(d(a),\nu(a))-2s(a)$ is, up to positive factors, a weighted variance of the ratios $d_j/b_j$ plus terms that are nonnegative outside \textup{(F)}, except for one, from a block $\blO{1,g/2}$, which the variance controls. Here $V$, $\psi$ and $\dagger$ are as in \cref{sec:types}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:identities}
Let $M$ be a type all of whose blocks are of the form $\blO{k,b}$, in the notation of \cref{sec:criterion}. Put $w_j=k_jb_j$ and $\alpha_j=k_jg-2b_j$, and for $x\in\R^r$
\[
\mathcal V(x)=\sum_{i<j}w_iw_j(x_i-x_j)^2=g\sum_jw_jx_j^2-\Bigl(\sum_jw_jx_j\Bigr)^2.
\]
Let $a=(d_j,\nu_j)_j$ be a shape, $s=s(a)$ and $o=o(d(a),\nu(a))$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a$ is nondegenerate and $x_j=d_j/(2b_j)$, then
\[
o-2s=4\Bigl(\mathcal V(x)+\sum_jb_j\alpha_jx_j(1-x_j)\Bigr).
\]
\item If $a$ is totally isotropic and $x_j=d_j/b_j$, then
\[
2(o-2s)=3\mathcal V(x)+\sum_jd_j\bigl((4-3x_j)\alpha_j+k_j-2\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The two expressions for $\mathcal V(x)$ agree as $\sum_jw_j=g$. (i) Here $d(a)=2\sum_jw_jx_j$, so $o=d(a)(2g-d(a))=4\sum_jw_jx_j\bigl(g-\sum_jw_jx_j\bigr)$, and $s=\sum_jd_j(2b_j-d_j)=4\sum_jb_j^2x_j(1-x_j)$. The identity follows from
\[
g\sum_jw_jx_j-\Bigl(\sum_jw_jx_j\Bigr)^2=\mathcal V(x)+g\sum_jw_jx_j(1-x_j)\quad\text{and}\quad gw_j-2b_j^2=b_j\alpha_j.
\]
(ii) Here $d=d(a)=\sum_jw_jx_j$, $2o=4gd-3d^2+d$ and $2s=\sum_j(4b_jd_j-3d_j^2+d_j)$. Expanding with $\sum_jw_jx_j^2=\sum_jk_jd_jx_j$ and $b_jx_j=d_j$, both sides equal
\[
4gd-3d^2+d-8\sum_jb_jd_j+6\sum_jd_j^2-2\sum_jd_j.
\]
\end{proof}

\begin{proposition}\label{prop:orthogonal}
Let $M$ be a type in genus $g\ge2$, not in \textup{(F)}, all of whose blocks are of the form $\blO{k,b}$. Then \textup{(ii)} holds for $M$.
\end{proposition}

\begin{proof}
We show that $M$ satisfies \eqref{eq:criterion}; \cref{lem:criterion} then gives \textup{(ii)}. We use the notation of \cref{lem:identities}. As $M$ is not in \textup{(F1)}, its blocks $\blO{1,b}$ have $b\le g/2$, and its blocks $\blO{k,b}$ with $k\ge2$ have $b\le g/k\le g/2$. So every $\alpha_j$ is nonnegative, and $\alpha_j=0$ only for a block $\blO{1,g/2}$. Of these $M$ has at most one, as two would make up $M$, which would then be in \textup{(F2)}, and one is not all of $M$; so some $\alpha_j$ is positive. Let $a$ be a nondegenerate or totally isotropic shape other than those of $0$ and $V$, and $x$ as in \cref{lem:identities}, so that $0\le x_j\le1$ for all $j$. We show that $o-2s>0$.

\emph{Nondegenerate shapes.} The terms on the right of \cref{lem:identities}(i) are nonnegative. If they all vanish, then $\mathcal V(x)=0$, so the $x_j$ are equal, and as some $\alpha_j$ is positive, their common value is $0$ or $1$. Then $a$ is the shape of $0$ or of $V$.

\emph{Totally isotropic shapes, with no block $\blO{1,g/2}$.} Let $\xi_j=(4-3x_j)\alpha_j+k_j-2$ be the coefficient of $d_j$ in \cref{lem:identities}(ii). Here every $\alpha_j$ is at least $1$. If $k_j\ge2$, then $\xi_j\ge\alpha_j>0$, and if $k_j=1$, then $\xi_j\ge\alpha_j-1\ge0$, with equality only if $x_j=1$ and $\alpha_j=1$. So $o-2s\ge0$. If $o=2s$, then $\mathcal V(x)=0$, so the $x_j$ are equal, and positive as $a$ is not the shape of $0$. So every $d_j$ is positive and every $\xi_j$ vanishes, and all blocks are $\blO{1,(g-1)/2}$. Then $r(g-1)=2g$, so $g-1$ divides $2$, and as $(g-1)/2$ is an integer, $g=3$ and $r=3$. This type, of three blocks $\blO{1,1}$ in genus $3$, is in \textup{(F3)}.

\emph{Totally isotropic shapes, with a block $\blO{1,g/2}$.} Let it be the first, so that $b_1=g/2$, $\xi_1=-1$ and $\sum_{j>1}w_j=g/2=w_1$. Then $\xi_j\ge k_j$ for $j>1$. Indeed, a block with $k_j=1$ has $b_j\le b_1-1$, as it fits in the remaining $g/2$ and is not a second block $\blO{1,g/2}$; so $\alpha_j=2(b_1-b_j)\ge2$ and $\xi_j\ge\alpha_j-1\ge1$, with equality only if $x_j=1$ and $b_j=b_1-1$. A block with $k_j\ge2$ has $b_j\le g/(2k_j)\le g/4$, so $\alpha_j\ge3g/2\ge3$ and $\xi_j\ge\alpha_j+k_j-2>k_j$. Put $n=d_1-\sum_{j>1}k_jd_j$, an integer. Then
\[
2(o-2s)=3\mathcal V(x)-n+\sum_{j>1}d_j(\xi_j-k_j)\ge3\mathcal V(x)-n.
\]
As $d_1=w_1x_1$ and $k_jd_j=w_jx_j$, we have $n=\sum_{j>1}w_j(x_1-x_j)$, and by the Cauchy--Schwarz inequality
\[
n^2\le\sum_{j>1}w_j\cdot\sum_{j>1}w_j(x_1-x_j)^2=\sum_{j>1}w_1w_j(x_1-x_j)^2\le\mathcal V(x).
\]
So $2(o-2s)\ge3n^2-n$, which is positive if $n\ne0$. If $n=0$ and $o=2s$, then $\mathcal V(x)=0$, so the $x_j$ are equal and positive, and $\xi_j=k_j$ for all $j>1$. So the other $r-1$ blocks are $\blO{1,b_1-1}$, and $(r-1)(b_1-1)=b_1$, which gives $r=3$ and $b_1=2$. This type, with the blocks $\blO{1,2}$, $\blO{1,1}$ and $\blO{1,1}$ in genus $4$, is in \textup{(F3)}.
\end{proof}

\begin{proof}[Proof of \cref{thm:classification}]
By \cref{sec:free}, \textup{(ii)} at $\gamma$ implies \textup{(iii)} at $\gamma$, both conditions are open in $\gamma$, and \textup{(iii)} implies \textup{(i)} by \cref{lem:free}. Suppose that $M$ is not in \textup{(F)}. If all its blocks are of the form $\blO{k,b}$, \textup{(ii)} holds by \cref{prop:orthogonal}. Otherwise $M$ has a block $\blU{k,b}$ with $k\ge2$ or $\blS{k,m}$ with $k\ge4$, and the type $M_O\subset M$ of \cref{lem:monotone} has the same blocks $\blO{1,b}$ as $M$ and a block $\blO{k,b}$ with $k\ge2$. So $M_O$ is not in \textup{(F)}, \textup{(ii)} holds for $M_O$ by \cref{prop:orthogonal}, and for $M$ by \cref{lem:monotone}. In either case \textup{(ii)}, and so \textup{(iii)}, hold on a nonempty open set.

For the last statement let $g\ge3$, let $M$ be outside \textup{(F)}, and recall that $\blS{k,m}$ has $k\ge4$ and $\blU{k,b}$ has $k\ge2$. Let $\delta=\diag(1,-1,0,\dots,0)$. In a block $\blO{k,b}$ with $k\ge2$ take $X_0=\delta\otimes1$, in an orthonormal basis of $S$. In $\blU{k,b}$ with $k\ge2$ take $X_0=a\oplus a^\vee$ with $a=\delta\otimes1$. In $\blS{k,m}$ write $(S,\beta)=\C^2\otimes\C^{k/2}$ with the product of an alternating and the standard symmetric form, and take $X_0=(1\otimes\delta)\otimes1$. In each case $X_0$ is trace-free, fixed by $\dagger$, and $X_0^2$ is the idempotent $\delta^2$ in the same place, which is the identity of the block when $k=2$, respectively $k=4$ in $\blS{k,m}$, and not otherwise. If $M$ has a block with $k\ge2$ and another block, let $X$ be $X_0$ on that block and $0$ on the others; then $X^2$ is not scalar. If $M$ has a single block $\blO{k,b}$ or $\blU{k,b}$ with $k\ge3$, or $\blS{k,m}$ with $k\ge6$, take $X=X_0$. If all blocks are $\blO{1,b_j}$, there are at least three, and $X=\sum_jc_je_j$, with $e_j$ the idempotents, is trace-free when $\sum_jc_jb_j=0$, and $X^2$ is scalar only if all $c_j^2$ are equal. These $c$ lie on finitely many lines, and the trace-free ones form a space of dimension at least $2$, so some $X$ has $X^2$ not scalar. The types left are the single blocks $\blO{2,g/2}$, $\blU{2,g/2}$ and $\blS{4,g/2}$, which are isomorphic to $M_2(\C)$, to $M_2(\C)\times M_2(\C)$ with the adjoint exchanging the factors, and to $M_4(\C)$ with the adjoint a symplectic involution. Conversely, in these three every trace-free $X$ fixed by $\dagger$ has $X^2$ scalar: in the first two $X$ comes from a trace-free $2\times2$ matrix, whose square is scalar, and in the third by the proof of \cref{lem:clifford}.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}